\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=27mm]{geometry}
\usepackage{amsmath,amsthm,array,booktabs,tabularx}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\AtBeginDocument{\let\setminus\smallsetminus}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto,bookmarksnumbered,pdflinkmargin=0.25pt]{hyperref}
\hypersetup{
  pdftitle={Two-Round Super-Rushing Single-CRS Erasure-Free Adaptive Quantum-UC Multiparty Computation with Constant Loss from Plain LWE},
  pdfauthor={Qian Peng, Peiwei Wu},
  pdfsubject={Two-round super-rushing adaptive quantum-UC security for classical circuits from Plain LWE},
  pdfkeywords={multiparty computation, quantum universal composability, adaptive corruption, super-rushing adversaries, learning with errors, two-round protocols}
}
\newcommand{\TightLinkTarget}[2]{\href{#1}{#2}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{basetheorem}{Base Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem*{lemmasr}{Lemma SR-1}
\newcommand{\eprint}[1]{Cryptology ePrint Archive, Report~\TightLinkTarget{https://eprint.iacr.org/#1}{#1}}
\newcommand{\arxiv}[1]{\TightLinkTarget{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\title{Two-Round Super-Rushing Single-CRS Erasure-Free Adaptive Quantum-UC Multiparty Computation with Constant Loss from Plain LWE}
\author{Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{\strut qianpeng@student.unimelb.edu.au}}.} \and Peiwei Wu}
\date{2027-01-02; expanded 2027-01-03}

\begin{document}
\maketitle
\begin{abstract}
A \emph{super-rushing} sender can read one party's second message before choosing its
first message to another, a schedule excluded by the round barrier in our earlier
two-broadcast protocol. Assuming quantum polynomial-time hardness of polynomial-modulus,
single-secret Plain decision-LWE, we obtain two-round computational quantum-UC
protocols for arbitrary polynomial-size classical circuits. One reusable uniform
protocol-local common reference string suffices against permanent adaptive malicious
corruption of up to \(n-1\) of \(n\) parties per roster without erasures.
Protocol ports measure classical messages; the adversary and
environment may share arbitrary entanglement.

With private authenticated first messages (\(\mathcal F_{\mathrm{SMT}}\)), pairwise
affine pads hide honest senders' bundles until all remaining honest parties have
sent on one transcript. The simulator waits until then to fill vacant corrupt inputs.
It completes hidden keys on exposure by exact conditional sampling. A one-time Lamport signature
authenticates a Merkle digest of the transcript and second message body. Both use
the same five-domain LWE hash.

After \(\mathcal F_{\mathrm{SMT}}\), authenticated point-to-point channels give selective
abort with pending states (Theorem~\ref{thm:sr2p2p}). Second-round broadcast gives unanimous abort
with synchronous close and irrevocable slot sealing on early rejection
(Theorem~\ref{thm:sr2p2pbc}). Over two broadcasts the base protocol tolerates
non-blocking super-rushing without \(\mathcal F_{\mathrm{SMT}}\) (Corollary~\ref{cor:sr1}).
Correctness error under faithful progress is negligible. The straight-line reduction
runs the concurrent system once, with advantage multiplier \(K=16\) and negligible
statistical residual \(2^{32} S^6 2^{-\rho}\).

For index problems with copyable classical messages and input-independent public
setup, we specialize two lower bounds. With copyable state and at least four parties,
two simultaneous point-to-point rounds cannot ensure unanimous or identifiable abort
against static corruption of half or more (Theorem~\ref{thm:imp-p2p}). Even with
broadcast, tolerating one static corruption precludes joint advance by all peers
past a missing first message while preserving slow-honest liveness (Theorem~\ref{thm:imp-skip}).
\end{abstract}

\clearpage
\begin{table}[t]
\centering\footnotesize
\caption{Evolution of round count, transport, and scheduling across versions of this
manuscript (counting all communication rounds, including generation of private
correlations; final output evaluation after round two is local).}
\label{tab:rounds}
\smallskip
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}P{.15\linewidth}P{.21\linewidth}P{.24\linewidth}Y@{}}
\toprule
Version & Communication & Scheduler & Security and abort interface \\
\midrule
v1.0.0~\cite{pw} & 4 broadcasts & Ordinary rushing (\(\mathsf{SR}\text{-}0\)) & Erasure-free adaptive quantum UC, single local CRS, Plain LWE, \(K=16\) \\
\addlinespace[2pt]
v1.2.0~\cite{pw120} & 2 broadcasts & Ordinary rushing (\(\mathsf{SR}\text{-}0\)) & Nested \(\mathrm{GL}_3(\mathbb F_2)\)-in-\(\mathrm{UT}_D(\mathbb Z_q)\) addressing, zero preprocessing, \(K=16\) \\
\addlinespace[2pt]
v1.3.0 (Cor.~\ref{cor:sr1}) & 2 broadcasts (no \(\mathcal F_{\mathrm{SMT}}\)) & Non-blocking BC super-rushing (\(\mathsf{SR}\text{-}1\)) & Direct base protocol \(\Pi_{\mathrm{base}}\) without round-1 clock barrier; \(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\), \(\mathcal F_{\mathrm{MPC}}^{\mathrm{agrmt}}\), or \(\mathcal F_{\mathrm{MPC}}^{\mathrm{sel}}\); \(K=16\) \\
\addlinespace[2pt]
v1.3.0 (Thm.~\ref{thm:sr2p2pbc}) & \(\mathcal F_{\mathrm{SMT}}\) R1 + BC R2 & Full super-rushing (\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\)) & Compiled \(C_{\mathrm{SR}}(\Pi_{\mathrm{base}})\), zero R1 broadcast, full R1 peeking and equivocation; \(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\) (R2 close) or \(\mathcal F_{\mathrm{MPC}}^{\mathrm{agrmt}}\); \(K=16\) \\
\addlinespace[2pt]
v1.3.0 (Thm.~\ref{thm:sr2p2p}) & \(\mathcal F_{\mathrm{SMT}}\) R1 + \(\mathcal F_{\mathrm{AUTH}}\) R2 & Full super-rushing (\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P}\)) & Compiled \(C_{\mathrm{SR}}(\Pi_{\mathrm{base}})\), \emph{zero broadcast in either round}, full R1/R2 peeking and equivocation; \(\mathcal F_{\mathrm{MPC}}^{\mathrm{sel}}\); \(K=16\) \\
\bottomrule
\end{tabularx}
\end{table}
\section*{Reading guide: when does one transcript suffice?}

Consider two recipients of a corrupt party's first message. One has already replied;
the other has yet to hear from the sender. Suppose the sender now sends a different
value to the second recipient. Which transcript determines the corrupt input?
If both recipients stay honest, the simulator may never have to submit one.

\paragraph{T\kern.07em wo locks.}
Broadcast rules out this discrepancy. The last valid first enqueue fixes the board
even for a peer still waiting for delivery. This is the lock of Section~\ref{sec:13}.
With private first messages, each fast party sends a framed transcript, a masked
bundle and shares. A slow peer logs the frame unread. Under~\eqref{eq:53} the record
locks only when every still-hidden party has sent on the same transcript. Corruption
can remove the last dissenter (A); the last sender can complete the match (B).
The simulator must lock before returning the keys in A or releasing the shares in B.
If the survivors disagree forever, it never needs a common assignment.

\paragraph{What the base must supply.}
The compiler in Sections~\ref{sec:17.2}--\ref{sec:17.4} needs more than a two-round
protocol. Its proof uses this dependence among the packets of Section~\ref{sec:12}:
\[
  \underbrace{\text{reserved first tape},\ P}_{\text{one assignment}}
  \longrightarrow \eqref{eq:43} \longrightarrow \eqref{eq:45}
  \longrightarrow \text{active addresses}
  \longrightarrow \eqref{eq:44},\,\eqref{eq:46}
  \longrightarrow \text{public check}.
\]
Even if a sender withholds, its first tape fixes the selected core at lock. The public
check constrains outer values, not the fresh coins behind them. Sections~\ref{sec:13}--\ref{sec:15}
use one cache to explain first states and every later proper subset of exposures.
Section~\ref{sec:16} accounts for switches and statistical errors across the family;
deferring the hidden affine draws is exact. Sections~\ref{sec:2}--\ref{sec:12} give the
construction in dependency order.

\paragraph{Which verdict?}
Only rejection seals a slot early. Close fills empty slots by default. Without close,
the board ensures agreement, not completion. Point-to-point (P2P) recipients check
separate vectors.
\clearpage

\section{Statement and model}\label{sec:1}

In two-round multiparty computation (MPC), a party can wait for a first message from
every peer without waiting for its peers to do the same. We study this distinction
for polynomial-size classical circuits with private inputs and outputs. A malicious
adversary may corrupt up to \(n-1\) of the \(n\) parties per roster, adaptively and
permanently. Each reveals its history, including coins that an erasure model might
discard. One uniform common reference string (CRS) serves the protocol family
(\(\mathcal G_{\rm loc}\)), not unrelated protocols. The two rounds include generation
of private correlations. There is no preprocessing phase or ideal oblivious transfer
(OT). ``Plain'' describes the polynomial-modulus, single-secret learning with errors
(LWE) assumption of Section~\ref{sec:2}, not the channels. We use neither classical
nor quantum random oracles (ROM/QROM).

Our four-round protocol~\cite{pw} (January~2, 2027) and two-broadcast refinement~\cite{pw120}
(January~3, 2027) allowed ordinary rushing. Removing the first clock barrier still
leaves a common board. Replacing that board by private channels also lets a corrupt
sender equivocate after seeing a reply. Both changes preserve the advantage multiplier
\(K=16\). Sections~\ref{sec:2}--%
\ref{sec:16} develop the two-broadcast base \(\Pi_{\mathrm{base}}\) with five-domain hash
matrix \(H_0\) of width \(4h^2+3\) and interface-specific stops. Section~\ref{sec:sr} gives
the compiler \(C_{\mathrm{SR}}\) and shows what depends on the second board.

\begin{basetheorem}[Ordinary-rushing two-broadcast core \(\Pi_{\mathrm{base}}\), proved in Sections~\ref{sec:2}--\ref{sec:16}]\label{thm:main}
Assume the polynomial-modulus, single-secret Plain decision-LWE hypothesis of
Section~\ref{sec:2}. For \(n\ge 2\) and up to \(t\le n-1\) permanent adaptive malicious
corruptions per registered roster, the two-broadcast protocol \(\Pi_{\mathrm{base}}\) of
Section~\ref{sec:12} realizes the classical circuit service of Section~\ref{sec:1.2} with
computational quantum universal composability (quantum UC) under ordinary rushing
(\(\mathsf{SR}\text{-}0\)). The adversary and environment may share arbitrary entanglement;
all protocol ports are measured classical interfaces. Parties retain all local work and
raw coins without erasures. Both the roster size and the arbitrary deterministic Boolean
circuits may grow polynomially. One master setup supports polynomially many arbitrarily
interleaved records without a traffic bound in setup. Under faithful honest progress,
correctness failure is negligible (bounded explicitly in~\eqref{eq:48}).

For every clocked quantum polynomial-time (QPT) adversary there is one straight-line
interactive QPT simulator, chosen independently of the environment, its clock and the
auxiliary state. For each clocked comparison, using the same setup-independent auxiliary state,
there is one uniform decision driver \(D\) such that
\begin{equation}\label{eq:1}
  \left|p_{\rm real}-p_{\rm ideal}-16g(D)\right|\le 2^{32} S^6 2^{-\rho}.
\end{equation}
Here \(g(D)\) is the \emph{signed} acceptance difference on one classical, single-secret
LWE array versus a uniform array. The driver runs the entire concurrent system once with
one copy of the auxiliary state.
\end{basetheorem}

The second channel determines the abort guarantee (Section~\ref{sec:sr}).

\begin{theorem}[Zero-broadcast two-round super-rushing MPC, \(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P}\)]\label{thm:sr2p2p}
Under the assumptions of the Base Theorem, using private authenticated point-to-point
Round-1 channels (\(\mathcal F_{\mathrm{SMT}}\)) and authenticated point-to-point Round-2
channels (\(\mathcal F_{\mathrm{AUTH}}\), with zero broadcast in either round), the
compiled two-round protocol \(C_{\mathrm{SR}}(\Pi_{\mathrm{base}})\) of
Section~\ref{sec:17.2} realizes \(\mathcal F_{\mathrm{MPC}}^{\mathrm{sel}}\) (selective
abort with explicit \(\bot\) and pending states) against full super-rushing adversaries
(no Round-1 clock barrier; arbitrary Round-1 and Round-2 peeking, equivocation, premature
Round-2 delivery, and staggered mid-round adaptive corruptions), with straight-line QPT
simulation, negligible correctness error, and exact single-execution loss \(K=16\)
satisfying~\eqref{eq:1}.
\end{theorem}

\newpage
\begingroup
\spaceskip=.333em plus .23em minus .11em
\begin{theorem}[Two-round super-rushing unanimous abort without Round-1 broadcast, \(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\)]\label{thm:sr2p2pbc}
Under the assumptions of the Base Theorem, using \(\mathcal F_{\mathrm{SMT}}\) in Round~1
and synchronous-close authenticated broadcast in Round~2 (with default \(\bot_{\mathrm{seal}}\)
for missing slots and irrevocable \(\bot_{\mathrm{seal}}\) slot sealing upon honest early
rejection; zero Round-1 broadcast), \(C_{\mathrm{SR}}(\Pi_{\mathrm{base}})\) realizes
\(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\) (unanimous abort on success versus explicit
\(\bot\), covering both syntactically malformed and cryptographically invalid Round-1
packets even across subsequent adaptive corruption, with each honest party receiving its
own private output \(f_r(x)\)) against full super-rushing adversaries, preserving exact
\(K=16\) and~\eqref{eq:1}. Under indefinite Round-2 suppression without a close tick, it
realizes \(\mathcal F_{\mathrm{MPC}}^{\mathrm{agrmt}}\) (agreement among completed
verdicts, suspension permitted).
\end{theorem}

\endgroup
\begin{theorem}[P2P unanimous and identifiable abort impossibility; streamlined specialization of~\cite{cgz,dmrsy}]\label{thm:imp-p2p}
For every \(n\ge 4\) and \(\lceil n/2\rceil \le t \le n-1\), assuming classical copyable
party state and messages, input-independent public setup, ordinary simultaneous-round
causality, and standard unanimous-abort completion, no two-round protocol over classical
point-to-point channels without a Round-2 broadcast channel realizes unanimous abort (and
hence none realizes identifiable abort) for the symmetric 1-out-of-2 index functionality.
This holds unconditionally against static malicious corruptions, even with PKI, CRS, or
ROM/QROM.
\end{theorem}

\begin{theorem}[Joint partial-Round-1 advance impossibility, \(\mathsf{SR}\text{-}2\text{-}\mathsf{Skip}\); streamlined specialization of~\cite{drsy}]\label{thm:imp-skip}
For every \(n\ge 2\) and \(t\ge 1\), with classical copyable messages and
input-independent public setup, no two-round protocol in which \emph{all} \(n-1\) parties
\(P_1,\dots,P_{n-1}\) jointly emit Round-2 messages without waiting for \(M_n^{(1)}\)
while preserving slow-honest output liveness for \(P_n\) can securely realize 1-out-of-2
index/OT against a single static corrupt \(P_n\), even with CRS, PKI, broadcast in both
rounds, and ROM/QROM.
\end{theorem}

\begin{corollary}[Non-blocking broadcast super-rushing without \(\mathcal F_{\mathrm{SMT}}\), \(\mathsf{SR}\text{-}1\)]\label{cor:sr1}
Independently of \(C_{\mathrm{SR}}\) and with \emph{no} \(\mathcal F_{\mathrm{SMT}}\)
channels, running the base protocol \(\Pi_{\mathrm{base}}\) directly (with the unified
\((4h^2+3)\)-column hash matrix \(H_0\) of Sections~\ref{sec:7}, \ref{sec:12},
and~\ref{sec:16}) over authenticated consistent broadcast in both rounds without a global
Round-1 clock barrier preserves \(K=16\) and~\eqref{eq:1}, realizing
\(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\) under synchronous Round-2 broadcast close
(with irrevocable \(\bot_{\mathrm{seal}}\) sealing on early rejection),
\(\mathcal F_{\mathrm{MPC}}^{\mathrm{agrmt}}\) under indefinite Round-2 suppression, and
\(\mathcal F_{\mathrm{MPC}}^{\mathrm{sel}}\) under per-receiver Round-2 suppression.
\end{corollary}

Theorem~\ref{thm:imp-p2p} concerns completion, not agreement with suspension.
Theorem~\ref{thm:imp-skip} concerns joint advance, not a single fast sender.
These are specializations of~\cite{cgz,dmrsy,drsy}, not new separations. For both
Theorems~\ref{thm:sr2p2p} and~\ref{thm:sr2p2pbc}, the signed comparison in~\eqref{eq:1}
gives
\[
  |p_{\rm real}-p_{\rm ideal}|\le
  16\,\operatorname{Adv}_{\rm LWE}(D)+2^{32} S^6 2^{-\rho}.
\]
The single-execution multiplier \(K=16\) bounds computational \emph{advantage}, not
running time, sample count, or communication. Section~\ref{sec:2} defines \(\rho=f^2\)
and \(q=2^{128}b_\lambda^6 f^{20}\); Section~\ref{sec:16.1} defines the worst-case
polynomial resource bound \(S\). The statistical residual accounts for all genuine
distribution changes (including noise clipping, wide-mask conditioning, discrete sampler
caps, and real-to-uniform \(\mathrm{GL}_3(\mathbb F_2)\) mask reduction). The parameters
are asymptotic and carry substantial polynomial overhead; we make no zero-additive or
concrete bit-security claim.

\subsection{Execution}\label{sec:1.1}

\paragraph{Records and identities.}
A public registration fixes a master name, a fresh record name, a version, an ordered
roster, a deterministic classical Boolean circuit including constants, and the private
input and output widths of each party, possibly zero. A caller may register a record
after observing the CRS. Registration is public and immutable. A family uses a fixed
roster, with corruption of an identity affecting \emph{all} of its roles, including
future ones. Multiple rosters are permitted provided every registered roster retains at
least one honest identity; any registration or corruption that would violate this
survivor bound is rejected.

The canonical parser uses explicit size bounds and materialized lists. It represents a
string \(a\) as \(1^{|a|}0a\), tuples by fixed arity or explicit length, residues by
fixed-width low-bit-first digits, ranges by unsigned offsets in the minimum fixed width,
and arrays in lexicographic order of their displayed indices. It checks authorized keys,
names, lengths, tags, ranges, sources and phases, rejecting suffixes or noncanonical
encodings. All loops follow a public deterministic order. Each registered layout
fixes the input and witness lengths of all polynomial-time predicates below. To compile a
predicate, unroll its time bound using one tape cell per reachable position, head flags,
finite-control updates and a halted-state self-loop.

\paragraph{Family-level local setup.}
Locality restricts access, not knowledge of the bytes. The real setup functionality
\(\mathcal G_{\rm loc}\) samples the single uniform string
of Section~\ref{sec:12.1} once at family initialization, independently of all future
registrations and traffic. Its read port belongs exclusively to the protocol family:
every registered party role and the family adversary receive the exact same public bytes.
An outer caller or unrelated protocol may observe and copy those bytes only indirectly
through the public transcript or through the adversary; it has no independent read,
verification or write port to \(\mathcal G_{\rm loc}\) outside the comparison, and setup
corruption is disallowed. In the ideal experiment the simulator emulates
\(\mathcal G_{\rm loc}\) by serving one consistent simulated string across all records of
the family. This family-local access restriction is essential: an independently
authenticated global string, as in the Global UC (GUC) setting of
Canetti--Dodis--Pass--Walfish~\cite{cdpw}, would
invalidate the key switches of Sections~\ref{sec:7} and~\ref{sec:13}.

\paragraph{T\kern.07em ransport models and super-rushing scheduler classes.}
In the base protocol \(\Pi_{\mathrm{base}}\) of Sections~\ref{sec:2}--\ref{sec:16}, the
broadcast board accepts at most one authenticated public enqueue per slot
\[
  (\mathsf{master},\mathsf{record},\mathsf{roster},\mathsf{round},\mathsf{source}),
\]
visible immediately and irrevocable across corruption, under ordinary rushing with a
synchronous round boundary before honest second sends. In the compiled protocol
\(C_{\mathrm{SR}}(\Pi_{\mathrm{base}})\) of Section~\ref{sec:sr} (and in
Corollary~\ref{cor:sr1}), we drop the synchronous Round-1 clock barrier and (for
Theorems~\ref{thm:sr2p2p} and~\ref{thm:sr2p2pbc}) the Round-1 broadcast channel as well.
We formally distinguish five scheduler classes inside clocked quantum interactive process
machines with measured classical ports:
\begin{enumerate}
\item \(\mathsf{SR}\text{-}0\) (\emph{ordinary rushing}): authenticated broadcast in
Rounds~1 and~2, with a global round boundary preventing any honest Round-2 send until all
\(n\) Round-1 slots are closed.
\item \(\mathsf{SR}\text{-}1\) (\emph{non-blocking broadcast super-rushing},
Corollary~\ref{cor:sr1}): authenticated consistent broadcast in Rounds~1 and~2 with
\emph{no} global Round-1 clock barrier. Each honest \(P_i\) emits \(M_i^{(2)}\)
immediately upon locally receiving all \(n\) Round-1 broadcast slots, even before slower
honest parties finish Round~1; the adversary may deliver \(M_i^{(2)}\) prematurely into a
slower party's buffer and trigger staggered adaptive corruptions.
\item \(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\) (\emph{private P2P Round~1 plus
broadcast Round~2}, Theorem~\ref{thm:sr2p2pbc}): private authenticated point-to-point
Round-1 channels (\(\mathcal F_{\mathrm{SMT}}\), no Round-1 broadcast) and authenticated
broadcast in Round~2 with synchronous Round-2 broadcast close (default \(\bot_{\mathrm{seal}}\)
for missing slots; omitting the close tick realizes \(\mathcal F_{\mathrm{MPC}}^{\mathrm{agrmt}}\)),
with \emph{no} global Round-1 barrier. Honest \(P_i\) sends Round~1 atomically to all
peers on activation (irrevocable across subsequent corruption) and emits Round~2
immediately upon locally accepting all \(n-1\) incoming Round-1 \(\mathcal F_{\mathrm{SMT}}\)
messages. A corrupt \(P_c\) may send \(M_{c\to i}^{(1)}\) to honest \(P_i\), wait to
inspect honest \(P_i\)'s complete Round-2 message \(M_i^{(2),\mathrm{SR}}\) (``peeking
into the future''), adaptively corrupt parties, and only then choose an arbitrary
(possibly equivocating) \(M_{c\to j}^{(1)}\) for honest \(P_j\), while delivering
premature Round-2 messages to slower honest parties. Under \(\mathcal F_{\mathrm{SMT}}\),
while both endpoints \(P_i, P_j\) remain uncorrupted, the adversary learns only
sender/receiver/session tags, send timing, and the fixed canonical message length (zero
bits of the pairwise affine pad key \((a_{ij},\mathbf b_{ij})\)); upon adaptive
corruption of either endpoint (even prior to delivery), \(\mathcal F_{\mathrm{SMT}}\)
reveals the full message content including \((a_{ij},\mathbf b_{ij})\), which is retained
erasure-free. Ciampi--Ravi--Zou~\cite[\S\,2]{crz} likewise allow private first
messages. Endpoint disclosure and immutable in-flight sends are our adaptive rules,
not consequences of their static corruption model.
\item \(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P}\) (\emph{pure point-to-point
super-rushing}, Theorem~\ref{thm:sr2p2p}): \(\mathcal F_{\mathrm{SMT}}\) in Round~1 and
publicly observable authenticated point-to-point channels (\(\mathcal F_{\mathrm{AUTH}}\))
in Round~2, with \emph{zero broadcast in either round}, no global Round-1 barrier, and no
Round-2 close tick. Corrupt parties wield full Round-1 and Round-2 peeking, equivocation,
reordering, delay, suppression, premature Round-2 delivery, and staggered adaptive
corruption powers.
\item \(\mathsf{SR}\text{-}2\text{-}\mathsf{Skip}\) (\emph{joint partial-Round-1
advance}, Theorem~\ref{thm:imp-skip}): \emph{all} \(n-1\) other parties jointly emit
non-aborting Round-2 messages upon receiving fewer than \(n\) Round-1 messages (without
\(M_n^{(1)}\)) while preserving output liveness for a delayed honest \(P_n\).
Theorem~\ref{thm:imp-skip} proves this joint regime is unconditionally impossible in two
rounds.
\end{enumerate}

Copies, premature data and failed checks are logged; incoming data are buffered unread
until needed; each slot is used at most once. An honest party sends its first batch
atomically on its first valid private input before processing incoming protocol traffic
(treating its own send as locally delivered). In \(\Pi_{\mathrm{base}}\) under
\(\mathsf{SR}\text{-}0\), local acceptance does not bypass the round boundary; in
\(\mathsf{SR}\text{-}1\) (Corollary~\ref{cor:sr1}) and
\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\)/\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P}\)
(Section~\ref{sec:sr}), honest parties bypass the global clock barrier and emit Round~2
immediately upon locally accepting all \(n\) Round-1 messages. Only an open Round-1
phase admits a first-packet check. Acceptance, rejection or close ends that phase;
subsequent copies are logged, never grounds for reopening it or undoing a send.
If an honest party detects
an invalid Round-1 batch---whether syntactically malformed or cryptographically invalid,
while its own Round-2 broadcast slot is still empty prior to Round-2 issuance---it closes
local progress permanently, outputs explicit \(\bot\), and in Round-2 broadcast models
(\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\) and \(\mathsf{SR}\text{-}1\))
atomically seals its empty Round-2 broadcast slot (\(\mathrm{EMPTY}\to\bot_{\mathrm{seal}}\))
irrevocably so that even subsequent adaptive corruption cannot populate that slot. If a
party instead detects an invalid Round-2 batch after its own immutable Round-2 message has
already been issued, it does \emph{not} overwrite its occupied Round-2 slot; it simply
closes locally and outputs explicit \(\bot\) (and in Round-2 broadcast close models every
still-unnotified honest party evaluates the same immutable vector at close and rejects
simultaneously). A wait is neither a rejection nor a seal. Missing traffic can leave
progress \(\mathsf{pending}\) (or
resolve to \(\bot\) via default \(\bot_{\mathrm{seal}}\) at synchronous Round-2 broadcast
close under \(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\)). There are no extra
acknowledgments; under prompt delivery these are two synchronous rounds, and all
concurrent claims permit arbitrary scheduling at activation boundaries.

The broadcast board transports only public strings together with the reserved sentinel
\(\bot_{\mathrm{seal}}\) for Round-2 broadcast slots. A corrupt party may occupy its own
empty slots even prematurely, \emph{unless} that slot was already irrevocably occupied by
an honest message or an honest \(\bot_{\mathrm{seal}}\) marker prior to corruption.

\paragraph{Eligibility and board order.}
For analysis, a posted packet becomes \emph{eligible} for extraction and verification once
it is posted and every earlier batch in that record is publicly complete and valid.
Process newly eligible packets in board order, breaking ties by phase and identity. This
order is computable purely from public data. An honest party may wait for local receipt
of a complete batch before verifying any of it. The board posts neither private
extraction status nor internal failure flags. In particular, even a partial batch can
create irreversible simulation obligations before the round closes.

\subsection{Ideal service and security experiments}\label{sec:1.2}

\paragraph{Inputs, outputs, and aligned abort interfaces.}
For each registered record, the ideal circuit service locks at most one valid private
input per identity and leaks only submission status and public lengths. An honest input
stays locked after corruption. The simulator may supply or withhold an input for any
vacant corrupt identity; because a corrupt private proposal has no separate irrevocable
public receipt, the simulator may wait until a valid corrupt first packet is extracted.
Once all inputs are locked, the ideal service evaluates the circuit once, computing the
output vector \(y=(f_1(x),\dots,f_n(x))\) (distinct identities may receive distinct
private outputs), stores all outputs privately, and makes the outputs of currently corrupt
identities immediately available to the simulator (and similarly upon any later
corruption, even before local delivery). Each honest identity \(P_r\) receives \emph{at
most one} terminal output from \(\{f_r(x),\bot\}\), remaining \(\mathsf{pending}\) if no
terminal notification is issued. We distinguish three exact abort interfaces aligned with
the transport model:
\begin{itemize}
\item \textbf{\(\mathcal F_{\mathrm{MPC}}^{\mathrm{sel}}\) (selective abort;
\(\mathsf{SR}\text{-}0\) with per-receiver suppression and
\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P}\), Theorem~\ref{thm:sr2p2p}):} Independently
for each honest \(P_r\), the simulator may issue \((\mathsf{deliver}, r)\) (delivering
\(f_r(x)\) once evaluated), \((\mathsf{abort}, r)\) (delivering explicit \(\bot\),
admissible before or after evaluation---matching local rejection of invalid packets,
transcript mismatches, failed signatures or proofs, \(a_i=0\), or all-bad groups), or no
command (leaving \(P_r\) \(\mathsf{pending}\) indefinitely---matching missing traffic).
\item \textbf{\(\mathcal F_{\mathrm{MPC}}^{\mathrm{agrmt}}\) (agreement among completed
verdicts; \(\mathsf{SR}\text{-}1\) and \(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\)
under indefinite Round-2 suppression):} The first terminal notification latches its
\emph{type} for this record, success or abort, even if the recipient is later corrupted.
Only individual notifications of that type are then allowed: a successful delivery
returns the recipient's own \(f_r(x)\), and abort returns \(\bot\). Early rejection
latches abort. No party is notified twice; a wait leaves the latch unchanged.
\item \textbf{\(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\) (unanimous abort;
\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\) Theorem~\ref{thm:sr2p2pbc} and
\(\mathsf{SR}\text{-}1\) Corollary~\ref{cor:sr1} under synchronous Round-2 broadcast close
with default \(\bot_{\mathrm{seal}}\)):} Each record has a monotone flag \(\mathsf{ABORTED}\)
initialized to \(\mathsf{false}\). Before Round-2 close, the simulator may issue
\((\mathsf{early\text{-}abort}, r)\) for any honest \(P_r\) that actively rejects invalid
Round-1 traffic, setting \(\mathsf{ABORTED}\gets\mathsf{true}\) and delivering explicit
\(\bot\) to \(P_r\) immediately. At Round-2 close, the simulator must issue either
\((\mathsf{abort\text{-}all})\) (delivering explicit \(\bot\) to every remaining honest
party; mandatory whenever \(\mathsf{ABORTED}=\mathsf{true}\), and always admissible even
when \(\mathsf{ABORTED}=\mathsf{false}\) or on a retained exceptional stop prior to close)
or \((\mathsf{deliver\text{-}all})\) (delivering each remaining honest party's own
\(f_r(x)\) simultaneously; permitted \emph{only} when \(\mathsf{ABORTED}=\mathsf{false}\)
and all honest inputs are locked).
\end{itemize}
\emph{Identifiable abort} (\(\mathsf{IA}\)) remains outside \(\Pi_{\mathrm{base}}\) and
\(C_{\mathrm{SR}}(\Pi_{\mathrm{base}})\) due to probabilistic coin-bias blame ambiguity
in Sections~\ref{sec:8}--\ref{sec:9} and hidden \(a_i=0\) checks in~\eqref{eq:44};
moreover, general dishonest-majority \(\mathsf{IA}\) is unconditionally excluded in
two-round \(\mathsf{P2P}\)-only protocols for \(n\ge 4, t\ge\lceil n/2\rceil\)
(Theorem~\ref{thm:imp-p2p}) and already excluded in two-round \(\mathsf{P2P{+}BC}\)
by~\cite[Theorem~3.9]{cgz}. Under faithful honest progress, all parties finish except with
negligible correctness error.

\paragraph{Exposure.}
Between atomic activations, the adversary may issue permanent adaptive corruption
commands respecting the survivor bound. In the real execution, corruption returns the
identity's entire state across all records: inputs, all raw fair bits drawn on demand
(with independent unused suffixes if represented), intermediate computations, local
failure and buffer logs, ignored calls and locally obtained outputs. Events are indexed
for merging concurrent sessions; no extra private-work or timing leakage occurs. In the
ideal execution, corruption permanently transfers control and reveals to the simulator the
identity's prior private calls (including ignored calls), inputs, and all available
outputs---including a computed but \emph{pending} output whose local delivery was
suppressed (or delivering it to the simulator once evaluation later occurs). The
simulator presents the internal adversary with the \emph{party} history containing only
outputs actually obtained locally; pending-output leakage to the simulator never creates
a fictitious local delivery.

\paragraph{Real, ideal and hybrid experiments, and interface-aligned stop continuations.}
The real experiment wires together the environment \(\mathcal Z\), adversary
\(\mathcal A\), real parties, transport functionalities and fresh family-local setup
\(\mathcal G_{\rm loc}\). In the ideal experiment, dummy parties relay private inputs and
outputs to the ideal service, and the straight-line simulator \(\mathcal S\) runs
\(\mathcal A\) internally, emulates \(\mathcal G_{\rm loc}\) and the transport channels,
relays admissible corruption requests, and forwards all quantum communication between
\(\mathcal A\) and \(\mathcal Z\) unchanged. In every experiment (real, ideal, or
intermediate hybrid), the outcome probability is the probability that \(\mathcal Z\)
outputs \(1\) under the same final classical or efficient quantum measurement of its
reference register; a missing decision when the clock expires counts as \(0\).

Several intermediate hybrids and the simulator include explicit private \emph{exceptional
stops} (events \textsf{S+} and \textsf{E} in Sections~\ref{sec:7.3}--\ref{sec:7.4},
binding/value mismatches and all-hit lists in Section~\ref{sec:13.1}, core-decoding replay
stops in Section~\ref{sec:13.2}, bad-group check collisions in Section~\ref{sec:15.2}, and
explanation failure in Section~\ref{sec:15.3}). We fix a uniform
\emph{interface-aligned stop continuation} for every exceptional stop (with \(\mathcal Z\)
always free to finish up to its clock, outputting \(0\) on clock expiry): upon triggering
any stop, the emulated family halts all further protocol state transitions, emits no
further simulated network messages, proof actions, or corruptions (ignoring subsequent
corruption and delivery commands identically on both sides of each comparison), and
forwards external quantum messages cleanly. Under
\(\mathcal F_{\mathrm{MPC}}^{\mathrm{sel}}\) and
\(\mathcal F_{\mathrm{MPC}}^{\mathrm{agrmt}}\), it issues no further ideal deliveries
(pure absorbing silence, leaving remaining honest parties \(\mathsf{pending}\)). Under
synchronous-close \(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\)
(Theorem~\ref{thm:sr2p2pbc} and Corollary~\ref{cor:sr1}), the only exceptions to
silence are outstanding closes. A family stop sets an abort obligation for \emph{each}
unanimous record whose close decision is still open. An atomic close first defaults
empty slots and runs the final eligible checks, then decides, then releases terminal
notifications, with no intervening exterior activation. A stop in those checks is
before the decision: discharge this record's obligation on this very tick. For every
other open record keep its flag until its own tick, even if the ticks differ. Discharge
once by \((\mathsf{abort\text{-}all})\) in the ideal service or explicit \(\bot\) on
the corresponding honest ports in the drivers. Skip previously notified recipients;
never revoke a verdict. A stopped record needs no more checks. A tick not reached
before clock expiry causes no command. This
continuation uses no secret inputs or trapdoors, is always admissible under the mandatory
close rule of \(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\), and preserves exact equality
between the final hybrid and the ideal simulator on every branch including retained stops.
Comparison drivers may execute the honest ports and thus see classical inputs; the online
simulator sees only the specified ideal leakage. Neither the honest parties nor the
simulator takes the environment's clock as input.

\paragraph{Interactive-machine runtime convention.}
Fix a security parameter \(\lambda\). Over any finite execution prefix, let \(B\) count
one work token per external activation plus the total encoded bit length of all external
inputs written to the family's ports (registrations, private inputs, delivery commands,
corruption commands, and invalid attempts), together with the actual wire lengths of
quantum messages exchanged at the external boundary. Every registered layout is charged
for its materialized roster, circuit, names, and input/output widths rather than a
compact integer encoding of their sizes, and incoming lengths are verified before
allocating memory. Neither internal messages nor the machine's own outputs grant fresh
work tokens.

The emulated family runs in at most a fixed polynomial \(P(\lambda+B)\) elementary steps
(counting classical operations, quantum gates, measurements, memory initialization and
copying) across every finite prefix. A clocked adversary \(\mathcal A\) and clocked
environment \(\mathcal Z\) have respective fixed polynomial bounds
\(p_{\mathcal A}(\lambda)\) and \(p_{\mathcal Z}(\lambda)\) on their own total work
across all activations, including message writing. For the simulator \(\mathcal S\)
running one internal copy of \(\mathcal A\), charge the adversary's commands as external
inputs to the emulated family rather than new tokens at the outer boundary: if
\(\mathcal A\) executes \(a \le p_{\mathcal A}(\lambda)\) steps, it issues at most
\(a\) commands of total length at most \(a\), so the joint runtime of \(\mathcal S\) is
bounded by \(a + P(\lambda + B + a)\), where \(B\) counts only outer boundary traffic.
Because \(a \le p_{\mathcal A}(\lambda)\), this is an interactive polynomial bound
independent of \(p_{\mathcal Z}\). Every registered layout expands by a fixed
polynomial (Section~\ref{sec:12.4}), each role has at most two broadcast slots, the
private prefix tree materializes only actually certified paths, eligibility scans cost
only a polynomial in explicit data, and every conditional sampler is strictly capped
(Section~\ref{sec:2}); hence strict polynomial time holds over every prefix, including
stalled or partial executions. Only the reduction driver \(D\) of
Section~\ref{sec:16.1}, constructed for a fixed clocked pair \((\mathcal A,\mathcal Z)\),
uses a worst-case polynomial bound \(S\) to size its single LWE challenge array.

\subsection{Quantum composition convention}\label{sec:1.3}

The adversary \(\mathcal A\) and environment \(\mathcal Z\) are arbitrary clocked QPT
interactive quantum machines that may share arbitrary initial entanglement, purify their
own internal operations, exchange arbitrary quantum states across their shared interface,
and retain quantum memory across concurrent sessions. Every classical port of the
protocol family---control, local setup, honest input/output, ideal functionality,
corruption, and broadcast transport---applies a complete computational-basis projective
measurement to the full canonical encoding of each transmitted classical string
(including invalid submissions). No party purification or coherent superposition oracle
for any honest party is provided. The initial joint quantum state of
\((\mathcal A,\mathcal Z)\) is independent of fresh honest coins, setup and the LWE
challenge. Allowing arbitrary polynomial-size non-uniform quantum advice requires Plain
LWE hardness with the same advice convention; efficiently preparable initial states can
instead be folded directly into the uniform decision driver \(D\).

For the hybrid analysis, place the entire exterior---environment, reference register,
adversary quantum workspace, and any outer calling protocols---on one side of a
bipartite cut, and index its subnormalized density operators by classical histories
(refined by private classical variables when needed). Measuring a classical message block
\(\sum_{i,j}|i\rangle\langle j|\otimes X_{ij}\) yields the diagonal block \(X_{ii}\) on
outcome \(i\). Between classical activations a quantum instrument describes the
exterior's evolution. Its completely positive, trace-nonincreasing maps sum to a
trace-preserving map when termination is included. Aligned equal blocks under identical visible classical
transition kernels produce identical successor blocks. Replacing a classical draw on a
common block \(X\) from distribution \(p\) to \(p'\) preserves \(\min(p_a,p'_a)X\) on
each matched successor, losing total trace at most
\(\operatorname{tr}(X)\operatorname{TV}(p,p')\), which directly bounds any eventual
measurement probability difference. The same trace bound applies to coupled private
descriptions whose future visible kernels agree; hidden variables may be deferred by
marginalization up to their first visible use, provided conditional completion preserves
the joint law with all prior visible data.

Costs are summed before averaging over the original distribution of any reused key.
The cost of stopping at the first exceptional event is bounded by the probability of
reaching it under the comparison law. For signed comparisons (Section~\ref{sec:7.4}), the two continuations
have identical final-bit expectations off the first event, so their difference equals the
difference of expectations with both bits multiplied by the event indicator. Every
decision driver runs just one continuation. The blocks describe the analysis: the
driver neither reads a density matrix nor guesses a branch. Replaying a classical log
would not restore an entangled exterior. The driver has no need to invert its evolution
or obtain another copy of the initial state.

\paragraph{Relation to Canetti UC and Unruh's quantum UC.}
We use Canetti's real/ideal comparison~\cite{canetti} with Unruh's quantum interactive
machines~\cite{unruh}, measured classical protocol ports and family-local setup
\(\mathcal G_{\rm loc}\). Classical ports alone do not justify lifting a classical proof.
Unruh's computational lifting theorem \cite[arXiv version, Theorem~18]{unruh} assumes
QPPT classical-UC emulation and quantifies the corruption patterns in advance.
Here a measurement on retained quantum memory may determine the next corruption.
Rather than invoke lifting, Sections~\ref{sec:13}--\ref{sec:16} carry that memory
through the hybrids in a direct reduction to QPT Plain decision-LWE.
Section~\ref{sec:16.3} absorbs a QPT caller into the environment at the measured
ports. This proves composition for the entire local family, not for an independently
accessible global CRS~\cite{cdpw} or coherent access to honest parties.

\subsection{Road map, two-round mechanism, and algebraic antecedents}\label{sec:1.4}

Even with a common first board, a party cannot use a peer's second message to form
its own. In the initial four-round version~\cite{pw}, the garbled table waited for a public sum of
quadratic openings and a second transfer layer. Our intermediate three-round refinement
compressed rounds three and four by publishing randomized polynomial coefficients
\eqref{eq:26}--\eqref{eq:27} together with parallel candidate multiplications
\eqref{eq:31}--\eqref{eq:36}, leaving a third broadcast for the directed-pad masked
contributions~\eqref{eq:38}. Moving those contributions unchanged into round two fails
outright, because each contribution depends on an incoming directed pad and on public
vote coefficients fixed only by peers' second packets (Section~\ref{sec:limits}).

\paragraph{The offset arrives too late.}
Consider three distinct parties \(i,j,l\) and a cubic cross-term
\(2^b X_i [Y_j]_b Z_l\) over \(R=\mathbb Z_q\). A digit selection yields
\(v = r + 2^b X_i [Y_j]_b\) at \(j\), so the parties need additive shares of
\(v Z_l - r Z_l\). Each vote record carries a first-round vector \(V\) and a second-round
offset \(d_0\); with private opening \(s\), the half-circle decoding bit is
\[
  \sum_{d'\in R}[d_0=d']\,\bigl[(s^T V+d')\bmod q\in[q/2,q)\bigr].
\]
For every candidate \(d'\in R\), party \(l\) can supply a separately masked matrix
product for its private scalar \(Z_l\) times the bracketed bit. Yet both the actual
coefficients \(d_0\) and the selected matrices become available only in round two.
Requesting outer matrix factors for the literal bits of \(d_0\) in round one would
require knowing a peer's first-round request before round one finishes.

\paragraph{Nested \(\mathrm{GL}_3(\mathbb F_2)\)-in-\(\mathrm{UT}_D(\mathbb Z_q)\) addressing.}
The offset need not be known when the requests are made. What matters is that one
public argument will select the requests to answer. Each party therefore
commits in round one to its entire core arithmetic state \emph{and all reserved core
answer coins}. Once the first batch is publicly complete and valid---an analytical event
called \emph{lock} (which requires no protocol message)---all public core first fields,
prefix roots \(X_t\), and public vote corrections form a single public argument \(P\).
Together with the reserved tape it fixes each core answer \(b_i = F_i(P)\) in
\eqref{eq:43}. Because every individual output bit of \(b_i\) has a logarithmic-depth
Boolean formula, party \(i\) encodes each output bit of~\eqref{eq:43} before round one
as a randomized product in the fixed inner group \(\Gamma = \mathrm{GL}_3(\mathbb F_2)\)
(order \(168\)), storing at most two formal matrix alternatives per position (indexed by
a single bit of \(P\)) and posting separate outer transfer requests for \emph{both}
formal addresses in round one.

In round two, \(P\) is fixed, so party \(i\) releases
\(b_i\), the active \(\mathrm{GL}_3(\mathbb F_2)\) factor sequence \(w_i\), and the
active outer receiver tapes. Simultaneously, each party evaluates its padded output
contribution \(g_i = (a_i, a_i u_i^{\rm dec})\) in~\eqref{eq:44} as a randomized
block-matrix product in the growing outer upper-unitriangular group
\(\mathrm{UT}_D(\mathbb Z_q)\), answering only the active outer transfer requests of its
peers. A block-commutator identity~\eqref{eq:46} keeps the outer word length polynomial
even for balanced products of polynomial-dimension matrices without feeding any long
matrix product back into a Boolean bit test. Table~\ref{tab:timeline} summarizes the
execution of one record.

\begin{table}[ht]
\centering\small
\caption{Information flow and protocol actions in one record. \emph{Lock} is an
analytical event at public completion of a valid first batch and uses no message.}
\label{tab:timeline}
\medskip
\begin{tabularx}{\linewidth}{@{}P{.18\linewidth}Y@{}}
\toprule
Boundary & Information and action \\
\midrule
First enqueue & Each party uses only its own input, CRS, and fresh coins. It posts its core first fields (Sections~\ref{sec:6}--\ref{sec:11}), commitments covering its full core state and reserved answer coins, and outer transfer requests for both formal addresses of~\eqref{eq:45}. No peer input is used. \\
\addlinespace
Lock & All first packets are fixed, including rushing corrupt packets. The public argument \(P\) and all active addresses for Section~\ref{sec:12} are determined; each party's committed first state fixes its core answer \(b_i = F_i(P)\). \\
\addlinespace
Second enqueue & Each party posts \(b_i\), the active \(\mathrm{GL}_3(\mathbb F_2)\) factors \(w_i\), the active outer receiver tapes, and the direct factors and active outer \(\mathrm{UT}_D(\mathbb Z_q)\) answers for~\eqref{eq:44} using fresh outer coins. \\
\addlinespace
Local output & Packet verification, active-factor checking, outer decoding, outer matrix multiplication, group selection, polynomial decoding and garbled evaluation proceed locally with no further broadcast. \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Which distributions are exact?}
Corruption reveals the coins behind a product, not just its value. The algebraic
inverses in~\eqref{eq:34}, \eqref{eq:45}, and~\eqref{eq:47} and the combinatorial fiber
counts \(168^{m-1}\) (for \(\mathrm{GL}_3(\mathbb F_2)\)), \(q^{\binom{D}{2}(m-1)}\)
(for \(\mathrm{UT}_D(\mathbb Z_q)\)), \(q^{s_0(h'-1)^2}\) in~\eqref{eq:40}, and
\(q^{s'(h'b'-1)}\) in~\eqref{eq:42} are \emph{exact} within the intermediate
uniform-mask hybrids. The complete simulator does \emph{not} reproduce the real raw-tape
distribution with zero statistical error: moving from the honest discrete samplers to
those uniform-mask hybrids incurs explicit negligible statistical charges---for example,
reducing \(\rho+8\) fair bits modulo \(168\) has total variation distance strictly below
\(2^{-\rho}\) (concretely \(13/1344 < 2^{-4}\) at \(\rho=4\), since
\(4096 = 24\cdot 168 + 64\))---alongside LWE noise clipping, wide-mask conditioning, and
rejection caps, all accounted for explicitly in the \(2^{32} S^6 2^{-\rho}\) residual of
the Base Theorem (and Theorems~\ref{thm:sr2p2p}--\ref{thm:sr2p2pbc} and
Corollary~\ref{cor:sr1}).

\paragraph{Algebraic antecedents.}
Ben-Or and Cleve~\cite{bc} proved that polynomial-size algebraic formulas over
arbitrary rings can be computed by polynomial-length straight-line programs over three
registers. We use elementary matrices and commutators for the local realization.
Kilian~\cite[\S\,2.3]{kilian} randomizes width-five permutation programs. In our
group notation adjacent factors share a mask: \(B_{h-1}^{-1} T_h B_h\). The interior masks
are independent; with fixed endpoints the sequence law depends only on the product.
The conditional inversions below are proved here. The first-round formal-addressing
structure in~\eqref{eq:45} is directly indebted to the commitment-circuit technique of
Benhamouda, Lin, Polychroniadou and Venkitasubramaniam~\cite{blpv}. Our contribution
is the \emph{nested, addressed composition}: the \(\mathrm{GL}_3(\mathbb F_2)\) programs
for reserved-coin core answers supply addresses inside the \(\mathrm{UT}_D(\mathbb Z_q)\)
block-commutator programs. Delayed arithmetic tapes and extraction proofs for
authenticated slots let us analyze this composition directly, with one \(K=16\)
argument across concurrent records rather than a black-box adaptive garbling compiler.

\paragraph{Organization and notation.}
Sections~\ref{sec:2}--\ref{sec:11} present the primitives and core cubic computation
adapted from~\cite{pw}, upgraded in Section~\ref{sec:7} to the five-domain hash matrix
\(H_0\) of width \(4h^2+3\) and unified stop event \textsf{S+}. Section~\ref{sec:12}
specifies the nested \(\mathrm{GL}_3(\mathbb F_2)\)-in-\(\mathrm{UT}_D(\mathbb Z_q)\)
base protocol \(\Pi_{\mathrm{base}}\), both packet relations, and the correctness
bound~\eqref{eq:48}. Sections~\ref{sec:13}--\ref{sec:15} give the adaptive erasure-free
simulation across all disclosure timings, and Section~\ref{sec:16} establishes the
\(K=16\) single-execution reduction and quantum-UC composition for the Base Theorem.
Section~\ref{sec:sr} introduces the super-rushing compiler \(C_{\mathrm{SR}}\), proves
Lemma~SR-1, Theorems~\ref{thm:sr2p2p} and~\ref{thm:sr2p2pbc}, Corollary~\ref{cor:sr1},
and the streamlined impossibility boundaries (Theorems~\ref{thm:imp-p2p}
and~\ref{thm:imp-skip}), and summarizes the complete classification and residual scope.
Section~\ref{sec:limits} separates the model-specific one-round lower bound from three
narrow obstruction examples, and Section~\ref{sec:checks} summarizes the accompanying
deterministic verifier. Throughout, \(n\) counts parties and \(\lambda\) is the LWE
dimension. The following symbols have local meanings.

\smallskip
\noindent\begin{tabularx}{\linewidth}{@{}lY@{}}
\toprule
Symbol & Reading by context \\
\midrule
\(d, P\) & An input color, not a matrix height; a vote position, not the whole public argument of Section~\ref{sec:12}. \\
\(T,T_i,T_h(d)\) & Quadratic openings; sender \(i\)'s framed transcript; factor at word position \(h\) and alternative \(d\). \\
\(H,E\) & Mask bound and private matrix in the construction; hidden and exposed sets at lock. The stop \textsf{E} concerns extraction. \\
\(G_0,C\) & A group count or the initial game; a proof prefix, distinct from the masked bundle \(C_i\) in~\eqref{eq:52}. \\
\bottomrule
\end{tabularx}

\paragraph{Equation index.} Numbers are stable identifiers, not execution times.
After~\eqref{eq:16} come~\eqref{eq:26}--\eqref{eq:27} in Section~\ref{sec:6.4},
then~\eqref{eq:17}--\eqref{eq:25} and~\eqref{eq:28}--\eqref{eq:38}. Similarly,
equations~\eqref{eq:43}--\eqref{eq:49} appear in Sections~\ref{sec:12}--\ref{sec:13}
ahead of~\eqref{eq:39}--\eqref{eq:42} in Sections~\ref{sec:14}--\ref{sec:15}, and
equations~\eqref{eq:50}--\eqref{eq:54} appear in Section~\ref{sec:sr}.

\subsection{Related work, round-complexity comparison, and impossibility reconciliation}\label{sec:1.5}

Two rounds alone do not specify what a sender knows at its second send, what it
must disclose later, or when a receiver may stop waiting. Earlier work already
gives two-round adaptive UC MPC from LWE, erasure-free adaptive protocols and
single-CRS adaptive protocols in two rounds. Table~\ref{tab:prior} compares the
models in which these and related results hold. The comparisons are not premises
of our proof; Section~\ref{sec:2} states its only computational assumption.

\begin{table}[p]
\centering\scriptsize
\caption{Comparison with selected impossibility results and MPC constructions. Round
counts reflect the stated communication and setup model. UC denotes universal
composability; NIZK denotes noninteractive zero knowledge; GOD denotes guaranteed output
delivery.}
\label{tab:prior}
\smallskip
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{0.96}
\begin{tabularx}{\linewidth}{@{}P{.25\linewidth}P{.16\linewidth}Y@{}}
\toprule
Work & Rounds & Model, assumptions, and relevant distinction \\
\midrule
Garg et al.~\cite{gmpp} & 3 impossible & Plain model, black-box simulation of
superlogarithmic coin flipping under simultaneous messages and rushing; simulator has no
simulatable local CRS. \\
\addlinespace[1pt]
Halevi et al.~\cite{hhpv} & 4 & Plain-model malicious general MPC from polynomial-time
assumptions with black-box simulation. \\
\addlinespace[1pt]
Benhamouda--Lin~\cite{bl}; Garg--Srinivasan~\cite{gs} & \(k\ge 2\); 2 & Static
malicious CRS protocols: semi-malicious OT plus NIZK / static malicious UC OT. \\
\addlinespace[1pt]
Ananth et al.~\cite{acgj}; Badrinarayanan et al.~\cite{bjms}; Badrinarayanan et al.~\cite{bmmr}
  & 2 (abort); 3 (GOD) & Honest majority. Solitary GOD has a three-round boundary
  for \(n/3\le t<n/2\) with broadcast and no PKI. \\
\midrule
Dachman-Soled et al.~\cite{dkr} & Constant & Classical erasure-free adaptive UC MPC,
supporting even all-party corruption (\(t\le n\)). \\
\addlinespace[1pt]
Damg{\aa}rd et al.~\cite{dpr} & 3 & Classical adaptive UC MPC (\(t\le n-1\)) from LWE,
adaptive UC NIZK and distributed key setup. \\
\addlinespace[1pt]
Benhamouda et al.~\cite{blpv} & 2 & Classical malicious erasure-free adaptive UC MPC
(\(t\le n\)) from DDH, QR or LWE; formal proof uses per-session local CRS (\S\,2.4 leaves
single CRS to future work). \\
\addlinespace[1pt]
Cohen--shelat--Wichs~\cite{cswichs} & 2 & Sublinear adaptive SFE from adaptive LWE plus
subexponential iO or erasures; separate threshold-PKI variant. \\
\addlinespace[1pt]
Canetti--Sarkar--Wang~\cite{csw} & 2 & Classical single-CRS adaptive UC MPC (ePrint \S\,8.4,
Theorem~10) from DDH; OT setup lists static subsession IDs in advance. \\
\addlinespace[1pt]
Quach~\cite{quach} & 2 (OT) & Reusable-CRS two-round UC OT from LWE with subexponential
modulus-to-noise ratio; dual-mode theorem is static. \\
\addlinespace[1pt]
Alamati et al.~\cite{amps} & 2 & Classical malicious adaptive MPC from CDH, LPN or
isogenies, discussing post-quantum alternatives. \\
\midrule
Canetti~\cite{canetti}; CDPW~\cite{cdpw}; Unruh~\cite{unruh} & Frameworks & Classical UC,
global-CRS commitment barrier, and quantum UC (arXiv Theorem~18 requires QPPT
classical-UC premise). \\
\addlinespace[1pt]
Agarwal et al.~\cite{abgkm}; Liang et al.~\cite{lpy} & Constant & Plain-model
post-quantum MPC: mildly superpolynomial vs. polynomial quantum LWE, each with
a circular-security condition. \\
\addlinespace[1pt]
Chatterjee et al.~\cite{clpy}; Goyal et al.~\cite{glpty} & Poly / const & Fully
black-box post-quantum MPC (constant rounds for \(\epsilon\)-simulation); plain-model
concurrent SPS post-quantum 2PC (two-round result is specialized ZK). \\
\addlinespace[1pt]
Bartusek et al.~\cite{bckm} & 5 or 4 total & Multiparty \emph{quantum} computation in
the CRS model (3 or 2 online rounds); quantum functionalities. \\
\addlinespace[1pt]
Agarwal et al.~\cite{ajsw}; Afshar--Goyal~\cite{ag}; Abram--Datta~\cite{ad} & 2 &
Reusable/succinct computation: bounded-depth SMS, succinct MK-FHE, or static
semi-honest reusable-input SMS with private seed channels. \\
\addlinespace[1pt]
Asharov et al.~\cite{acci}; Chandramouli~\cite{chandramouli} & Compilers & Super-rushing
MPC (``peeking into the future'') and concurrent composition with adaptive inputs (extra
synchronization rounds; distinct from two-round adaptive party corruption). \\
\addlinespace[1pt]
Ciampi--Ravi--Zou~\cite{crz} & Round-preserving & Compilers for \emph{static} malicious
super-rushing MPC (private P2P Round~1; selective, unanimous via signatures, and IA via
NIKE/NIZK); classical security, not adaptive erasure-free quantum UC or \(K=16\). \\
\addlinespace[1pt]
Cohen--Garay--Zikas~\cite{cgz}; DMRSY~\cite{dmrsy}; DRSY~\cite{drsy} & 2-round bounds &
Broadcast-optimal two-round MPC: unanimous-abort impossibility without R2 BC
(\cite[Thm.~3.3]{cgz}, \cite{dmrsy}), dishonest-majority \(\mathsf{IA}\) impossibility in
\(\mathsf{P2P{+}BC}\) (\cite[Thm.~3.9]{cgz}), static \(\mathsf{BC{+}BC}\) \(\mathsf{IA}\)
(\cite[Cor.~1.1]{cgz}), and asynchronous P2P message-deprivation barriers~\cite{drsy}. \\
\midrule
Peng--Wu~\cite{pw,pw120} & 4 / 2 BC & Initial four-round and two-broadcast ordinary-rushing
versions in the same local-CRS Plain-LWE model with \(K=16\). \\
\addlinespace[1pt]
This work (v1.3.0) & 2 total & Full two-round \emph{super-rushing}
(\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P}\), \(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\),
and \(\mathsf{SR}\text{-}1\)), single local CRS, erasure-free adaptive quantum UC,
Plain LWE, zero ROM/QROM, single-execution \(K=16\). \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Reconciliation with GMPP (plain-model lower bound).}
Garg, Mukherjee, Pandey and Polychroniadou~\cite[Lemma~2]{gmpp} prove that three
simultaneous-message rounds are impossible for black-box simulatable coin flipping of
\(\omega(\log\lambda)\) coins in the plain model, via a rescheduling reduction to the
nonsimultaneous lower bound, even when adversaries rush. This rules out three-round
plain-model black-box MPC. Our two-round upper bound does not contradict~\cite{gmpp}
because our simulator possesses a materially different resource: it generates a
\emph{simulatable, protocol-local uniform CRS} (\(\mathcal G_{\rm loc}\)) with private
trapdoors for the entire protocol family, and uses those trapdoors throughout the
comparison. The plain-model bound of~\cite{gmpp} grants no such setup resource to the
simulator. Halevi, Hazay, Polychroniadou and Venkitasubramaniam~\cite{hhpv} give the
matching four-round black-box protocol in the plain model.

\paragraph{Reconciliation with global setup (CDPW) and super-rushing literature (ACCI, CRZ, Chandramouli).}
Canetti, Dodis, Pass and Walfish~\cite[ePrint, Theorem~3.1]{cdpw} exclude bilateral
terminating GUC commitment with only the shared global CRS, even with authenticated
communication. Their Section~3.2 discusses the related deniability problem for zero
knowledge. This is not an exclusion of all shared setups. As formalized in
Section~\ref{sec:1.1}, our CRS \(\mathcal G_{\rm loc}\) belongs solely to the protocol
family: every registered record reuses it and the simulator emulates its public string
across all records jointly, but no external protocol has independent authenticated read
access to \(\mathcal G_{\rm loc}\). Independently fixed external access would invalidate
the key substitutions of Sections~\ref{sec:7} and~\ref{sec:13}; we make no global-setup
UC claim.

Asharov, Chandramouli, Cohen and Ishai~\cite{acci} formalized super-rushing in
information-theoretic MPC. Chandramouli~\cite{chandramouli} adds start and end
synchronization to a black-box straight-line setting for concurrent composition.
Adaptive inputs are distinct from adaptive party corruption. Most closely related
are Ciampi, Ravi and
Zou~\cite{crz} (revised December~16, 2026), who construct round-preserving compilers for
super-rushing MPC over private point-to-point Round-1 channels (\cite[\S\,2]{crz}),
with broadcast from round two in their compiler statements: selective abort
(Theorem~2), unanimous abort via signatures (Corollary~1), and preservation of
identifiable abort via CRS, NIKE and NIZK (Theorem~3). Their Table~1 includes
two-round CRS instantiations. The principal compiler theorems of~\cite{crz} address
\emph{static} malicious corruption in a classical real/ideal experiment. In
Theorems~\ref{thm:sr2p2p} and~\ref{thm:sr2p2pbc}, a sender honest at issue may have to
reveal every coin before a peer receives its first packet. We allow permanent adaptive
malicious corruption (\(t\le n-1\)) and prove straight-line computational quantum UC with
single-execution Plain-LWE loss \(K=16\). Our compiler uses equivocable two-point affine
pads bound to transcripts and five-domain LWE-hash Merkle/Lamport authentication.
It does not invoke their compilers or achieve identifiable abort.

For Cohen--Garay--Zikas~\cite{cgz} the numbering here is the revised ePrint's:
Theorems~3.3 and~3.9 and Corollary~1.1 correspond to Theorems~1 and~7 and
Corollary~1 in the proceedings. The weak detectable broadcast bound of
Damg{\aa}rd et al.~\cite{dmrsy} and the message-dependence condition of
Damg{\aa}rd et al.~\cite{drsy} concern different experiments. The specializations
here adapt proof ideas, not the full quantifiers of those results.

\paragraph{Model-specific one-round lower bound.}
Section~\ref{sec:limits} separates three obstructions to particular shortcuts from a
lower bound on general MPC. Proposition~\ref{prop:one-round} rules out even static
semi-honest privacy with nontrivial correctness for one simultaneous broadcast given
only a public CRS and independent private coins. For 1-out-of-2 OT the sender's
message cannot depend on the receiver's choice. This obstruction does not cover
pre-established private correlations or two rounds without broadcast.

\paragraph{Threshold, delivery and static two-round baselines.}
In the static CRS setting, Benhamouda and Lin~\cite{bl} (EUROCRYPT 2018) construct
\(k\)-round MPC from \(k\)-round semi-malicious OT and NIZK for \(k\ge2\) (Corollary~1.3),
and Garg and Srinivasan~\cite{gs} (EUROCRYPT 2018) construct two-round malicious MPC from
two-round static malicious UC OT. For honest majority (\(t < n/2\)), Ananth,
Choudhuri, Goel and Jain~\cite{acgj} give two-round abort from one-way functions
and three-round broadcast GOD from ZAPs and public-key encryption. Badrinarayanan, Jain,
Manohar and Sahai~\cite{bjms} realize three-round GOD from LWE, and Badrinarayanan, Miao,
Mukherjee and Ravi~\cite{bmmr} establish a three-round boundary for solitary GOD
(one recipient) with broadcast and no PKI for \(n/3\le t<n/2\). Those works
address honest-majority GOD or static corruption rather than dishonest-majority adaptive
quantum UC with abort.

\paragraph{Classical adaptive UC and CRS reuse.}
Dachman-Soled, Katz and Rao~\cite{dkr} obtain constant-round erasure-free adaptive UC
MPC with setup, even for all-party corruption (\(t\le n\)), whereas our directed-pad and fault-mask
equations require at least one unexposed party (\(t\le n-1\)). Damg{\aa}rd,
Polychroniadou and Rao~\cite{dpr} achieve three-round adaptive UC MPC against \(n-1\)
corruptions from LWE, adaptive UC NIZK, and a distributed key setup; here setup consists
solely of public uniform bits and all slot proofs are constructed and charged inside the
reduction.

Benhamouda, Lin, Polychroniadou and Venkitasubramaniam~\cite{blpv} (TCC 2018) already
achieve two-round malicious adaptive UC MPC for arbitrary corruption subsets from DDH,
QR or LWE using equivocation and randomness explanation without erasures. Their formal
proof uses an independent local CRS per session; \cite[\S\,2.4]{blpv} discusses a
single-CRS extension and explicitly leaves its formal proof to future work, while
footnote~5 of the proceedings version (footnote~9 of the IACR archive copy)
distinguishes single local CRS from global CRS. Their theorem is classical and does not
establish our quantitative single-execution quantum-UC reduction.
Cohen, shelat and Wichs~\cite{cswichs} obtain two-round sublinear adaptive secure
function evaluation under adaptive LWE plus either subexponentially secure
indistinguishability obfuscation or secure erasures
(with an all-but-one variant using threshold PKI, LWE, and NIZK).
Canetti, Sarkar and Wang~\cite{csw} construct DDH-based adaptive UC bit OT and establish
a single-CRS two-round adaptive MPC theorem in \cite[ePrint \S\,8.4, Theorem~10]{csw}
(proceedings \S\,8.3), subject
to a static subsession-ID qualification in which subsession identifiers are listed in
advance in the OT setup; our registrations may choose fresh record names after seeing the
CRS, while relying on immutable authenticated slots and polynomial-modulus Plain LWE.
Quach~\cite{quach} builds reusable-CRS two-round UC OT from LWE with subexponential
modulus-to-noise ratio under static corruption in the dual-mode theorem.
Alamati, Montgomery, Patranabis and Sarkar~\cite{amps} construct two-round malicious
adaptive MPC from CDH, LPN, and isogeny-based assumptions, explicitly discussing
post-quantum instantiations.

\paragraph{Post-quantum, succinct, and quantum-functionality MPC.}
We follow Canetti~\cite{canetti} and Unruh~\cite{unruh} while giving a direct QPT
adaptive proof instead of invoking Unruh's Theorem~18 (Section~\ref{sec:1.3}). In the
plain model against quantum adversaries, Agarwal, Bartusek, Goyal, Khurana and
Malavolta~\cite{abgkm} build constant-round post-quantum MPC under mildly superpolynomial
LWE and circular security, and Liang, Pandey and Yamakawa~\cite{lpy} obtain
constant-round classical and quantum MPC from polynomial quantum LWE with a
QLWE-based circular-security assumption (Corollaries~1 and~2). Chatterjee, Liang, Pandey
and Yamakawa~\cite{clpy} give fully black-box polynomial-round post-quantum MPC and
constant-round relaxed \(\epsilon\)-simulation (whereas our statistical residual is
negligible in \(\lambda\), not a user-selected tolerance). Goyal, Liang, Pandey, Tang and
Yamakawa~\cite{glpty} study concurrent super-polynomial-simulation security in the plain
model; their two-round polynomial-hardness result is public-coin zero knowledge for
\(\mathrm{NP}\cap\mathrm{coNP}\)
rather than general adaptive quantum-UC MPC. Bartusek, Coladangelo, Khurana and
Ma~\cite{bckm} compute \emph{quantum} functionalities in five or four total CRS rounds
(three or two online rounds). Recent two-round succinct protocols address orthogonal
goals: Agarwal, Jain, Srinivasan and Wu~\cite{ajsw} study reusable simultaneous-message
succinct computation (LWE with subexponential modulus-to-noise ratio for two parties;
subexponential iO and LWE for the multiparty result, both depth-bounded).
Afshar and Goyal~\cite{ag} use LWE with a subexponential modulus-to-noise ratio for
leveled fully succinct multi-key FHE and rate-1 simulatable threshold decryption,
with a two-round MPC application using trusted setup. Abram and Datta~\cite{ad} build reusable-input
two-round MPC from LWE under static semi-honest simulation, public reconstruction,
private seed-exchange channels, and a circular LWE variant for unbounded depth. None of
these works establishes our adaptive quantum-UC theorem with constant single-execution
loss.

\paragraph{What replaces the first board?}
In our four-round protocol~\cite{pw} and its ordinary-rushing two-broadcast
refinement~\cite{pw120}, every honest second sender saw the same first batch. With
private first channels, the second round may use point-to-point links
(\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P}\)) or broadcast
(\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\)). Neither ensures that first views
agree. With two broadcasts (\(\mathsf{SR}\text{-}1\)) they do agree on local acceptance,
even without a clock barrier. The proof must explain all three schedules under
permanent adaptive corruption of \(t\le n-1\) parties per roster, with every tape
retained. We first develop the common calculation for polynomial-size classical
circuits under one reusable local CRS. Its straight-line quantum-UC proof at measured
ports gives negligible honest correctness error and single-execution advantage loss
\(K=16\) with residual \(2^{32} S^6 2^{-\rho}\). The same polynomial-modulus, single-secret
Plain decision-LWE assumption suffices in all three cases.

\section{Parameters and elementary estimates}\label{sec:2}

The same modulus must accommodate the openings in a disclosed tape and the public
checks on a packet. We fix the scales together. For integer \(\lambda \ge2\) let
\[
  u=\lceil\log_2 \lambda \rceil,\quad b_\lambda=2^u,\quad
  f=2^{\lceil\log_2(1+u)\rceil},\quad
  \rho=f^2,\quad \delta=2^{-\rho},\quad
  q=2^{128} b_\lambda^6 f^{20},\quad k=\log_2 q .
\]
The LWE samples and the ring arithmetic share this modulus. Boolean calculations
such as those in Section~\ref{sec:12.2} still act on bits. Proof and encryption keys
have height \(d=\lambda+1\), whereas hashing uses \(d=\lambda \rho\). At either height write
\[
  L=dk,\quad m=256L,\quad M=m+L,\quad D_s=\lambda k,\quad h=\lambda \rho k,
  \quad N=2^8 b_\lambda f^3,\quad \eta=\lambda f .
\]
The default for proofs and encryption is \(d=\lambda+1\); for the hash we denote the
bit length by \(L_h=h\). From \(2\le f<2(1+u)\), \(1+u\le \lambda\) and
\(k=128+6u+20\log_2 f\le128 f\) we obtain \(\rho\le4\lambda (1+u)\le L\le N\)
at either height, whence \(M\le2^9N\). Our bounds for seeds and masks are
\[
  B=2^{16}N^2,\quad F=2^{32}NB f,\quad H=4 f F=2^{50}N^3 f^2,
  \quad W=2^{16}N^3,\quad C_{\max}=4N^2 . \tag{2}\label{eq:2}
\]
Substituting \(N=2^8 b_\lambda f^3\) gives the first comparison below and, in the same
way, the remaining margins:
\[
  \begin{aligned}
  3M\eta H &\le 2^{61}N^4 \lambda f^3\le 2^{93} b_\lambda^5 f^{15}<q/4,\\
  11D_sL^2\eta &\le 11N^3\eta<q/2,\qquad m\eta<q/4,\\
  m\eta\rho(W-1+C_{\max}) &\le 2^{25}N^4 \lambda f^3<q/4,\\
  (8h^2+6)\eta+1&\le 8N^2\eta+6\eta+1<q/2 .
  \end{aligned} \tag{3}\label{eq:3}
\]
The last two estimates also use \(C_{\max}<W\), \(\rho=f^2\) and \(h\le N\). These are
worst-case bounds on integer sums: the opening may be adversarial. Even the magnitudes
\(q,F^2\), and hence all lengths here, grow only polynomially in \(\lambda\).

In the bit expansion \([y]\) we concatenate \(L\) bits, reading each coordinate of
\(y\in\mathbb Z_q^d\) least significant bit first. Ordering the columns of the gadget
\(G\) as \(2^i e_j\) accordingly gives \(G[y]=y\). With \(v=(q/2)e_d\), decoding in
circular norm \(|a|_q\) selects the closer center in \(0,q/2\) and returns zero on a tie.
Shifts by \(v\) compose by binary addition.

Our noise and our wide masks both use the following law for positive integers \(t\):
\[
  \chi_t(j)=2^{-2t}\binom{2t}{t+j}
\]
and zero outside \([-t,t]\). To draw from it, count the ones in \(2t\) independent fair
bits and subtract \(t\). Two estimates will matter, one for truncation and one for
conditioning on a disclosed difference. The moment generating function satisfies
\(\cosh(x/2)^{2t}\le \exp(tx^2/4)\) since \((2i)!\ge2^i
i!\). Applying Markov's inequality with \(x=2r/t\) to both tails gives
\(\Pr(|j|\ge r)\le2e^{-r^2/t}\) by symmetry. On \([-J,J]\) with \(J\le t/2\), one step
changes the log mass by at most \(4J/t\) in absolute value: the forward ratio is
\((t-j)/(t+j+1)\), and the ratio in either direction is at most
\((t+J)/(t-J)\). Logarithms of mass ratios are natural unless indicated otherwise.

\paragraph{The challenge and the keys used in the protocol.}
Each LWE column consists of an independent uniform vector \(a_i\in\mathbb
Z_q^\lambda\) and the response \(s^Ta_i+e_i\). All columns share one uniform secret
\(s\in\mathbb Z_q^\lambda\); the errors \(e_i\sim \chi_{\lambda^2}\) are independent.
The comparison array instead has independent uniform responses. We use the sign
convention \(g(\mathcal B)=\Pr[\mathcal B(\mathrm{LWE})=1]-\Pr[\mathcal
B(\mathrm{uniform})=1]\) and write \(\operatorname{Adv}=|g|\). Our assumption is that
this advantage is negligible for every QPT driver with any polynomial number of samples
and setup-independent auxiliary state as in \S\,\ref{sec:1.3}. The driver receives
one classical array, all at once.

For a genuine key the response occupies the last row, but setup sets errors outside
\([-\eta,\eta]\) to zero. A column embedded from the plain challenge agrees with this
rule off the tail, so its statistical cost is at most \(2e^{-\rho}\le\delta\).
Consequently every key generated by setup has residuals under \(t_s^T=(-s^T,1)\)
of norm at most \(\eta\). Secrets of fresh genuine keys are independent apart from
explicitly shared column groups. The assumption uses a full uniform secret throughout.

For finite distributions, \(\Delta(p,p')=\frac12\sum|p_i-p'_i|\) also equals the sum
of the positive differences. Factoring a common marginal out of this sum gives the
mean of the conditional distances. In particular we may fix a uniform matrix \(U\)
with target \(\mathbb Z_q^d\), measure the distance of its image law on \(r\) independent
fair bits from uniform, then average over the matrix. The result is at most
\[
  \tfrac12\sqrt{2^{L-r}}. \tag{4}\label{eq:4}
\]
Indeed, for two different binary inputs some difference coordinate is a unit. Revealing
the corresponding column last leaves probability \(2^{-L}\) of a collision. For two
independent inputs the collision probability is also the second moment sum of the
output law. Subtracting the uniform contribution shows that the squared deviations
from \(2^{-L}\) sum in expectation to at most \(2^{-r}\), the chance of equal inputs.
Cauchy--Schwarz first bounds the absolute deviations by their quadratic norm times
the square root of the range size, then bounds the expectation of that norm.
Translating the image does not change the distance; mixing translates cannot increase
it. At a fixed key we add the costs for successive independent fresh inputs, allowing
adaptive translations as in \S\,\ref{sec:1}.

\paragraph{Whose coins are disclosed?}
Honest tapes consist of independent fair bits. Randomness needed only to sample a
conditional law stays with the simulator. For a uniform index below \(D>1\) it reads
\(\lceil\log_2D\rceil\) bits per attempt, stopping within \(64\rho\) attempts at the first
value below \(D\) and returning zero if none qualifies. For \(D=1\) the index is always
zero. Each attempt succeeds with probability at least one half, so capping costs at
most \(2^{-64\rho}\) per draw. Rational weights give integer counts after clearing
denominators; entries of mass zero get no indices.

To reconstruct a fair tape of given weight, the simulator draws an index below the
binomial count. The first interval corresponds to a leading zero and has length equal
to the count for the shorter tape at the same weight. In the other interval the first
bit is one; subtract the first interval's length and reduce the weight by one.
Induction on the remaining length proves uniformity. Products with exact division or
additive recurrences suffice for the counts. With these caps the algorithms run in
strict polynomial time.

\section{Opening one column after several differences are public}\label{sec:3}

When a party discloses a seed, the same seed must explain all the differences already
visible in its proof. We first describe the two kinds of key. At either height, the
explaining matrix and its trapdoor have the form
\[
  D=[U\mid G-UR],\quad U\gets\mathbb Z_q^{d\times m},\quad
  R\gets\{0,1\}^{m\times L}. \tag{5}\label{eq:5}
\]
Here an arrow into a set means an independent uniform choice. Applying~\eqref{eq:4}
to the columns conditional on the left block bounds the distance of the public matrix
from uniform by \(L2^{(L-m)/2}/2\). The short seed \(r=(x,z)\) is drawn uniformly from
\[
  [0,B-1]^m\times\{0,1\}^L
\]
with integer endpoints and integer coordinates. The raw bits split into fixed-width
fields because \(B\) is a power of two. In contrast, with a genuine matrix \(D\) of
width \(M\), a short opening of \(E_D(b;r)=Dr+bv\) places its residual at distance
at most \(M\eta B<q/4\) from \(bq/2\). The two decoding regions are disjoint, so no
second bit is possible.

An honest wide mask uses \(\chi_{F^2}\) in each coordinate and substitutes zero on
\(|u_i|>H\), keeping the bits even then. For the comparison we instead condition on
\(|u_i|\le H\), retaining the uniform rank of the raw string at its weight. Conditioning
costs the mass removed, at most \(2e^{-16\rho}\le\delta\) per coordinate, since the
rules coincide on the retained event. We will also use the inner half of this interval:
\(\Pr(|u_i|>H/2)\le2e^{-4\rho}\) before conditioning, giving an upper bound of
\(2e^{-4\rho}/(1-2e^{-16\rho})\le\delta\) afterwards. In likelihood ratios the common
conditioning factors cancel.

Suppose the transcript displays \(0\le l\le3L\) differences \(s_j\in\mathbb Z^M\),
each with \(\|s_j\|_\infty\le H/2+B\). Their contribution to the seed law is given by
\[
  w_i(a)=\prod_{j=1}^l \binom{2F^2}{F^2+a-(s_j)_i},\qquad
  w(r)=\prod_{i=1}^M w_i(r_i). \tag{6}\label{eq:6}
\]
The enlarged interval needed for inversion is safe: \(a-(s_j)_i\) lies, for every
\(a\in[-L,B-1]\), in \([-H,H]\) by \(L\le B\) and \(4B\le H\). Each factor counts the
tapes compatible with a coordinate of \(u_j=r-s_j\). Thus the uniform prior on the
short box becomes a distribution proportional to \(w(r)\). The one-step log estimate
summed over shifts gives, for \(a,a'\in[-L,B-1]\),
\[
  \left|\log\frac{w_i(a)}{w_i(a')}\right|
  \le 3N\,\frac{4H}{F^2}|a-a'|\le 2^{-26}\frac{|a-a'|}{B}. \tag{7}\label{eq:7}
\]
This uses \(H\le F^2/2\) and \(12NH/F^2=48N f/F\). With no shifts the product equals one.

\paragraph{One good matrix for every disclosure.}
The exceptional probability is at most \(2^{-80L}\) in the choice of \(U\) alone.
Outside this event, simultaneously for all admissible \(R,l,s_j,y\), the normalized
seed law just derived satisfies
\[
  \Pr[Dr=y]\ \in\ (1\pm2^{-10L})\,2^{-L}. \tag{8}\label{eq:8}
\]
We need a union bound over pinned positions, not over possible transcripts. Pin at
most \(4L\) among the \(m\) input bits to zero. Expanding the power below bounds the
number of choices by \(64^{4L}(1+1/64)^{256L}\le(64e)^{4L}<2^{32L}\). The unpinned
bits alone yield expected distance at most \(2^{-251L/2}\) from uniform
by~\eqref{eq:4}. By Markov's inequality, the chance that any such distance reaches
\(2^{-12L}\) is at most \(2^{32L+12L-251L/2}\le2^{-80L}\). For every remaining \(U\),
dividing the pointwise absolute error by the uniform mass bounds relative error by
\(2^{-11L}\). This estimate survives every translation.

To apply this estimate, decompose the independent coordinates of the tilted law.
By~\eqref{eq:7}, for each \(x_i\) the ratio of minimum to maximum weight exceeds
\(1-2^{-20}\). We may therefore assign this much mass to the uniform law on
\([0,B-1]\), independently in each coordinate. The chance that the remainder is
chosen in \(4L\) or more positions is bounded by \(2^{32L-80L}=2^{-48L}\) using the
same subset count. Otherwise condition on the component choices, the remainder
values, \(z\), and the higher bits in every uniform coordinate. Only the free low bits
remain, precisely the translated experiment above. The exceptional part contributes
at most \(2^L2^{-48L}\) in relative error. Combining the bounds gives~\eqref{eq:8},
even for shifts selected after seeing the public matrix.

\paragraph{Inverting at disclosure.}
To condition the tilted law on \(Dr=y\), the trapdoor sampler draws the first set of
coordinates independently and derives the last two vectors as follows:
\[
  a_i\in[-L,B-1]\ \text{with weights } w_i(a_i)\quad (1\le i\le m),
  \qquad z=[y-Ua],\quad x=a+Rz .
\]
A proposal outside the short box in \(x\) is rejected. Inside it, the acceptance probability is
\[
  \frac14\prod_{i=1}^m\frac{w_i(x_i)}{w_i(a_i)}
  \prod_{i=1}^L\frac{w_{m+i}(z_i)}{w_{m+i}(0)}. \tag{9}\label{eq:9}
\]
Unlike flatness, the inversion identity needs no good-key event. For all \(U,R,y\) we
have \(Dr=Ua+Gz=y\). Conversely, any valid preimage forces \(a=x-Rz\), which lies in
the enlarged box and recovers the proposed bits by gadget expansion. Multiplication
by the acceptance probability cancels the proposal weights, leaving mass proportional
to \(w(r)\). By~\eqref{eq:7} the product's log has magnitude at most
\(2^{-26}(mL+L)/B<1/4\), putting acceptance inside \([1/8,1/2]\) for a valid proposal.
Every point of \([0,B-1-L]^m\) yields a valid \(x\). The chance of leaving this interior
is at most \(4mL/B\le1/64\): each coordinate excludes at most \(2L\) choices and the
weight ratio is below two by~\eqref{eq:7}. Hence a trial succeeds with probability
above \(1/16\).

After \(64\rho\) unsuccessful trials the sampler returns \(a=0,z=[y],x=Rz\), still in
support since \(L<B\). With exact integer sampling, the law given acceptance is the
same at each trial. The cap therefore costs at most \((15/16)^{64\rho}\le\delta\),
separately from the integer draw errors. There are polynomially many weights per
proposal. Each multiplies at most \(3L\) counts of at most \(2F^2+1\) bits apiece, and
the rational test in~\eqref{eq:9} likewise takes polynomial bit length.

For example, before any differences appear, the simulator may publish a uniform
column and defer the bit. It later inverts at \(y=\mathrm{column}-bv\). For good keys,
flatness~\eqref{eq:8} and inversion~\eqref{eq:9} together give the joint distribution
of an honest column and opening up to the stated errors. Even the fallback opens the
column correctly.

\section{Local circuit proofs and the tapes behind their responses}\label{sec:4}

A packet proof serves two purposes at different stages of the comparison. With an
extracting key we read a satisfying assignment from an accepting proof. With an
explaining key we account for the prover's tape on later corruption. The order of
the key changes matters because neither argument supplies the other property.

\subsection*{Proof algorithm}

We bound the number of differences that any one seed will have to explain. Express
all checks as predicates of arity at most three, using unary predicates for public
values and outputs. A wire has one copy per incidence. Equality tests link consecutive
copies, and an unused input gets a unary tautology. Thus a copy occurs in at most three
positions across the predicates. Copying an evaluation preserves satisfaction;
conversely, equality gives a single value per wire and induction over gates recovers
a consistent evaluation from any satisfying assignment.

At height \(d=\lambda+1\) the explaining public key combines~\eqref{eq:5} with
\(D_s\) independent uniform matrices of size \(d\) by \(L\), denoted by \(B_i\).
Extraction instead uses a genuine matrix \(D\) under secret \(s\), together with
\[
  B_i=U_i+[s]_i G, \tag{10}\label{eq:10}
\]
where the indices run through the \(\lambda k\) secret bits. All genuine matrices
\(U_i\) share a second, independently sampled secret \(s'\). When this component uses
only its public key, the passage from explanation to extraction begins with the
statistical replacement of~\eqref{eq:5} by a uniform matrix. One decision makes
\(D\) genuine. A second changes the entire family \(B_i\) to~\eqref{eq:10}, now with
\(s\) sampled locally. The reverse passage uses the opposite order. In the first
decision \(s\) is unknown, but the still uniform \(B_i\) do not require it.

A copy carrying \(b\) has one global column \(U_b=E_D(b;r)\) with its own independent
short seed. Each predicate \(P_0\) gets \(L\) repetitions. Within each repetition the
prover sends a column \(F_0=E_D(m_0;u_0)\) per position. Its mask consists of a fair
bit together with \(M\) fresh wide coordinates from \S\,\ref{sec:3}. The prover also sends a table of
independent short commitments, one for each tuple \(j\), containing the bits
\(P_0(j\oplus m_0)\) in vector mask notation. These first messages determine the
challenges by the public computation below.

\begin{itemize}
\item A zero response gives the mask bits, their wide integer vectors and all the
openings of the shifted predicate table.
\item A one response opens each difference \(U_b-F_0\) as \(a_0=b\oplus m_0\) using the
signed vector \(s_0=r-u_0\). At tuple \(a_0\) it supplies an opening to one.
\end{itemize}

The verifier checks bits, widths and equations, including which cells are opened and
to what values. Masks are bounded by \(H\), differences by \(H+B\); the table openings
require short seeds. Both layouts use zeros for unused fields, with predicates,
repetitions, positions and finally lexicographic cells as the ordering keys. Both
answers verify on a true evaluation: \(2v=0\) and the selected cell contains one.
The prover retains the complete raw tape and all seeds, even for cells left closed.

\subsection*{Generating the challenge and proving soundness}

We first describe a prediction made with the extracting secret. Put \(E_0=M\eta H\)
and write \(t_s^T c\) for the residual of \(c\). In each repetition the test predicts zero
if and only if every mask lies within residual distance \(E_0\) of a bit center and
nearest-bit decoding of the whole table gives the predicate shifted by the decoded
masks. In all other cases it is one.

Whenever a zero response verifies, this test predicts zero. The useful case is a
verified one response where the test still predicts zero. Each global bit then
decodes as the XOR of the disclosed difference bit with the mask decoding: the
difference contributes error at most \(M\eta(H+B)\le 2E_0\), and including the mask
raises the bound only to \(3E_0<q/4\) by~\eqref{eq:3}. The short opening ensures that
the selected cell decodes as one. The global bits therefore satisfy this predicate
regardless of malformed commitments elsewhere.

The predictor is a deterministic layered branching program reading \(s\). A column's
running residue starts at its last entry. At bit \(i\) of coordinate \(j\) the one
branch subtracts \(2^i\) times the entry in row \(j\) modulo \(q\); the zero branch
leaves it alone. This yields the exact residual. Scanning the table requires only
the three mask bits and a failure flag in addition to the residue. Thus \(11D_s\)
reads suffice at width \(32q\). We incorporate public data and flag updates into transitions or
terminal labels. At every public key the program can be written without knowing \(s\).

To turn these predictions into a public challenge, in repetition \(r_0\in\{1,\ldots,L\}\)
label a terminal with prediction \(c\) by \(cG_{r_0}\), using the corresponding column
of the gadget \(G\). A single public pass through the graph, from terminals back to
roots, suffices. At a read of bit \(i\) with successor vectors \(z_0,z_1\), it returns
\[
  z=z_0+B_i[z_1-z_0]. \tag{11}\label{eq:11}
\]
For each predicate write \(Z\) for the sum of its \(L\) root vectors and issue
\([Z+v]\) as the challenges. At the key of~\eqref{eq:10}, applying \(t_{s'}^T\) to a
node gives the projection of the child selected by the actual secret, up to error
of norm at most \(L\eta\) from the product of \(U_i\) with binary digits. The errors
accumulate along that path alone. Agreement with the entire prediction vector \(p\)
would imply \(Z-Gp=-v\), of projected norm \(q/2\). Yet all the path errors together
are bounded by \(11D_sL^2\eta<q/2\) by~\eqref{eq:3}. Thus every predicate has a
disagreement. In a verifying proof this can only be a challenge of one against a
prediction of zero. The global decodings satisfy all predicates at once, so their
private input bits give error-free extraction with a margin independent of circuit size.

\subsection*{Explanation algorithm}

At the explaining key the provisional assignment consists entirely of zeros; it need
not satisfy the circuit. The usual global and mask generation has one change. When
a wide coordinate has magnitude above \(H/2\), the prover substitutes zero and a
canonical tape of weight \(F^2\). It draws every table column independently and
uniformly before computing the challenges. The provisional masks and differences give the
ordinary responses. For table openings, the sampler of~\eqref{eq:9} runs without
shifts and opens the selected cell in a one response to one. The prover saves the
transcript, the seeds already opened and the mask tapes for zero responses. No
displayed difference exceeds \(H/2+B\) in norm.

When a satisfying assignment becomes available, zero responses stand as sent. For
each copy, its one responses give shifts \(s_j\), at most \(3L\) by the incidence
bound. We draw one short seed \(r\) jointly consistent with them using
\eqref{eq:6}--\eqref{eq:9} at \(U_b-bv\), keeping the published \(U_b\) fixed and using
the newly supplied bit \(b\). Each such mask is forced to \(a_0\oplus b\) and its seed
to \(r-s_j\). The verified difference equation recovers the mask column; the bounds in
\S\,\ref{sec:3} put the seed within range. Unranking at the resulting weights gives
the raw mask blocks. For the cells still closed, inversion by~\eqref{eq:9} supplies
openings to the required bits. Satisfaction ensures that the selected cells already
open correctly, and the zero responses fix their whole tables. Even on fallback,
replaying with this assignment yields the same public bytes and consistent internal
computations.

\subsection*{Distribution including raw tapes}

Our comparison starts with the conditioned wide masks of \S\,\ref{sec:3} and a
satisfying evaluation. We first make the table columns uniform and sample their
short seeds from the exact law conditional on the specified bits and columns. For a
good key the cost per cell is at most \(2^{-10L}\) by~\eqref{eq:8}. The challenges
are computed only \emph{after} this change. We can now define a provisional law for
any assignment: the tables are uniform with conditional openings, except that a cell
selected by a one challenge must open to one. On satisfying assignments this is the
law just obtained. On the zero assignment it is the provisional generator's law up
to the mask tails and caps on sampling.

Consider a fixed transcript whose shifts have norm at most \(H/2+B\). It determines
the challenges and every mask in a zero response. For a one response, either candidate
bit forces one mask bit of probability \(1/2\) and the corresponding seed \(r-s_j\).
The difference and global equations imply the mask equation. The transcript also
determines the kernels for opened cells, including those forced to one. Integrating
out the unobserved tapes therefore leaves exactly one assignment-dependent factor
for each wire copy:
\[
  \sum_{Dr=U_b-bv,\ r\ {\rm short}} w(r). \tag{12}\label{eq:12}
\]
The sum \(\sum_{r\ {\rm short}}w(r)\) used to normalize the tilted law does not depend
on the bit. Consequently~\eqref{eq:8} bounds either ratio of factors by
\((1+2^{-10L})/(1-2^{-10L})\). Interpolate between provisional assignments by varying
one copy per step. On bounded transcripts the positive part of the probability change
sums to at most \(4\cdot2^{-10L}\) at each step. In either law a shift outside the bound
requires some wide coordinate of magnitude above \(H/2\). Since all masks are drawn
before the challenges, we sum their unconditional tail bounds, with no division by the
probability of a particular challenge.

For the modified satisfying execution, conditioning on a bounded transcript leaves
independent global seeds with kernels given by the summands in~\eqref{eq:12} after
normalization. A raw wide string is uniform at its prescribed weight. Given the
masks, the seeds of cells still closed are independent. The revealed short seeds
already specify their raw bits. Zero responses obey the same conditional weight rule
up to the clipping charge; their mask tapes can even be retained when comparing
transcripts, since their masses are assignment-independent. This is precisely the
sampling order used to explain the tape, subject to the stated cap and tail charges.
For shifts outside the bound we charge the entire exceptional probability.

Thus delayed explanation works with the good explaining key and its trapdoor fixed.
If we omit private tapes and compare two satisfying assignments through the same
provisional law, we also obtain statistical witness indistinguishability \emph{at these
keys}.

The distinction matters for the packets below. Acceptance at the extracting key
unconditionally implies the relation on the submitted public instance. At the
explaining key we first compare tapes while the proof experiment still has a valid
witness at issue. Only then do we change packet generation to use the public instance
at issue and a witness at exposure. Nothing in~\eqref{eq:12} yields extraction at this
second key.

\section{A garbling whose entire observed evaluation costs one decision}\label{sec:5}

The proof system checks an evaluation, but the simulator should learn only its visible
part. We begin with the distribution of a single garbled evaluation. Write
\(\mathcal R=\mathbb Z_q\) and \(\Delta_q=q/2\). Normalize a circuit to a topological
sequence of binary gates with truth tables \(g\). Unary gates have repeated parents, and
constant gates ignore their inputs. Add an ignored input if necessary to have a parent
for a constant. Assign an ignored dummy input to party one in that case, using zero honestly
and allowing either value. Append distinct copy gates as final outputs with no outgoing edges.
Give every input, including unused inputs, a wire.

Each wire \(w\) receives an independent bit \(\pi_w\) and two independent uniform keys
\(s_{w,a}\in\mathcal R^\lambda\), \(a=0,1\). A semantic bit \(X_w\) uses physical color
\(\alpha_w=X_w\oplus\pi_w\) and label \((\alpha_w,s_{w,\alpha_w})\). These keys are indexed by
physical color for this description only. Section~\ref{sec:6} implements the identical law with
a private permutation. For gate \(w=g(u,v')\), parent colors \(a,b\), put
\[
  c=g(a\oplus\pi_u,b\oplus\pi_{v'})\oplus\pi_w .
\]
The row message is \((c,s_{w,c})\). Code a bit by \(\Delta_q c\), and each residue \(z\) by
\(2^{k-1}z,2^{k-2}z,\ldots,z\bmod q\). For each of the \(1+\lambda k\) symbols \(p\) send fresh
independent uniform rows \(A_1,A_2\in\mathcal R^{1\times\lambda}\) and
\[
  C=A_1s_{u,a}+A_2s_{v',b}+p+e\pmod q,\qquad e\gets\chi_{\lambda^2}. \tag{13}\label{eq:13}
\]
All four physical rows use independent coins, even when the parents coincide. The
evaluator receives one label per input. It reads the matching row and subtracts both products.
To recover residue bit \(j=0,\ldots,k-1\), subtract \(2^{k-1-j}\) times the already recovered
low part. Higher bits vanish, and the contribution of bit \(j\) is either \(0\) or
\(\Delta_q\). Nearest decoding is exact because \(\lambda^2<q/4\), even on extreme error tapes.
Induction computes the intended label on every wire. Reveal only the designated output masks to
the recipient, who XORs them with the terminal colors.

\begin{lemma}[Evaluation view]\label{lem:view}
At a call where actual inputs are fixed and available to the comparison, the following view
replaces the ordinary selected labels and table. Take the input and terminal colors as
prescribed by the actual evaluation, sample independent fair internal colors, and sample
independent uniform active keys. Generate the active row of each gate by~\eqref{eq:13} on the
active child label. Give every other symbol independent uniform \(A_1,A_2,C\). Include any
required output masks. When the boundary colors are free given the output alone, sample them
fairly and set the terminal masks by XOR with that output. The change over all such calls, in
either direction, takes one signed LWE term. The continuation may see the active data and
functions of the view. It must have no further need of unused keys, inactive error tapes or
other hidden generation data. Internal masks are private and unused after forming the view.
\end{lemma}

\begin{proof}
Conditional on inputs and the specified boundary masks, each internal \(\alpha_w\) is uniform
independently and determines \(\pi_w\) given \(X_w\). Any free boundary colors in the statement
have the same law by the same bijection. Sample the active keys. For each inactive wire key use
a private uniform offset \(z_j\in\mathcal R^\lambda\) and represent that key formally by
\(s+z_j\) for the one challenge secret \(s\). Conditional on \(s\) they are independent
uniforms. The color of every row message is fixed without using any key. Each symbol is
\(p_0+Ms\) with known \(p_0,M\), since a key symbol is a power of two times a coordinate of an
active key or an offset plus secret. On the active row there is no unknown term.

For an inactive row let \(U\subseteq\{1,2\}\) be its nonempty set of inactive parent
\emph{occurrences}. For each symbol use a fresh challenge \((A_*,b_*)\). Draw all but one of
\(A_1,A_2\) freely, solving for one in \(U\) by
\[
  \sum_{j\in U} A_j+M=A_* .
\]
If \(r_j\) denotes the known active key or the inactive offset of that occurrence, set
\(C=b_*+\sum_j A_jr_j+p_0\). A repeated inactive parent uses the same offset twice. The solved
row is a translation of a fresh uniform row. In the LWE case expansion gives~\eqref{eq:13}
simultaneously for every symbol. In the uniform case the new \(C\)'s are uniform independently
given all rows and offsets. The active rows are generated locally. One never writes down an
inactive key or needs a challenge error. The stated conditional laws on each side are
independent of \(s\) for every call, using new offsets and disjoint samples even after an
adaptive prefix. Induction thus covers arbitrary interleavings.
\end{proof}

\section[Turning the garbling into a cubic]{T\kern.07em urning the garbling into a cubic}\label{sec:6}

\subsection{A bit behind one public residue}\label{sec:6.1}

To generate the table jointly we need arithmetic shares, whereas the gate descriptions
use bits. The following two-to-one map connects the two representations.
Let \(R=\mathbb Z/2^k\mathbb Z\), the same ring as \(\mathcal R\). For uniform \(u\in R\)
publish
\[
  t=u(u+1). \tag{14}\label{eq:14}
\]
For any two preimages \(x,y\), \(2^k\mid(x-y)(x+y+1)\). Exactly one factor is odd. The other
must vanish modulo \(2^k\). Thus the two roots are precisely \(x,-1-x\), distinct and of
opposite parity. The image is all even residues by counting. Find the even root \(r_t\) by
starting at zero modulo two and lifting one bit at a time. Adding \(2^j\) toggles bit \(j\) of
the product modulo \(2^{j+1}\) for \(j\ge1\). Set
\[
  B_t(u)=(u-r_t)(-1-2r_t)^{-1}\pmod {2^k}. \tag{15}\label{eq:15}
\]
The denominator is a unit. This affine expression is exactly 0 or 1 at the two roots, as a
\emph{ring element}. Given \(t\), the bit is uniform. Conversely a uniform even \(t\) and an
independent fair bit specify a uniform \(u\). No division of an additive share by two is used.

\subsection{Initial coordinates}\label{sec:6.2}

The shared formal vector \(X=\sum_i X_i\) has the following coordinates. They are constructed
anew per record. All honestly sampled entries described as independent use disjoint bits.

\begin{enumerate}
\item For every wire \(w\) take two length-\(\lambda\) \emph{semantic} keys
\(K_{w,0},K_{w,1}\). Include every coefficient of the two rows in each symbol of~\eqref{eq:13}.
For each of these residue coordinates every party contributes an independent uniform ring
element.
\item For each internal mask (excluding input and terminal wires) and each of the
\(2\lambda^2\) error bits for each symbol take a separate residue \(u\) as in~\eqref{eq:14},
again a sum of independent uniform ring contributions. Write \(T\) for the vector of
all~\eqref{eq:14}. The corresponding bits for use in~\eqref{eq:13} are~\eqref{eq:15}. Each
error is the sum of its bits minus \(\lambda^2\).
\item The mask of an input or terminal wire is a bit contributed by its owner alone. Other
contributions to this coordinate must be zero. Honest owners choose independent uniform bits.
For an input wire the owner publicly posts \(d_w=x_w\oplus\pi_w\) in batch one. For a corrupt
owner the pair \(d_w,\pi_w\) selects its bit once. The input string is determined even if the
owner never sends again.
\end{enumerate}

Masks in item 3 are the only owner-only variables. The first two items are independent uniforms
in the aggregate when conditioned on a proper exposed set and fixed contributions of that set,
provided the hidden contributions are still independent uniforms. The proof of
\S\,\ref{sec:15} establishes the relevant conditional version after all earlier
observations. The use of a private uniform bit for \emph{every} error summand ensures the exact
LWE law even when all corrupt contributions are chosen adversarially.

\subsection{A polynomial with public coefficients}\label{sec:6.3}

The indexing \(s_{w,a}=K_{w,a\oplus\pi_w}\) gives exactly the independent physical keys of
\S\,\ref{sec:5} given all masks. For a gate with parents \(u,v'\) and physical address
\(a,b\), write \(l=a\oplus\pi_u,\ r=b\oplus\pi_{v'}\). These are affine in \(X\) given \(T\),
since \(a,b\) are fixed address bits. Put
\[
  G=g_{00}(1-l)(1-r)+g_{01}(1-l)r+g_{10}l(1-r)+g_{11}lr .
\]
The color symbol is \(\Delta_q(G+\pi_w)\), since \(2\Delta_q=0\) in \(R\). A child-key
coordinate prior to residue coding is
\[
  K_{w,0,j}+G(K_{w,1,j}-K_{w,0,j}). \tag{16}\label{eq:16}
\]
The parent key used by a pad is \(K_{u,0}+l(K_{u,1}-K_{u,0})\) or its right-parent counterpart.
Hence the color term is quadratic, \eqref{eq:16} is cubic, and even a fresh row \emph{times}
its parent key is at most cubic. An input's selected key uses \(l=d_w\oplus\pi_w\) in the same
expression and has degree at most two. These formulas include repeated parents, constants and
ignored wires. Only the final evaluator combines successive gates.

Let \(Y\) be the selected input keys and all coefficient rows and ciphertext symbols of
\S\,\ref{sec:5} in canonical order. Expand the displayed formulas over \(R\),
substituting~\eqref{eq:15} into all occurrences, and collect coefficients in
\[
  Y=P_{d,T}(X)=c+\sum_a c_a X_a+
  \sum_{a,b}c_{ab} X_aX_b+\sum_{a,b,e}c_{abe}X_aX_bX_e. \tag{16a}\label{eq:16a}
\]
The order is fixed and sorted, retaining repeats, in the variables of \S\,\ref{sec:6.2}.
The next step removes the apparent need to know the vector of quadratic values before sharing
the table.

\subsection{A public decoder for a vector of cubics}\label{sec:6.4}

We introduce one formal indeterminate \(t_a\) for each entry of \(T\). We need polynomial
representatives only on \emph{even} residues. Starting at zero, iterate \(r\leftarrow t-r^2\),
truncating after degree \(k-1\), for \(k\) iterations. Truncation preserves every evaluation at
even \(t\). All iterates are even there. The difference from the even root at the next step is
the old difference times minus the sum of the iterate and root. This gains at least one factor
of two. The representative for the inverse in~\eqref{eq:15} is
\[
  -\sum_{b=0}^{k-1}(-2r)^b .
\]
Truncate univariate products as above. Substitution gives~\eqref{eq:15} as a polynomial in one
public indeterminate with coefficients affine in the private variable. Applying this
to~\eqref{eq:16a} gives, for each output coordinate \(v\),
\[
  \sum_{\mu} t^\mu F_{v,\mu}(X),\qquad
  \deg_X F_{v,\mu}\le 3. \tag{26}\label{eq:26}
\]
The fixed list includes the constant monomial and every ancestor obtained by removing
factors one at a time in a prescribed order. Such lists have polynomial size even for
polynomially many entries of \(T\). Each original term has at most three variable occurrences
subject to substitution, hence at most three indeterminates and at most \(k^3\) combinations
before taking ancestors. An equivalent padded layout uses every monomial on at most three
indeterminates of total degree at most \(3k\). Lists, orderings and products can be fixed
before \(d\) by retaining zeros. Include the \(T\)-entries themselves separately.

For each nonroot \(\mu\) of the list for \(v\) take a fresh shared uniform residue
\(b_{v,\mu}\), contributed additively as in \S\,\ref{sec:6.2} item 1. Let \(\mu^-\) be
its parent and \(a(\mu)\) the removed index. Form the coefficient vector \(D_v\) by starting at
\(F_v\) and for this edge adding
\[
  b_{v,\mu} e_\mu
  - u_{a(\mu)}(u_{a(\mu)}+1)b_{v,\mu} e_{\mu^-}. \tag{27}\label{eq:27}
\]
Here the \(e\)'s are basis vectors. Write \(X^+\) for the enlarged shared vector and
\(D_*=(T,(D_v)_v)=Q_d(X^+)\) for the resulting target. Its degree is at most \emph{three}, with
coefficients fixed by \(d\). On receiving this vector check evenness and compute \(Y_v=\sum_\mu
T^\mu D_{v,\mu}\). Each addition cancels at evaluation, proving correctness.

For fixed original data the distribution of \(D_v\) is uniform over all vectors with this
prescribed evaluation. Given arbitrary nonroot entries, remove leaves first. Each leaf equation
has coefficient one on the remaining edge variable and determines it uniquely. The root then
follows from evaluation. This works over the composite ring. In particular, conditional on
\(T,Y\) the vectors can be sampled with independent uniform nonroot entries and a forced root.
The underlying additional aggregate variables need never be recovered on the simulated side.
Section~\ref{sec:15} justifies these marginalizations under later exposure.

\section{Noninteractive proofs for immutable sender slots}\label{sec:7}

Both actual batches need extraction on accepted malicious slots. We use the
\S\,\ref{sec:4} local proof, per-test delayed encryption of the witness, and
explanation of all coins. The private tree below certifies \emph{slot names}. Every malicious
packet requiring a witness must be in a slot never used for an honest proof, even after later
disclosures. Thus one extraction route suffices. There is no claim of extraction for
modifications in the same slot. Sections~\ref{sec:8} and~\ref{sec:9} reuse the public matrix
and test roots of this section for master columns. The two additional matrices of
\S\,\ref{sec:8} are independent.

\subsection{A private tree}\label{sec:7.1}

At the hash height \(\lambda\rho\) and bit width \(h\) of \S\,\ref{sec:2}, sample a
uniform matrix \(H_0\) with \(4h^2+3\) columns of this height over \(\mathbb Z_q\),
outputting the \(h\) canonical bits of the matrix-vector product. Reserve the first three
input bits as a strict five-domain separator on \(\{0,1\}^{4h^2+3}\) (note
\(4h^2\ge 8h\) for all \(h\ge 2\)):
(i) \(\mathtt{000}\mathbin{\|}\text{bank}\) (\(4h^2\) bits) defines \(H_c\) for
Section~\ref{sec:7.1} internal tree banks;
(ii) \(\mathtt{001}\mathbin{\|}\text{opening}\mathbin{\|}0^{4h^2-8h}\) (\(8h\) bits)
defines \(H_s\) for Section~\ref{sec:7.1} tree edge openings;
(iii) \(\mathtt{010}\mathbin{\|}\text{leaf}\) (\(4h^2\) bits) defines \(H_{\mathrm{leaf}}\)
for \(\mathrm{Merkle}_{H_0}\) leaves (Section~\ref{sec:sr});
(iv) \(\mathtt{011}\mathbin{\|}\text{left}\mathbin{\|}\text{right}\mathbin{\|}0^{4h^2-2h}\)
(two \(h\)-bit labels) defines \(H_{\mathrm{node}}\) for \(\mathrm{Merkle}_{H_0}\)
internal nodes (Section~\ref{sec:sr}); and
(v) \(\mathtt{100}\mathbin{\|}\text{opening}\mathbin{\|}0^{4h^2-8h}\) (\(8h\) bits)
defines \(H_s^{\mathrm{sig}}\) for \(\mathrm{Lamport}\text{-}H_0\) secret-key openings
(Section~\ref{sec:sr}).
No two inputs from distinct domains can coincide as bit strings; any equality of hash
outputs (within the same domain or across distinct domains) yields a nonzero
\(z\in\{-1,0,1\}^{4h^2+3}\) with \(H_0 z=0\), caught by~\eqref{eq:17}. A bank has \(4h\)
strings of length \(h\), indexed by a child \(i\in\{0,1\}\), position \(j\in[h]\) and
bit \(b\). The real public root bank is uniform.

Let \(a\) be the canonical tuple encoding of the slot (master, record, roster, round, source)
in \S\,\ref{sec:1.1}. Its destination is precisely the registered ordered roster, with
no recipient coordinate. The certificate path is \(1^{|a|}0a\). In the private procedure
allocate internal banks by prefix, independently, starting with the root. Entries are
\(H_s(X_{i,j,b})\) for independent uniform \(8h\)-bit openings. Materialize an internal child
when first visited, retaining it even on a repeated public bank value. A child label is \(H_c\)
of its bank, or \(0^h\) at a terminal edge. To certify a path send each internal bank below the
root on the path and for each edge \(i\) the \(h\) openings \(X_{i,j,d_j}\) for the child label
\(d\). Verify syntax and all indicated hashes against the parent. Path lengths and the
canonical structure determine which edges terminate. Prefix freeness ensures no edge used as a
terminal can be an internal edge on another path. Real parties never need this private
procedure.

A valid certificate on a new path gives a collision or an exact unused-opening guess. Walk down
from the root as long as traversed edges and the corresponding banks agree. On a traversed edge
with a different child bank, equal labels give a collision for \(H_c\). With unequal labels the
first different bit needs an opening never used on that edge. On the first untraversed edge the
first indicated opening is unused. Such an edge exists if the path stayed consistent, since the
only visits are full prefix-free paths. Compare to the stored opening. A different opening
gives a collision for \(H_s\). For a given allocation, until first use a hidden opening affects
selection only through its hash, including in any certified values, their encryptions and
public computations. Conditional on the preceding history, for each possible hash \(y\) the
exterior instruments induce a subdistribution \(p_y(x)\) of classical guesses before use. Hence
the exact-guess probability per allocation is at most
\[
  2^{-8h}\sum_y\sum_{x:H_s(x)=y}p_y(x)\le 2^{-7h}.
\]
Count all allocated entries. No computational loss is charged per position.

Here is a private check for the one selected collision. Form \(H_0\) by stacking \(\rho\)
blocks of \(\lambda\) rows using just the top coordinates of disjoint challenge samples
(\(\rho(4h^2+3)\) samples total). The public computation never accesses the responses. For
the nonzero padded difference \(z\in\{-1,0,1\}^{4h^2+3}\) of the two binary inputs (from
the private tree, \(\mathrm{Merkle}_{H_0}\), or \(\mathrm{Lamport}\text{-}H_0\) in
Section~\ref{sec:sr}) check in each block that
\[
  |z^T b_{\rm block}|_q\le (4h^2+3)\eta. \tag{17}\label{eq:17}
\]
The collision implies \(H_0z=0\). On LWE all checks pass unless a sample error exceeds
\(\eta\). With uniform responses a nonzero coordinate of \(z\) is a unit (\(\pm 1\)), so
each check is a uniform-residue test, independently across blocks given the entire
selection. Its probability is at most \(((8h^2+6)\eta+1)/q<1/2\) by \S\,\ref{sec:2}. All
checks thus pass with probability at most \(\delta\) under uniform. The check affects only
the final decision bit. Using the same secret for all blocks is valid because the product
vanishes separately in every block.

\subsection{The prefix and public tests}\label{sec:7.2}

We return to height \(d=\lambda+1\). A fixed binary-gate circuit verifies the slot
certificate, with the name and keys as explicit public inputs. There is one variable
per private bit, public input bit, constant and gate output. Predicates fix the public
values and constants, check the gates and require acceptance. Index these tests by \(t\).
Each reads at most three variables, and \emph{all occurrences of one variable refer to the same
transmitted column}. This circuit contains only the hash and certificate checks.

The real proof CRS has the uniform hash matrix and root, a uniform \(d\)-by-\(m\) matrix \(A\),
\(D_s\) uniform \(d\)-by-\(L\) matrices \(Q_i\), and independent \emph{uniform} matrices of the
\S\,\ref{sec:4} shapes \(D,(B_i)_i\). The intermediate starting key of
\S\,\ref{sec:7.4} replaces just the \S\,\ref{sec:4} part by its extracting
distribution. In the simulated CRS use the private root, an explaining \S\,\ref{sec:4}
key, genuine \(A\) and independent private genuine \(E\) of width \(m\). With secret bits
\(\beta_i\) of \(E\) put
\[
  Q_i=A R_i+\beta_i G,\qquad
  R_i\gets\{0,1\}^{m\times L}. \tag{18}\label{eq:18}
\]
The party retains its private data. The matrix \(E\) is never public.

For this section all matrix draws use independent coins except the specified correlations.
First generate the prefix, then the application body using the prefix if required, then the
rest of the proof. The real proof starts with a list \(C\) of independent uniform columns of
height \(d\), one per variable, using their literal bits. In simulation certify the slot
privately, evaluate the certificate circuit and set each column for bit \(b\) to \(Ea+bv\) for
fresh independent binary \(a\) of length \(m\). Decode with \(E\)'s secret row and nearest-bit
decoding. Correctness follows from \(m\eta<q/4\). On arbitrary lists let \(P_t\) be the truth
bit of the test on these decoded columns. If every \(P_t=1\), deterministic decoding gives a
verifying certificate by gate induction.

The public algorithm computes one root \(X_t\) per test by the scan and
recursion~\eqref{eq:11}, using \(Q_i\), with leaves \(0,v\) for fail, pass. Specifically, for
each required column accumulate its residual in \(\mathbb Z_q\) by scanning all secret bits,
then keep the decoded bit, reset on the next column, and evaluate the predicate at the end. All
branches are publicly built. Depth is at most \(3D_s\) and width at most \(32q\). Substitution
of~\eqref{eq:18} at a node gives the selected child plus \(A R_i[z_1-z_0]\). Thus for
\emph{any} list
\[
  X_t=A\alpha_t+P_t v,\qquad
  0\le(\alpha_t)_j\le 3D_sL\le C_{\max} . \tag{19}\label{eq:19}
\]
Compute \(\alpha_t\) by summing integer corrections only along the selected path using
\(\beta,R_i\). These corrections are private. Separate tests prevent circuit size from
entering~\eqref{eq:19}.

\subsection{Encrypting the witness, verification and explanation}\label{sec:7.3}

Locally in this section let \(Y\) be the complete public application statement, including
authenticated slot, the actual prefix \(C\) and all prescribed parameters, and \(R_Y(w)\) the
fixed NP test. Make one column for \emph{every} test and \emph{every} bit \(b\) of the same
witness \(w\). Independently draw \(\rho\) blocks, each a uniform vector in \([0,W-1]^m\) and a
fair bit, as raw fixed-width bits. Denote the two integer sums by \(r,z\). Send
\[
  D_{t,b}=Ar+X_t z+bv . \tag{20}\label{eq:20}
\]
Index repeated bit values by their positions. Attach the ordinary \S\,\ref{sec:4}
proof for the circuit requiring \(R_Y(w)=1\) and~\eqref{eq:20} for every position using that
same \(w\), with \(0\le r_j\le \rho(W-1)\), \(0\le z\le\rho\). The sums are private fields of
the \S\,\ref{sec:4} witness. Every allowed sum has such a decomposition by
successively taking up to the block maximum. The verifier parses the actual statement and
packet, recomputes all public roots and checks the local proof. No hidden key is required. The
complete proof is \(C\), the array of~\eqref{eq:20}, and the local proof. All circuit sizes are
fixed before proof generation. Completeness holds for every supported tape.

For an accepted hostile packet in an authenticated slot with no previous honest issue, stop for
\emph{\textsf{S}} if every test passes. Otherwise decode every row of~\eqref{eq:20} with
\(A\)'s secret row, take the first resulting complete string satisfying \(R_Y\), and stop for
\emph{\textsf{E}} if there is none. A failed test with \(P_t=0\) decodes the original witness
at every position whenever the opening equations hold, since the projected error is bounded by
\[
  m\eta\rho(W-1+C_{\max})<q/4 .
\]
Consequently \textsf{E} is impossible with the extracting local key and genuine \(A\) outside
\textsf{S}. Only \(A\)'s row and the private prefix data are needed for these rules. No local
extraction key is needed in the simulation.

For simulated issuance all tests pass. With \(\alpha=\alpha_t\), set \(a=r+\alpha z\) over the
integers. A true column equals \(Aa+((z\bmod 2)\oplus b)v\). For one block the signed mass at
\(a\) (even minus odd) is half the difference between a uniform box and its translate. Its
absolute sum is
\[
  1-\prod_j(1-\alpha_j/W)\le m C_{\max}/W\le1/64.
\]
Signed masses convolve under independent addition because parity signs multiply. The sum of
absolute values of a convolution is bounded by the product of absolute sums by the triangle
inequality. For \(\rho\) blocks the bound is \(2^{-6\rho}\). Replacing parity with an
independent fair bit costs half this in variation. The marginal mass of \(a\)'s supporting only
one parity is at most \(2^{-6\rho}\).

For each column draw temporary ordinary blocks to get \(a\), enumerate \(z=0,\ldots,\rho\) for
feasibility, and replace \(a\) by \(\alpha\) if a parity is missing. At \(\alpha\) both 0 and 1
are feasible. Send \(Aa+\xi v\) for a fresh fair bit \(\xi\) and use the provisional
\S\,\ref{sec:4} proof for the whole instance before knowing \(w\). On disclosure
choose \(z\) of parity \(\xi\oplus b\) with weights
\[
  \binom{\rho}{z}\prod_j c_\rho(a_j-\alpha_j z),\qquad
  c_0(t)=[t=0],\quad c_l(t)=\sum_{i=0}^{W-1}c_{l-1}(t-i). \tag{21}\label{eq:21}
\]
Counts outside feasible ranges are zero. With \(r=a-\alpha z\), unrank the bit block of weight \(z\) as
in \S\,\ref{sec:2} and, independently for each coordinate, unrank the vector of block
entries of sum \(r_j\) by the same interval partition using the recurrence. It counts every
sequence exactly once according to its first entry. The counts have polynomial bit length and
range. These are precisely the ordinary conditional tapes given the sum data and required
parity, up to the caps. The joint comparison costs at most \(2\delta\) per column plus integer
charges, by first comparing the marginals of \(a\) and parity, then appending common
conditional kernels. Every generated explanation has support even on cap exhaustion.

The local explanation uses \(w\) and these same sums in \S\,\ref{sec:4}. The literal
bits of the encrypted prefix \(C\) are its real uniform-column tape. Private tree data,
encryption seeds, corrections and temporary draws are absent from the honest state. All
authenticated fields in \(Y\) are checked before any explanation. This works even if a witness
becomes known long after the packet. A provisional proof of an instance with no witness is
usable only if no such disclosure is required.

\subsection{Six signed decisions for the stopped proof comparison}\label{sec:7.4}

Start at the intermediate \S\,\ref{sec:7.2} key, in a public execution where the
comparison knows a valid witness at every honest issuance. Require each malicious application
needing extraction to use a \emph{previously unissued} slot, meaning no honest issuance there.
The surrounding code uses only public proof parameters and actual party data, without private
setup access. Process the application on real data, with no extraction feedback. We end with
simulated issue and explanation and the two private stops. After the stops have been installed,
a checked witness is available at each accepted malicious use. This is a comparison of whole
executions, including any subsequent use of disclosed proofs and tapes.

\begin{enumerate}
\item Replace the uniform root by the private root. Each entry costs at most \(\tfrac12
2^{-7h/2}\) in mean by~\eqref{eq:4}, with no use of the private openings yet. Start privately
certifying slots. For uniform private \(E\), replace the honest literal columns by encryptions
of the certified assignments, retaining those same literal-column tapes. By~\eqref{eq:4} the
cost per column is at most \(\tfrac12 2^{(L-m)/2}\) in mean. All downstream honest calculations
are public processing of these columns with ordinary witness tapes. Switch \(E\) to genuine in
\emph{one} decision. While \(A\) is uniform, install~\eqref{eq:18} statistically
by~\eqref{eq:4}, column by column with the private \(\beta\) known. Now switch \(A\) to genuine
in \emph{one} decision using locally known \(\beta,R_i\). No honest proof needs a secret
correction or secret row through these changes.
\item Insert \textsf{S+} (generalizing \textsf{S}) at the \emph{first} occurrence in the
entire execution of any of: (a) an accepted hostile Section~\ref{sec:7} packet in an
unissued slot for which \emph{all} prefix tests give \(P_t=1\); (b) a
\(\mathrm{Merkle}_{H_0}\) digest collision between two distinct injectively framed tuples
\((\mathrm{layout\_desc}\mathbin{\|}\mathrm{sid}\mathbin{\|}i\mathbin{\|}T\mathbin{\|}B)
\ne
(\mathrm{layout\_desc}'\mathbin{\|}\mathrm{sid}'\mathbin{\|}i'\mathbin{\|}T'\mathbin{\|}B')\)
verified by any honest party or simulator check (Section~\ref{sec:sr}); or (c) a valid
\(\mathrm{Lamport}\text{-}H_0\) signature \(\sigma'\) under an uncorrupted party
\(P_i\)'s public key \(\mathrm{vk}_i\) on a digest \(d'\) differing from \(P_i\)'s sole
issued digest \(d_i\) (or any digest if \(P_i\) has not yet issued one,
Section~\ref{sec:sr}). The difference between continuing and stopping is the difference of
the two final bits restricted to hitting the first event, since unmarked histories agree.
On~(a), obtain the certificate by private decoding and apply \S\,\ref{sec:7.1}; on~(b),
run the top-down Merkle collision walk (Section~\ref{sec:17.2}) to extract an explicit
nonzero \(H_0\)-collision; on~(c), at a differing bit \(t\) where \(d'_t=1-d_{i,t}\),
either the forged opening differs from the unused \(8h\)-bit opening \(x_{i,t,d'_t}\)
(giving an explicit \(H_0\)-collision in domain \(\mathtt{100}\)) or equals it (an exact
guess, probability at most \(2^{-7h}\) per allocated key opening since its only prior
exterior appearance is inside \(H_s^{\mathrm{sig}}\)). All three sources share the exact
same single check~\eqref{eq:17} and the exact same \emph{two} marked decisions (branches~7
and~8 of \(K=16\)). On each continuation return its bit multiplied by the indicator of a
selected collision passing~\eqref{eq:17}. On the LWE side this changes the restricted
difference by at most the guess bound plus the two tail sums. On the uniform side each
marked probability is at most \(\delta\). Complement the stopping continuation's marked
bit to subtract its signed gap. This gives \emph{two} decisions, with clipping, guess and
uniform-mark errors. The unstopped comparison only records the first mark, invisibly.
These algorithms use disjoint top blocks to build the public hash key and generate all
other keys locally. No branch needs the other branch's state.
\item Insert \textsf{E} for free by soundness and~\eqref{eq:19}--\eqref{eq:20} at this point.
Retain both tests and change the \S\,\ref{sec:4} key to explaining in \emph{two}
decisions with its statistical change. Every active stop is executable without that key's
trapdoor. Actual witnesses and sums still suffice for ordinary local proofs. Then change the
local proofs to provisional ones with conditional explanations on those actual witnesses by
\S\,\ref{sec:4}. Change~\eqref{eq:20} and its tapes to delayed generation
by~\eqref{eq:21}, appending the local explanation as common postprocessing. This order is
justified conditionally on the fixed authorized prefix. Finally delay all private completions
to exposure.
\end{enumerate}

These six decisions allow the batch-one application data in
\S\S\,\ref{sec:8}--\ref{sec:9} to use the exact same prefix and public roots.
They are computed after the prefix by a public algorithm on ordinary coins and known inputs in
steps 1--3. The certified path concerns only the externally fixed slot. It cannot depend on
subsequent application data. No second, independently supplied prefix is accepted. This proves
the stated six-term comparison. In particular a later disclosure of a proof for one slot does
not permit a fresh authenticated slot to reuse its path. An independent extraction experiment
can log the first \textsf{S} or \textsf{E} in the indicated execution. The calculation uses
their signed effect on the actual final bit, without a union of computational advantages over
applications.

\section{Committed transfers whose two roles can both be disclosed}\label{sec:8}

A proof of a sender's packet does not tell us how to open the receiver's request if
both roles are later exposed. We first solve this for the ordinary transfers of
\S\S\,\ref{sec:11}--\ref{sec:12}. The variant in \S\,\ref{sec:9} uses separate records.
Neither calls an ideal OT.

\subsection{Decoding a single record}\label{sec:8.1}

In addition to the \S\,\ref{sec:7} CRS use independent matrices \(D_c,D_l\) of height
\(d=\lambda+1\), width \(M\). In the real setup both are uniform. In the intermediate starting
distribution of \S\,\ref{sec:7.4}, \(D_c\) is genuine and \(D_l\) stays uniform. To
commit to a value, commit separately to each canonical bit by \(E_{D_c}\) of
\S\,\ref{sec:3}. Opening means supplying the value and all the short seeds. This
applies to base shares and to \emph{each} of two proposed transfer values. All seeds
are independent. In simulation \(D_c\) is explaining and \(D_l\) is genuine.

The record parameters are
\[
  W_0=2^{11}N b_\lambda f,\quad W_A=2W_0,\quad W_X=C_{\max} W_A,
  \qquad J=32\rho,\qquad L_0=16\rho .
\]
A pad matrix \(D\) is either \(D_l\) with box widths \(W_0\) in every coordinate, or \([A\mid
X_t]\) from a first-slot prefix with \(m\) widths \(W_A\) and one width \(W_X\). Write these
widths as \(w^*_j\). All ranges for ordinary draws have power-of-two size. At a column \(u\)
draw independent uniform
\[
  z\in\mathcal R^d,\quad w\in\prod_j[0,w^*_j-1],\quad
  a\in\{0,1\},\quad t\in[q/8,3q/8)\cap\mathbb Z .
\]
Here \(t\) locally denotes a fixed-width offset, independent of the test index. Publish
\[
  (V,d_0)=(D^T z+w,\ a q/2+t-u^T z)\pmod q \tag{22}\label{eq:22}
\]
and keep bit \(a\). A pad is the XOR of the \(a\)'s of \(J\) independent records. At a column
\(u=Dr\) with a permitted seed, read each bit as the half-circle indicator of \(r^T V+d_0\),
one exactly on \([q/2,q)\). Indeed for local columns its difference from \(a q/2+t\) has
absolute lift bounded by
\[
  MBW_0\le 2^{36}N^4 b_\lambda f
  =2^{68}b_\lambda^5 f^{13}<q/8 .
\]
For a master column the seed consists of a vector with entries at most \(\rho(W-1)\) and a last
entry at most \(\rho\), all nonnegative. Its corresponding bound is
\[
  \rho(m W W_A + W_X) \le 2^{37} N^5 b_\lambda f^3
  =2^{77}b_\lambda^6 f^{18}<q/8 .
\]
This uses \(m\le 2^8N\) and \(C_{\max}\le 2^8NW\). This margin motivates our larger single
polynomial modulus. Exact decoding holds even for adversarial valid tapes and independently of
the matrix distribution. All uses of~\eqref{eq:22} have independent record tapes.

\subsection{Flipping a pad without changing its records}\label{sec:8.2}

The argument applies to a genuine local matrix or a master matrix with genuine \(A\) and a failed test
\(P_t=0\) in~\eqref{eq:19}. Let \(\nu=(-s,1)\) be the corresponding secret column. In the lift
\(\xi\) of \(D^T\nu\) the ordinary entries have norm at most \(\eta\), and the extra master
entry has norm at most \(m\eta C_{\max}\) by~\eqref{eq:19}. Call \(u\) free when
\(|\nu^Tu|_q\ge3q/8\). At such a column the following efficient tape permutation flips a pad
with failure probability at most \(\delta\).

If \(\xi\ne0\), partition the \(w\) box into chains of step \(-\xi\). Pair successive elements
from the first point, leaving only the last in any odd chain unmatched. The interval of valid
integer steps through a point is found by intersecting its coordinate inequalities. The number
of chains is bounded by \((\prod_j w^*_j)\sum_j |\xi_j|/w^*_j\) by counting points without a
predecessor in boundary strips. Thus at most \(\max(M\eta/W_0,2m\eta/W_A)\le1/4\) are
unmatched. On a forward pair step replace \(z\) by \(z+\nu\), and on a backward step by
\(z-\nu\). If \(\xi=0\), keep \(w\) and move \(z\) by \(+\nu\) at an even last coordinate and
by \(-\nu\) at an odd one. This pairs all \(z\)'s because \(q\) is even and the last coordinate
of \(\nu\) is one. Each move fixes \(V\).

On a paired move of sign \(\sigma\), set \(a'=1-a\) and let \(t'\) be the canonical residue
\[
  t'=t+\sigma u^T\nu-q/2\pmod q .
\]
We restrict the move to \(t'\in[q/8,3q/8)\). It then fixes \(d_0\), and the reverse move
restores the original tuple. The shift has a lift of magnitude at most \(q/8\), so at least
half the \(q/4\) offsets qualify for each paired move. A fresh record qualifies with
probability at least \(3/8\). Swap only the first qualifying record of the pad, leaving all
others fixed. Eligibility and that first index are invariant. If none qualifies, leave the tape
fixed and flag failure. Its probability is at most \((5/8)^J\le\delta\). This is an involution
of the \emph{raw fair bits} including the identity on failures.

For a bit protected by XOR with several pads, changing the bit and flipping one pad at a
specified free column preserves all published fields on success. The choice to make the change
and the selected column must be fixed before inspecting the fresh records. For each fixed
choice, the resulting tape is uniform even when counting the identity branch. Couple the public
packets on success and charge failure unconditionally. There is no conditioning of the
comparison law on a later decision to corrupt or deliver.

\subsection{Request, commitment and answer}\label{sec:8.3}

An invocation has a fixed ordered pair of distinct identities, unique index, batch for the
answer, one choice \(b\), and two proposed ring values \(v_0,v_1\). The sender commits to them separately \emph{in its answer}, even if the underlying coins are reserved earlier. The payload on side \(a\) is the complete canonical opening of
its commitment to \(v_a\), including the value. Its bit length is fixed independently of all
coins and data. Prepare a different request for each payload bit, using the same prescribed
choice. All requests of a receiver are in its batch-one body. A \S\,\ref{sec:7} proof
checks that body as specified in \S\,\ref{sec:12}. No bit request is answered twice.

For each bit request and each test \(t\) of the \emph{actual batch-one proof prefix} send a
fresh master
\[
  U_t=A r_t+X_t z_t+bv,
  \qquad u_{t,a}=U_t+a v,\quad D_t=[A\mid X_t]. \tag{22a}\label{eq:22a}
\]
Here \(r_t,z_t\) are sums of fresh blocks as in~\eqref{eq:20}, independent of the proof's
witness encryptions. The chosen column has preimage \((r_t,z_t)\). For an extracted fresh
hostile request the \textsf{S} stop in \S\,\ref{sec:7} guarantees at least one failed
test. There
\[
  |\nu^T(U_t+bv)|_q\le m\eta\rho(W-1+C_{\max})<q/8 .
\]
The stronger last inequality follows from~\eqref{eq:3} with the chosen \(q\). The opposite
column is free. This fact holds for every accepted extracted choice and certified range of the
sums. For an honestly simulated prefix \emph{all} tests pass. Generate~\eqref{eq:22a} without
\(b\) and open later to either bit by the independent procedure~\eqref{eq:21}, using the same
\(\alpha_t\) as the proof. The comparison for these columns is conditional on the prefix.

Each bit request has \(L_0\) independent repetitions. On each side the two-bit XOR group
indexes four positions with \(J\) local columns apiece. In each repetition the receiver
designates a uniform position \(P\) on side \(b\). Only there does it form columns as
\(D_l r'\) with independent short seeds. All other columns are independent uniform bit
strings. It retains the designation, seeds and literal bits.

For the corresponding two payload bits \(x_0,x_1\), choose independent uniform minority
positions \(M_a\) on both sides of every repetition. At each position \(i\) use fresh pads on
\emph{all} that side's master columns and on \emph{each} of that position's local columns. Send
their records and
\[
  x_a\oplus[i=M_a]\oplus\text{all those pads}. \tag{23}\label{eq:23}
\]
Decode at the designated positions on the chosen side by \S\,\ref{sec:8.1}, take
majority for each bit with ties going to zero, and require that the recovered payload opens the
selected commitment, or close local progress. The enclosing packet proof checks the commitments and the
complete encoding of their actual openings with exactly one minority per side per repetition.
For honest answers to any fixed valid request the probability of at least half hits, per bit,
is bounded by
\[
  \Pr[H_{\rm hit}\ge L_0/2]\le
  3^{-L_0/2}\mathbb E\,3^{H_{\rm hit}}
  =(\sqrt{3}/2)^{L_0}\le\delta . \tag{24}\label{eq:24}
\]
Here the equality evaluates the right hand side for independent hit probability \(1/4\). We
will prove a first-event estimate against a rushing corrupt sender, without assuming its coins
are uniform.

\subsection{Hidden designations}\label{sec:8.4}

For an honestly generated request use~\eqref{eq:22a} with delayed opening. In this step \(D_l\)
is genuine. In each side and repetition draw a nonzero difference \(D_0\) with probabilities
\(1/2,1/4,1/4\) on \(1,2,3\). Conditional on this difference draw a uniform unordered pair
\(\{p,p\oplus D_0\}\) using a uniform \(p\). Both members have lists from short seeds. The
other two positions have literal uniform lists. Independently given \(D_0\), put \(F_0=0\) for
differences 2 or 3, and choose \(F_0\) fairly for difference 1. At any literal position the
probability of no free local column is at most \((3/4)^J\le\delta\) given the key, since
\(\nu\) has last coordinate one. Charge this for all such positions at creation.

To simulate an honest reply to this request we orient each pair as \(m_0,m_1\). The unpadded bits
in~\eqref{eq:23} are respectively 1 and 0 at these members and zero at the other two
positions. These are placeholders. If the eventual side bit is \(x\), its minority index must
be \(m_x\). Both member bits already agree. Change both other bits to \(x\) as needed using
\S\,\ref{sec:8.2} at the first free local column in each list. This explains the
entire sender tape given \emph{both proposed bits}, irrespective of the receiver choice.

For a chosen side whose intended bit is \(y\), the required receiver designation is
\[
  P^y=\begin{cases}m_y&F_0=1,\\m_{1-y}&F_0=0.\end{cases} \tag{25}\label{eq:25}
\]
If exposure precedes the reply, designate a uniform member then and at reply solve for the
unique orientation satisfying~\eqref{eq:25}. Otherwise use a fair orientation and~\eqref{eq:25}
at exposure. For an unchosen or unconstrained side use a fair orientation. A receiver tape
includes short seeds just at its designated positions. All other local lists, including other
hidden members, are their literal bytes. Pairs, flags and additional preimages are simulator
data only.

For fixed \(y\) and a fair orientation, \(m_y\) is uniform conditional on \(D_0,F_0\). The
difference \(P^y\oplus m_y\) is zero with probability \(1/4\), one with probability \(1/4\) and
each other difference with probability \(1/4\). Thus \((P^y,m_y)\) is uniform on the 16 ordered
pairs. For each fixed unordered pair and flag, the map from orientation to designated member is
bijective for either bit. In particular the early rule can expose a member before the input
determining \(y\) exists. The full conditional argument using this identity is in
\S\,\ref{sec:13}.

\section{A transfer whose decoding can be multiplied in its answer batch}\label{sec:9}

\subsection{Layout}\label{sec:9.1}

We distinguish \emph{ordinary transfers} (\S\,\ref{sec:8}, always answered in batch
two here) from \emph{votes} (this section). Both use the same two matrices \(D_c,D_l\). A vote
has one bit choice \(\beta\) at a receiver \(j\), a specified target side \(a\in\{0,1\}\), and
one bit \(x\) at a sender \(i\ne j\). Its intended bit is \(x\) for \(\beta=a\), and zero
otherwise. Call the two roles real and dummy respectively. In both roles the receiver will
compute a residue equal to the intended bit XOR one particular incidence bit. We keep the dummy
outcome. A sender need never know the role.

Fix a power of two \(B_0\ge2\) as in \S\,\ref{sec:11}. Vertices form a complete
bipartite graph with \(B_0\) vertices per part, numbered from zero. A position \(p=(p_0,p_1)\)
is an edge. For vertex \(M_0=(c,v_0)\), define
\[
  I(p,M_0)=[p_c=v_0].
\]
Each list consists of \(L\) separately generated votes with the same intended bit. Indices for
lists and the grouping into alternative publications are fixed in \S\,\ref{sec:11}.
Except for explicitly shared fields, tapes are independent across votes, positions,
columns and records.

\paragraph{Receiver in batch one.} Make master columns~\eqref{eq:22a} for \(\beta\), one per
test of the actual first proof prefix. For each channel \(b=0,1\) and each position \(p\), use
a list of \(J\) local columns. Draw an independent uniform edge \(P\). At \((\beta,P)\) form
the list from independent short seeds with \(D_l\). At all other locations use literal uniform
columns. Only one designation and one set of short seeds are on the party tape. This request is
specific to the vote. The channel \(b=a\) carries the real answer, and \(b=1-a\) the dummy
answer.

\paragraph{Sender in batch one.} Draw an independent provisional vertex \((c,v)\) uniformly,
and commit to its bits as part of the first state. Section~\ref{sec:9.2} gives the public
correction of its low index bit after batch one. For each \((b,p)\) use the following family of
records.

\begin{itemize}
\item There is one pad per master column on channel \(b\) and one per local column among
the \(J\) at \((b,p)\). Each pad uses \(k\) groups numbered \(s=0,\ldots,k-1\), each with \(J\)
records of~\eqref{eq:22}. Its ring value is \(\sum_s 2^s\sum_{r=1}^J a_{s,r}\), with
\(a_{s,r}\) the private record bit.
\item For every record draw \(z,w\) of~\eqref{eq:22} in this first batch. Publish the vector
\(V\) on a local record, and just the \emph{first \(m\)} entries of \(V\) on a master record.
These use only the CRS matrices \(D_l\) and \(A\). The remaining entry of a master \(V\)
depends on the receiver's first packet. Commit to the raw first-state fields as described in
\S\,\ref{sec:12}.
\end{itemize}

\paragraph{Sender in batch two.} The corrected vertex \(M_0\) and the actual requests
let the sender complete the remaining \(V\)-entries. With the independently reserved
record bits and offsets, it sends all \(d_0\)'s in~\eqref{eq:22} along with those entries.
For each \((b,p)\) it also sends the ring
element
\[
  C_{b,p}
  = \big( ([b=a]x)\mathbin{\mathrm{XOR}} I(p,M_0)\big)
  +\sum_{\text{pads at }(b,p)} \text{pad}. \tag{28}\label{eq:28}
\]
Here XOR takes bits to a bit, embedded as 0 or 1 in \(R\). All commitments, masters, channel
and role indices are part of the fixed relations. In particular the \emph{same} vertex is used
in both channels. No vote is used to carry any opening seed.

\paragraph{Receiver.} At \((\beta,P)\) subtract the weighted sum of the decoded record bits
from \(C_{\beta,P}\) in \(R\). Write \(W_\ell\) for the resulting residue at repetition
\(\ell\). For a record satisfying the relations, the margin in \S\,\ref{sec:8.1}
recovers its pad bit. The resulting vote still includes the incidence bit:
\[
  W_\ell=([\beta=a]x)\mathbin{\mathrm{XOR}} F_\ell,
  \qquad F_\ell=I(P,M_0). \tag{29}\label{eq:29}
\]
The receiver does not have to locate a correct repetition. We impose no test that an exposed
receiver made a particular internal vote decision. The \emph{calculation} used for its
contribution is forced by \S\,\ref{sec:12}. The error bits \(F_\ell\) are private
analysis variables.

\subsection{Forcing a miss in the intermediate experiment}\label{sec:9.2}

Add just \(D_s\) independent uniform \(d\)-by-\(L\) matrices \(J_i\) to the real CRS. In an
intermediate distribution with \(D_c\) genuine under secret \(s_c\), use
\[
  J_i=U_i+[s_c]_iG, \tag{30}\label{eq:30}
\]
where all the \(U_i\)'s are genuine under one independent secret. They are unrelated to the
other keys. The commitments for the following four bits are first-state columns under \(D_c\).
They are the two low bits of \(P_0,P_1\) (one per index), the side \(c\), and the low bit of
\(v\). There is a separate quadruple per repetition.

For that repetition the prediction bit is
\[
  p_\ell=\operatorname{low}(P_c)
  \mathbin{\mathrm{XOR}}\operatorname{low}(v).
\]
Compute this on the nearest decodings with a public branching program as in
\S\,\ref{sec:4}. It reads at most \(4D_s\) secret bits with repetitions, storing the
decoded bits and one accumulator. Give the terminal for prediction \(p_\ell\) label \(p_\ell
G_\ell\). Evaluate the recursion~\eqref{eq:11} with the \(J_i\)'s, and take the digits of the
sum of the \(L\) roots plus the vector \((q/2)e_d\). Call them \(h_\ell\). In repetition
\(\ell\), flip the low bit of \(v\) by \(h_\ell\) to obtain \(v_0\). This completes the vertex
\(M_0=(c,v_0)\). It is a deterministic public correction of the committed seed, used privately
in~\eqref{eq:28}.

At the intermediate key, for any valid first openings, the prediction uses their actual bits by
the binding margin. If every \(F_\ell=1\), every corrected index agrees with the designated
endpoint, hence \(h_\ell=p_\ell\) throughout. Projecting as in \S\,\ref{sec:4} would
give norm \(q/2\) bounded by \(4D_s L^2\eta<q/2\). This contradiction is deterministic,
including when both endpoints collude and choose commitments after seeing all other first
packets. Later we explicitly retain a stop at an all-hit list. The correction remains public at
the explaining key. When honest first commitments are replaced with independent uniform
columns, a fresh honest provisional vertex can instead be completed from any uniform corrected
vertex by the inverse flip. Section~\ref{sec:14} specifies the conditioning when the sender or
receiver is disclosed.

\subsection{The form of the decoder}\label{sec:9.3}

Let \(S_j\) denote the private first-state fields of receiver \(j\) specified below. A vote has
a fixed polynomial list of terms
\[
  W=\sum_\gamma c_\gamma H_\gamma(S_j). \tag{31}\label{eq:31}
\]
Each bit function \(H_\gamma\) uses only batch one and private first-state bits. It has a
uniform polynomial-size Boolean formula of depth logarithmic in the record description size
including the security parameters. Each ring coefficient \(c_\gamma\) is public after batch
two. The list and the formula layouts, including which bits may be read, can be fixed before
any packets are seen.

Indeed expand the choice of channel and position using the bit \([\beta=b,P=p]\). For the first
term use this bit with coefficient \(C_{b,p}\). For a local record enumerate the possible
offset field \(d_0\in R\). For a master record enumerate both \(d_0\) and the last entry of
\(V\) in \(R\). For each candidate use the same position bit AND the half-circle test of
\S\,\ref{sec:8.1} at the candidate fields and the already public vector entries. The
coefficient is \(-2^s\) if the fields agree with batch two and zero otherwise. The test
reads the designated short seed of the corresponding list index or the master sums from
the receiver's first state. It is defined even at a nonselected position by using the same
private fields there. Its multiplier vanishes there. Thus~\eqref{eq:31} is a literal identity
for the decoding algorithm. In particular the number of guesses is at most \(q^2\) \emph{per
record}, with no Cartesian product over the records.

For clarity, form each modular dot product by binary partial products, reducing modulo \(2^k\)
by discarding high bits. Compress triples of words into two by parallel bit sums modulo two and
majority carries shifted one place. Repeat, keeping the last one or two words of an incomplete
triple, for \(O(\log m+\log k)\) levels. Finish with the usual interval composition of carry
maps on one bit, in a balanced tree. A segment sends the input carry \(b\) to \(g\lor(p\land
b)\), and two successive segments compose by Boolean gates of constant depth. The high output
bit is the desired test. Position equalities use balanced conjunctions. Sums in the master
seeds may either be committed derived bits or obtained by the same additions. This gives
bounded fan-in and logarithmic depth. Copying out a single output to a formula costs at most an
exponential in that depth, hence polynomial. Treat each public field as an input to a fixed
layout even if some coefficients vanish.

\section{Multiplying a first-state function by a private scalar}\label{sec:10}

For distinct parties \(l,j\), let \(l\) hold a scalar \(z_l\in R\) by its second send and let
\(j\) have private bits \(S_j\) from batch one. For a function \(H\) of
\S\,\ref{sec:9.3} we give additive contributions
\[
  -r\ \text{at }l,\qquad r+z_l H(S_j)\ \text{at }j . \tag{32}\label{eq:32}
\]
The same procedure works for a ring function expressed by a logarithmic-depth polynomial-size
arithmetic formula over \(R\), with private leaves at \(j\) equal to bits. We require only
simple instances of this extension. For \(l=j\) use the local product without masks or
transfers. Each invocation is independent, including between different candidate fields
in~\eqref{eq:31}.

\subsection{A product of elementary matrices}\label{sec:10.1}

Following the algebraic straight-line matrix-program framework of Ben-Or and
Cleve~\cite{bc} and Kilian-style intermediate masks~\cite{kilian},
we represent logarithmic-depth formulas as randomized products of elementary matrices.
Replace Boolean AND with multiplication, NOT with one minus the input and OR with
\(1-(1-x)(1-y)\). Fixed small gates have constant-depth formulas. Form \(r+z_l H\) with \(r\)
uniform at \(l\), using public or sender-only constants and receiver-bit leaves. The
matrices are upper unitriangular over \(R\), with identity \(1_G\) and \(E_{uv}(a)=1_G+a
e_{uv}\) for row \(u<v\). An expression for \(a\) can be converted to an ordered word with
product \(E_{uv}(a)\).

\begin{itemize}
\item A leaf gives one matrix. Addition concatenates words on the same endpoints. Negation
reverses and inverts.
\item For multiplication split the interval at an interior position \(w\). If the two subwords
have products \(A=E_{uw}(a)\) and \(B=E_{wv}(b)\), use the word for
\(ABA^{-1}B^{-1}=E_{uv}(ab)\), by matrix multiplication.
\end{itemize}

For depth \(D\), endpoints \(1,2^D+1\) and midpoint splits suffice. At most \(4^D\) factors are
needed for a binary tree of depth \(D\) with unary negations allowed. Matrix inversion is
polynomial by triangular substitution. Every factor \(T_h\) uses at most one receiver-bit leaf.
Include repeated occurrences with separate transfer names. No group hardness assumption is
involved.

\subsection{Delivery and the conditional distribution}\label{sec:10.2}

For a word of length \(m_0\) sample independent uniform unitriangular \(B_1,\ldots,B_{m_0-1}\)
at \(l\), with endpoints \(B_0=B_{m_0}=1_G\) (local notation). Each strict upper entry is
sampled with \(k\) literal bits. For each occurrence deliver
\[
  L_h=B_{h-1}^{-1}T_h B_h \tag{33}\label{eq:33}
\]
to \(j\) by ordinary transfers of its strict upper entries. Propose the two matrices for the
two possible values of that occurrence, using the same \(B\)'s. For a constant use identical
proposals and choice zero. Batch-one requests are possible since every choice is an already
specified first bit or zero. The receiver multiplies the delivered matrices in order and takes
the top right entry. Cancellation of all \(B\)'s proves~\eqref{eq:32} exactly for every
supported set of coins. The sender uses its negative mask and needs no return message.

For fixed operands, the \emph{selected sequence} in an honest answer has the following
conditional generation. Draw its top right product entry \(m'\) uniformly. Draw the first
\(m_0-1\) matrices independently uniformly, and force the last matrix by the product
\(E_{1,2^D+1}(m')\). This follows from the bijection
\[
  r=m'-z_lH(S_j),\qquad
  B_h=T_h^{-1} B_{h-1} L_h\quad(h<m_0). \tag{34}\label{eq:34}
\]
The last equality in~\eqref{eq:33} then follows from the product. In particular the joint law
of all delivered matrix entries, including constants, is independent of the private operands at
a fixed public layout. It can be reversed on disclosure of a previously hidden sender, using
the now known receiver bits of an already exposed recipient. When the sender is exposed first,
draw its entire true tape and retain both matrices per occurrence. Section~\ref{sec:13} handles
the associated openings and full transfer tapes. This is an information-theoretic statement
about the arithmetic inside the comparison.

\section{Computing a public vector of cubics}\label{sec:11}

\subsection{One candidate for the vector}\label{sec:11.1}

We can now distribute the cubic computation among the parties, including terms
whose three factors come from different owners. Let \(D_*\) in \S\,\ref{sec:6.4} have
length \(s_*\). We expand \(Q_d(X^+)\) into monomials of degree at most three with public
vector coefficients, padding the list to the largest required layout. For a common
rule we append a coordinate equal to one, contributed as one
by party 1 and zero by the rest. Pad short monomials with this coordinate. For a triple write
\(X,Y,Z\) locally for its three scalar aggregate variables. The notation \(Y\) here is local to
the triple. Write \(X_i,Y_i,Z_i\) for party \(i\)'s three contributions. Variables and indices
may repeat.

For the terms \(\sum_i X_iY_i Z\), multiply \(X_iY_i\) by each \(Z_l\) using
\S\,\ref{sec:10} with receiver \(i\). The receiver function is a product of two words
expressed as balanced sums of their weighted digits. For \(i\ne j\) and \(0\le b<k\) use
\[
  \beta=[Y_j]_b,\qquad
  v_0=r_{ijb},\qquad v_1=r_{ijb}+2^b X_i,\qquad
  r_{ijb}\gets R. \tag{35}\label{eq:35}
\]
The sender \(i\) draws this mask in batch one. For each side \(a\) and digit \(s\) of \(v_a\)
make a list of \S\,\ref{sec:9} with target \(a\), bit \(x=[v_a]_s\) and choice
\(\beta\). There are \(2k\) lists per~\eqref{eq:35}. Define
\[
  V'_{ijb}=\sum_{a,s}2^s W_{a,s,1}.
\]
The last subscript denotes repetition one. If every incidence in these lists is zero,
\(V'_{ijb}=v_\beta\). Compute contributions for
\[
  \sum_{i\ne j,b}\big(V'_{ijb} Z-r_{ijb} Z\big) \tag{36}\label{eq:36}
\]
by expanding~\eqref{eq:31} and~\eqref{eq:32} for \(Z_l H_\gamma\) for every \(l\), and using
\S\,\ref{sec:10} also on the negative term with receiver \(i\) and function
\(r_{ijb}\). This is just a first-state word. Each party adds its local terms with the public
coefficients, using the actual batch-two fields in~\eqref{eq:31}. In the absence of hits,
\eqref{eq:36} is exactly \(\sum_{i\ne j}X_i Y_j Z\), by summation over digits. Together with
the diagonal this gives \(XYZ\). Each triple gets a disjoint instance, including fresh
masks in~\eqref{eq:35}. We weight each result by its public vector coefficient and write \(D'\) for the
resulting vector sum, prior to the corrections below. Even for arbitrary hits the value is a
fixed ring expression obtained by using~\eqref{eq:29}.

\subsection{Detecting and hiding faulty candidates}\label{sec:11.2}

Make \(G_0=\rho\) independent copies of this calculation, called groups, on the same \(X^+\).
Names, first masks~\eqref{eq:35}, votes, matrix products and all their private coins are
separate. In one group let \(H_0'\) count its lists. This number depends only on the padded
monomial layout, party count and \(k\), independently of \(B_0\). Thus we can set the
latter to the least power of two satisfying
\[
  B_0\ge 4L\max(1,H_0').
\]
Call a group good when every incidence in it is zero. For each list \(a'\) in this group and
\(\ell=2,\ldots,L\), put
\[
  \epsilon_{a',\ell}=W_{a',\ell}-W_{a',1}.
\]
Each party \(l\) supplies a fresh vector \(R_{a',\ell,l}\in R^{s_*+\rho}\), independently uniform on the honest reserved tape. The vector for the group is
\[
  U=(D',0^\rho)+
  \sum_{a',\ell\ge2}\left(\sum_l R_{a',\ell,l}\right)
  \epsilon_{a',\ell}. \tag{37}\label{eq:37}
\]
This notation sums over every list and every \(\ell\ge2\). Implement each product
using~\eqref{eq:31}--\eqref{eq:33} separately for the two votes, with the \emph{same private
scalar} in those two terms but fresh matrices and masks in each use. No party must know
\(\epsilon\). The receiver functions include ordinary choice bits, preimages and public first
entries. They do not read any fresh second coin.

If every list has at least one miss, a bad group has a list with both a hit and a miss. In that
list the intended bit is fixed. Consequently at least one \(\epsilon\) is 1 or \(-1\), a unit.
If one party's fresh vectors are still free, the corresponding vector in~\eqref{eq:37} makes
the entire bad group uniform. This includes the \(\rho\) check entries. A good group has vector
exactly \((D_*,0^\rho)\). The conditional version needed against rushing and exposure is
established in \S\,\ref{sec:15}. In particular~\eqref{eq:37} conceals the erroneous
coordinates as well as checking the result. Publishing just a check for an unmasked erroneous
product could reveal a scalar multiplied by a one-bit error.

\subsection{The value to be recovered}\label{sec:11.3}

Concatenate the groups. For each directed edge \(i\to j,\ i\ne j\), transfer a vector
\(p_{ij}\) of that length by ordinary transfers of identical pairs with choice zero, using independent uniform reserved entries. These are separate from every
multiplication. If \(A_i\) is the vector of party \(i\)'s local contributions in
\S\S\,\ref{sec:11.1}--\ref{sec:11.2}, define the target for local recovery by
\[
  u_i=A_i+\sum_{j\ne i}(p_{ji}-p_{ij}). \tag{38}\label{eq:38}
\]
After summing the \(u_i\)'s, the decoder selects the first group in the fixed order whose
check entries vanish. If no such group exists it returns explicit \(\bot\)
(\(\mathsf{abort}\) in \S\,\ref{sec:1.2}). Otherwise parse the group's data as \(T,D_v\), check evenness,
evaluate~\eqref{eq:26}--\eqref{eq:27} and use \S\,\ref{sec:5} on the input colors and
resulting table. Reject a failed evenness test. Define deterministic total defaults for
evaluating any otherwise ill-formed table of residues, including ties as in
\S\,\ref{sec:2}. Only the designated terminal mask bits are needed in addition to the
public result.

\section{The two packets}\label{sec:12}

\subsection[Two private calculations]{T\kern.07em wo private calculations}\label{sec:12.1}

The cubic calculation specifies what each party contributes. To fit it into two
packets we must distinguish what a party can reserve before seeing any request from
what it can choose after the first batch. The real protocol-local CRS consists of
the real key of Section~\ref{sec:7.2}, the
independent matrices \(D_c,D_l\) of Section~\ref{sec:8} and the \(J_i\)'s of
Section~\ref{sec:9.2}. Its length in uniform bits is
\[
  4h^3+4h^2+3h+Lm+3D_s L^2+3LM .
\]
Neither the roster nor the computation occurs in setup. All copies of a primitive use
the same indicated public keys, with distinct indices and independent honest coins. Both
types of ordinary transfers below use the \emph{actual first prefix} of the requester
for~\eqref{eq:22a}.

We call the instances of Sections~\ref{sec:8}--\ref{sec:11} used to calculate~\eqref{eq:38}
the \emph{core}. Party \(i\) posts the following first data in the core:
\begin{itemize}
\item its input colors and commitments under \(D_c\) to its first state, in particular the
four columns per repetition used in~\eqref{eq:30};
\item its vote requests and early record entries; and
\item its ordinary requests for receiving~\eqref{eq:33} and the directed pads.
\end{itemize}
The state contains the full \(X_i^+\) of Section~\ref{sec:6}, all structural constants,
\eqref{eq:35}'s masks, the vote choices, edges, master tapes and sums, designated seeds
and literal lists, provisional vertices and early record tapes. It includes every
ordinary request tape. In addition, \emph{all} core answer coins belong to this first
state. These include every remaining vote bit and offset, all~\eqref{eq:37} vectors,
\eqref{eq:32} masks, \eqref{eq:33} intermediate matrices, pads~\eqref{eq:38},
proposed-value commitment seeds and complete minority and record coins of ordinary
answers. The choices for the core matrix requests are exactly the indicated private first
bits of~\eqref{eq:31}, \eqref{eq:35}, the diagonal calculation or fixed zero. The
functions never read coins for generating early sender records, ordinary request coins,
their own proof data or subsequently introduced requests. All required raw bits have
their original independent laws. There is no need to sample a value depending on another
party at this stage.

Write \(P\) for the public argument consisting of the required first fields of the core,
the roots \(X_t\) of Section~\ref{sec:7} on the actual first prefixes, the public
corrections of~\eqref{eq:30}, input colors, CRS and any layout constants. It omits all
requests of the new layer and proof suffixes. The corrections and roots are computed
\emph{outside} the matrix calculations from the same public strings by everyone. In
particular there is no depth requirement on computing them. The private data and coins
just described determine a bit string
\[
  b_i=F_i(P). \tag{43}\label{eq:43}
\]
It consists of the remaining vote fields including~\eqref{eq:28}, and the core ordinary
answers, including both commitments, all records and~\eqref{eq:23}.
Formula~\eqref{eq:43} does not contain a proof, any new transfer, or a
contribution~\eqref{eq:38}. Its bit layout is fixed. It is a function even for a party
that never sends again.

The other calculation of party \(i\) takes \(P\), its own private core data, its own
\(b_i\), and the other \(b_j\)'s as arguments. It performs the core ordinary decoding of
Section~\ref{sec:8} with the actual majorities, checking every selected opening of every
incoming core ordinary transfer. Let \(a_i\) be the AND of the checks, with empty AND
equal to one. With the recovered values it performs~\eqref{eq:31}--\eqref{eq:38},
including all local terms. Totalize any failed parsing by zeros before using failed
values. With \(s_0=G_0(s_*+\rho)\), its result in \(R^{1+s_0}\) is
\[
  g_i=\big(a_i,\ a_i u_i^{\rm dec}\big). \tag{44}\label{eq:44}
\]
Here \(u_i^{\rm dec}\) is~\eqref{eq:38} using the decoded values. There is no check on
which vote hit. All incoming \emph{ordinary} commitments are checked in~\eqref{eq:44},
including on an exposed party's calculation. In particular a colluding pair cannot use
an altered but unchecked product entry to change a passing result. A failed bit causes
explicit \(\bot\) (\(\mathsf{abort}\) in Section~\ref{sec:1.2}). This bit is needed even if the probability of an honest majority error is
tiny.

The following nested two-layer construction---using the fixed inner group
\(\mathrm{GL}_3(\mathbb F_2)\) in Section~\ref{sec:12.2} and the growing outer
upper-unitriangular group \(\mathrm{UT}_D(\mathbb Z_q)\) in Section~\ref{sec:12.3}---allows
a public evaluation of~\eqref{eq:44} in the same packet as~\eqref{eq:43}. The
superscript ``dec'' distinguishes the literal decoder from later logical selections.

\subsection{Encoding \texorpdfstring{\eqref{eq:43}}{(43)} in \texorpdfstring{\(\mathrm{GL}_3(\mathbb F_2)\)}{GL3(F2)} before the public argument is known}\label{sec:12.2}

A fixed output bit of~\eqref{eq:43} has a polynomial-size bounded fan-in Boolean formula
of logarithmic depth in the padded computation size. Here and below the size parameter
includes the security parameter and the fully expanded core layout. We give details
since polynomial-time evaluation alone would be insufficient.

\begin{enumerate}
\item Equality, indexed comparisons, binary sums, modular products, dot products and
polynomial lists of such products followed by a sum use the carry construction of
Section~\ref{sec:9.3}. Every bit of a partial product starts as an AND. A comparison uses
the sign of an extended subtraction or the first differing bit. The high bit of a
canonical residue gives the half-circle test. A list of XORs is a balanced tree. A fixed
number of layers of these operations has logarithmic depth.
\item The last \(V\)-entry, offsets, incidence, digits of~\eqref{eq:35},
and~\eqref{eq:28} use just these operations. The word layouts of Section~\ref{sec:10} are
fixed before any messages. Their unmasked elementary factors are \emph{leaves}, with
constants, public-data bits, local scalars or one hypothetical receiver bit. Only the
two alternatives of each factor are required. Intermediate triangular masks \emph{and
their inverses} can be calculated privately before the first packet and supplied as
private constants, with the inverse deterministically recomputed in the first relation.
Thus each entry of~\eqref{eq:33} is a sum of products of a bounded number of entries.
There is no long product in~\eqref{eq:43}.
\item The bit commitments of these entries and pads are linear maps of reserved seeds
plus bit shifts. The record and minority calculations for the openings have the same
depth bound. Publicly computed fields such as \(X_t\) are individual inputs. Neither
recursion~\eqref{eq:11} nor a verification of a packet is part of~\eqref{eq:43}.
Unrolling a single output of a bounded fan-in circuit of depth \(O(\log m')\) costs
\((m')^{O(1)}\) for size parameter \(m'\).
\end{enumerate}

For the inner layer we instantiate the three-register elementary-matrix formula
compilation of Ben-Or and Cleve~\cite{bc} and Kilian-style group-program
randomization~\cite{kilian} over the fixed group \(\Gamma=\mathrm{GL}_3(\mathbb F_2)\),
together with formal-address precomputation inspired by the commitment-circuit layout
of~\cite{blpv}. The order of \(\Gamma\) is \(|\mathrm{GL}_3(\mathbb F_2)|=7\cdot 6\cdot
4=168\) by choosing linearly independent columns. For any distinct indices \(r,s\in\{1,2,3\}\)
write \(E_{rs}(z)=I+z e_{rs}\). For three distinct indices \(r,t,s\), direct
multiplication gives
\[
  [E_{rt}(z),E_{ts}(z')]=E_{rs}(zz'),\qquad [A,B]=ABA^{-1}B^{-1}.
\]
The indices need not be increasing. Rewriting Boolean operations as arithmetic over
\(\mathbb F_2\) (NOT as \(1+x\) and OR as \(x+y+xy\)) and applying the recursion of
Section~\ref{sec:10.1} with the spare index gives a word of polynomial length for each
output bit \(b\), with product \(E_{13}(b)\). Each occurrence is constant with respect
to \(P\) or reads one specified bit of \(P\); private bits count as constants for this
purpose. Repeated and reversed occurrences occupy separate positions, and the word
layout is independent of all private and public bits.

For a word \(T_1,\ldots,T_m\) introduce independent intermediate \(\Gamma\)-masks
\(B_h\in\mathrm{GL}_3(\mathbb F_2)\) for \(0<h<m\), with \(B_0=B_m=I\). At each position
store
\[
  W_h(d)=B_{h-1}^{-1}T_h(d)B_h. \tag{45}\label{eq:45}
\]
There are two formal addresses \(d\in\{0,1\}\) for a position reading a public bit of
\(P\) and one address for a constant. All nine entries of each alternative are stored as
literal bits. Indices here are local to the word. The \emph{active} address is the bit
of \(P\), or the sole address at a constant position. The list of active
\(\mathrm{GL}_3(\mathbb F_2)\) matrices for every bit of \(b_i\) is denoted \(w_i\). It
is computable by \(i\) once the first batch is fixed. Each bit of \(b_i\) is recovered
by taking the \((1,3)\) entry of its product. The formula per bit has logarithmic depth
because each node of a balanced product tree multiplies two \(3\times 3\) binary
matrices.

Honest intermediate masks in~\eqref{eq:45} use \(\rho+8\) raw fair bits reduced modulo
\(168\) into the lexicographic list of invertible matrices in
\(\mathrm{GL}_3(\mathbb F_2)\). All choices are supported. Because \(168\) does not
divide \(2^{\rho+8}\), this real sampler is \emph{not} exactly uniform over \(\Gamma\):
for instance, at \(\rho=4\) we have \(4096 = 24\cdot 168 + 64\), so \(64\) elements have
\(25\) preimages and \(104\) have \(24\), giving exact total variation distance
\(\operatorname{TV}(\text{real mask}, U_\Gamma) = 13/1344 < 2^{-4}\). In general,
replacing the honest mask draw by the uniform law \(U_\Gamma\) paired with its
conditional raw-bit index costs at most \(168/2^{\rho+8} < \delta\) per mask by counting
the two fiber sizes (for index \(a\in\{0,\ldots,167\}\), the raw integers are
\(a+168j < 2^{\rho+8}\), \(j\ge 0\), sampled conditionally via Section~\ref{sec:2}).

Within the intermediate hybrid where the intermediate \(\mathrm{GL}_3(\mathbb F_2)\)
masks are uniform, for each fixed public assignment and private data the conditional law
of the active sequence is \emph{exact}: it is uniform over all \(168^{m-1}\) sequences
in \(\Gamma^m\) with product \(E_{13}(b)\). Indeed, from the first \(m-1\) entries the
exact inverse recurrence \(B_h = T_h^{-1} B_{h-1} W_h\) (\(1\le h<m\)) uniquely recovers
every intermediate mask, and the last factor follows from the product identity. Thus
\emph{once the public address is fixed}, the active sequence can be sampled given only
the target bit \(b\), and the full table~\eqref{eq:45} (including all inactive
alternatives) can be recovered on later exposure once the private data are known. This
exactness holds for a single address assignment; the protocol never queries two
addresses at the same occurrence.

\subsection{Encoding \texorpdfstring{\eqref{eq:44}}{(44)} in \texorpdfstring{\(\mathrm{UT}_D(\mathbb Z_q)\)}{UTD(Zq)} on the active factors}\label{sec:12.3}

For the outer layer, party \(i\) compiles a word for each scalar coordinate of
\(g_i\) in~\eqref{eq:44}. For \(j\ne i\), the external input is now the active inner
factor string \(w_j\) from~\eqref{eq:45}, with the bits of~\eqref{eq:43} recovered via
the balanced \(3\times 3\) binary matrix products. Party \(i\)'s own fields are
constants at this stage, with all private inputs of \(i\) hardwired into its word. The
outer word takes values in the growing upper-unitriangular group
\(\mathrm{UT}_D(\mathbb Z_q)\) of dimension \(D\) determined by the fixed padded layout,
with product \(E_{1,D}(g_{i,c})\). Each factor reads either no outside input or a single
specified bit of one \(w_j\).

Here is a polynomial-size proof that avoids assuming general iterated multiplication of
polynomial-dimension matrices lies in logarithmic-depth Boolean circuits. Majority
decoding, opening verification, vote coefficients and tests, and individual recovered
ring entries all have logarithmic-depth Boolean formulas per bit by
Sections~\ref{sec:9.3} and~\ref{sec:12.2}: majority compares an integer count with the
fixed threshold, the binding check uses only the public matrix, recovered value and
recovered seeds, and the validity coordinate \(a_i\) is a balanced conjunction. Convert
these Boolean formulas to arithmetic over \(R=\mathbb Z_q\) as in Section~\ref{sec:10.1}
and reassemble residues by weighted bit sums. The remaining operations are additions and
multiplications, including balanced products of \emph{matrices} of polynomial dimension
for~\eqref{eq:33}, scalar extraction by fixed row and column selector vectors, and the
sums and products in~\eqref{eq:36}--\eqref{eq:38} and~\eqref{eq:44}. A local receiver
function uses its own first bits and public fields, and coefficients of \(Q_d\) depend
only on the public first batch. This yields a logarithmic-depth binary formula of matrix
additions and conformable multiplications, with scalar expressions viewed as
\(1\times 1\) matrices. A product entry of a long word is used only
arithmetically as a residue and is never fed back into a Boolean bit test.

For disjoint ordered index blocks \(U<V\), define \(E_{UV}(M)\in\mathrm{UT}_D(\mathbb Z_q)\)
by placing the rectangular matrix \(M\) in block \((U,V)\) of the \(D\times D\) identity
matrix. Matrix addition corresponds to word concatenation on the same block endpoints,
and for a fresh intermediate block \(U<W<V\),
\[
  [E_{UW}(M),E_{WV}(N)]=E_{UV}(MN). \tag{46}\label{eq:46}
\]
Indeed, writing \(E_{UW}(M)=I+A\) and \(E_{WV}(N)=I+B\), we have \(A^2=B^2=BA=0\) over
any commutative ring (without invertibility or field assumptions on \(M,N\)), so
\((I+A)(I+B)(I-A)(I-B)=I+AB=E_{UV}(MN)\). Assign intermediate blocks recursively in
interval order; addition may reuse endpoints with all interior blocks fresh. A matrix
assembled from scalar formulas is the sum of its single-entry matrices, implemented by
concatenating scalar words on the corresponding row and column endpoints with private
interior blocks (or surrounded by constant selector vectors in a balanced sum, adding
logarithmic depth once at assembly). Polynomially many blocks of polynomial width
suffice. A matrix formula of depth \(d'=O(\log m')\) expands to at most \(4^{d'}\)
factors, with negations implemented by reversing and inverting subwords. Padding yields
first and last scalar endpoints. In particular, \eqref{eq:46} avoids paying an extra
logarithmic depth factor per level of a growing matrix product.

Independently for each outer word, party \(i\) draws fresh intermediate masks in the
full upper-unitriangular group \(\mathrm{UT}_D(\mathbb Z_q)\) exactly as
in~\eqref{eq:33}, with identity endpoints, producing factors \(L_h\).
Equation~\eqref{eq:38} already pads the output, so no extra additive mask is required
for~\eqref{eq:44}. At a constant leaf, send the strict upper entries directly. At a leaf
reading a bit of \(w_j\), the two alternatives for each strict upper entry are proposed
via ordinary ring transfers using the same two adjacent intermediate masks at that
occurrence; repetitions are separate. Because strict upper entries of
\(\mathrm{UT}_D(\mathbb Z_q)\) are sampled directly as uniform \(k\)-bit strings in
\(R=\mathbb Z_{2^k}\), there is no modular-reduction bias at the outer layer. With fixed
assignment and prescribed product \(E_{1,D}(y)\), the selected outer factor sequence is
uniform over exactly
\[
  q^{\binom{D}{2}(m-1)} \tag{47}\label{eq:47}
\]
equiprobable sequences of length \(m\) in \(\mathrm{UT}_D(\mathbb Z_q)^m\), by the exact
inverse recurrence \(B_h=T_h^{-1}B_{h-1}L_h\) (\(1\le h<m\)) of~\eqref{eq:45} in
\(\mathrm{UT}_D(\mathbb Z_q)\) (including constant positions). Conditional on \(y\), no
other operand is needed to sample the selected outer sequence; upon exposure with the
actual operands, the recurrence recovers \emph{both} proposals at every binary leaf. No
matrix inverse needs to be computed by a small formula at this outer layer.

What is original relative to the classical antecedents~\cite{bc,kilian,blpv} is
precisely this nested, addressed pairing of the fixed inner group
\(\mathrm{GL}_3(\mathbb F_2)\) with the growing block-commutator outer group
\(\mathrm{UT}_D(\mathbb Z_q)\), coupled to reserved-coin core commitments, delayed
arithmetic tapes, authenticated-slot proofs, and a single concurrent \(K=16\) hybrid
reduction.

\subsection{The addresses, packets and relations}\label{sec:12.4}

For each nonconstant leaf of \(i\)'s outer word reading a bit in a position of \(w_j\),
party \(j\) posts in batch one a separate Section~\ref{sec:8} ordinary transfer request
for \emph{each possible formal address} of that position of~\eqref{eq:45}, using the
corresponding bit of that alternative as its choice. This is repeated with independent
coins for each transferred strict upper entry and payload bit, using the same prescribed
choice for its invocation. There are at most two formal addresses per position, even
though~\eqref{eq:43} as a whole takes exponentially many possible public inputs. In
batch two, party \(i\) answers only the active request, and party \(j\) publicly
releases the active choice and \emph{all receiver coins} of that active request. A
public evaluator therefore recovers the selected entries of~\eqref{eq:47}. Call these
the \emph{outer} ordinary transfers. Inactive requests receive no honest replies and no
public tape release; in particular a corrupt receiver knowing both request tapes cannot
obtain two honest answers. It is essential that each responder derives the active
addresses independently from the authenticated first batch.

The following specifies both packet relations in enough detail to fix their witnesses.
All fields have fixed widths, exact operations and range checks from the preceding
sections. Distinct commitments use independent seeds. Each packet consists of one
Section~\ref{sec:7} prefix, the body below, and the remainder of one Section~\ref{sec:7}
proof. Its public statement includes the CRS, registration, authenticated slot, its own
prefix, body and the entire preceding batch (if any). Verification of earlier proofs is
external; no proof checks itself.

\begin{itemize}
\item \textbf{First packet.} Besides the public core first data, send \(D_c\) bit
commitments to all remaining private fields specified here and all outer requests. The
committed first application state comprises the private input, the complete core state
and reserved core answer tapes of Section~\ref{sec:12.1} (including all core ordinary
requester coins), the raw \(\mathrm{GL}_3(\mathbb F_2)\) mask randomness of~\eqref{eq:45},
and all outer requester coins. Include the derived vote bits read by~\eqref{eq:30} as
committed fields with their prescribed values, using exactly one column per occurrence
read by~\eqref{eq:30}. The committed string excludes the commitment seeds for this very
string and the proof coins. The first witness opens this string. It checks every
structural zero, unit and bit, input color and dummy convention, all core first fields,
vote and core ordinary requests with the actual prefix, designation and literal-list
rules, master blocks, sums, early records, and all lengths and ranges of reserved raw
fields. It constructs all formal alternatives of~\eqref{eq:45} with the specified masks
and verifies all outer requests on their prescribed bits, including repeated
occurrences. Honest draws use fair bits; verification checks membership and
consistency, never uniformity.
\item \textbf{Second packet.} Send \(b_i\), \(w_i\), the active outer receiver tapes,
the direct outer factors and all active outer answers of Section~\ref{sec:12.3}. The
witness opens the same committed first string and supplies the fresh outer
\(\mathrm{UT}_D(\mathbb Z_q)\) masks, outer commitment seeds and outer transfer answer
coins. It checks all deterministic derivations of \(P\), \eqref{eq:43}, \eqref{eq:45},
active addresses, released active receiver strings, and every factor and proposal of
Section~\ref{sec:12.3}. For~\eqref{eq:43}, this includes recomputing~\eqref{eq:28} on
both channels from the corrected common vertex, all proposed-value commitments, and
exact encodings of their openings via~\eqref{eq:23} on the prescribed requests. It
enforces~\eqref{eq:33} on both alternatives with shared intermediate matrices, identical
scalars for the paired uses in~\eqref{eq:37}, the negative masks and outgoing directed
pads. The outer proposals verify the word \emph{construction} treating each peer bit as
a formal binary leaf, with a single intermediate-mask assignment per word; both outer
commitments and the exact encrypted openings are checked. No peer's \(b_j\), \(w_j\),
active request tape or second answer is required by this sender, and the second proof
does not assert that another party's private decoder will succeed.
\end{itemize}

The public local decoder requires both complete valid batches. It checks the disclosed
active outer choices against \(w_i\), recomputes their outer requests from the released
receiver tapes, and verifies the \(\mathrm{GL}_3(\mathbb F_2)\) products against \(b_i\)
(including membership of every factor in \(\Gamma\)). It runs the outer ordinary
decoders, requiring a valid selected opening at every active outer transfer. It
multiplies the resulting outer factors with the direct factors in order, checks the
prescribed elementary product forms \(E_{1,D}(g_{i,c})\), and requires every first
coordinate \(a_i\) of~\eqref{eq:44} to equal \(1\). This public decision uses the
complete local vector (the common defaulted vector at synchronous close). A missing
slot before that point leaves the receiver pending; a seal or failed check gives
explicit \(\bot\) under Section~\ref{sec:1.2}. Only on success does it sum the
resulting vectors \(u_i^{\rm dec}\) and apply Section~\ref{sec:11.3} followed by
Sections~\ref{sec:6} and~\ref{sec:5} using its own terminal masks, outputting its own
private result \(f_r(x)\). There are no private success signals or acknowledgments. All
received bytes, local work and raw randomness are retained. In particular, no honest party
ever evaluates~\eqref{eq:44} on a hidden peer tape.

For the dependency order: the registered circuit layout fixes~\eqref{eq:26}--\eqref{eq:27},
the padded triples and list count \(H_0'\), and hence \(B_0\). The first-prefix test
count depends only on slot names and keys. The votes and~\eqref{eq:31} fix the core
matrix words and core ordinary transfer indices. This fixes the shape of \(P\)
and~\eqref{eq:43}, then~\eqref{eq:45}, \eqref{eq:44} and the outer
\(\mathrm{UT}_D(\mathbb Z_q)\) words, and then the outer requests. Finally, both packet
relations are compiled. The Section~\ref{sec:7} prefix circuit contains no application
relation, so there is no circularity in circuit sizes or first-round choices. All
expansions pass through a constant number of polynomial-growth stages; the internal word
calculations remain algebraic even though the packet proof circuits may have arbitrary
polynomial depth.

\subsection{Correctness on faithful progress}\label{sec:12.5}

Let \(N_{\rm bit}\) denote the total number of answered ordinary payload-bit requests in
a record (counting both core and active outer transfers), and let \(N_{\rm col}\) denote
the number of first-state columns read by~\eqref{eq:30} in that record. Every honest
relation holds on supported coins. A union bound on~\eqref{eq:24} charges at most
\(N_{\rm bit}(\sqrt{3}/2)^{L_0} = N_{\rm bit}(3/4)^{8\rho}\), since core minority coins
are independent of core designations and active outer choices are fixed before fresh
outer answer coins are drawn. Whenever all ordinary decodings succeed, all inner and
outer matrix products telescope (even under the slightly biased real
\(\mathrm{GL}_3(\mathbb F_2)\) masks, since telescoping holds identically on every
supported element of \(\Gamma\)), every check coordinate \(a_i\) equals \(1\), and all
directed pads cancel.

For the marginal honest-hit calculation alone (not as an adversarial conditioning
claim), replace the \(N_{\rm col}\) committed columns by uniform columns. Conditional on
the committed bits, \eqref{eq:4} applied to the low seed bits at uniform \(D_c\) costs at
most \(\tfrac{1}{2}N_{\rm col}2^{(L-m)/2}\) in expectation; neither proofs nor openings
are required in this marginal experiment. Given the resulting public corrections,
independent honest edges and provisional vertices yield independent hit probability
\(1/B_0\) per vote. Each group is bad with probability at most \(LH_0'/B_0 \le 1/4\), so
all \(\rho\) groups are bad with probability at most \(4^{-\rho}\). The all-hit
probability per list is \(B_0^{-L}\), giving \(\rho H_0' B_0^{-L}\) across all groups.
Otherwise, every bad group has a mixed list and its check vector is uniform by~\eqref{eq:37}
on the honest reserved tapes, passing with probability \(q^{-\rho}\) per bad group.
Thus a per-record upper bound on honest correctness failure is
\[
  \epsilon_{\rm corr}\le
  N_{\rm bit}(3/4)^{8\rho}+\tfrac{1}{2}N_{\rm col}2^{(L-m)/2}+
  4^{-\rho}+\rho H_0' B_0^{-L}+\rho q^{-\rho}. \tag{48}\label{eq:48}
\]
Adaptive reuse of a uniform key uses the fixed-key error multiplied by the worst-case
count before averaging. On the complement of these events, the first passing group is a
good group and recovers the prescribed table and outputs. This establishes negligible
honest correctness error.

\section[From authenticated packets to a calculation at lock]{F\kern.04em rom authenticated packets to a calculation at lock}\label{sec:13}

Correctness under faithful delivery does not tell us how to explain a first packet
when its sender is corrupted before the first batch closes. The distinction we need
is between the time a request originates and the time its answer becomes fixed.

The hybrids G0--G8 compare complete concurrent executions. Every exceptional stop
follows Section~\ref{sec:1.2}, including obligations at outstanding unanimous closes.
Until the final use of Lemma~\ref{lem:view} in Section~\ref{sec:15.4}, the comparison
has the true private inputs and runs the quantum exterior in place. A request has
honest \emph{origin} if its issuer was honest at its first enqueue. At \emph{lock},
when a valid first batch becomes publicly complete, \(E\) denotes the identities
already exposed and \(H\) the identities still hidden. A member of \(H\) necessarily
issued honestly, but an honest issuer may already be exposed. Further disclosures
shrink the hidden set.

All operations at lock form one private transition, invisible outside and preceding
any processing of buffered second packets. For private first channels,
Section~\ref{sec:17.4} places this calculation at~\eqref{eq:53}, not at the first
local acceptance. There a physical frame can precede the virtual issue of the base
bundle it hides.

\subsection{Establishing the deterministic calculation}\label{sec:13.1}

\paragraph{G0 to G1.}
To read the computation fixed by the packets we first need extracting keys.
Starting from the uniform setup, switch \(D_c\) to genuine, \((J_i)\) to~\eqref{eq:30},
the local proof matrix \(D\) to genuine, and \((B_i)\) to~\eqref{eq:10}, in that order.
This takes four signed decisions: each switches either one matrix while its dependent
gadget family is still uniform, or a gadget family shifted by a locally known secret.
All computations remain public-key computations. Next apply Section~\ref{sec:7.4} to
both batches simultaneously (six further signed decisions). All honest proofs through
this step possess valid witnesses, and every hostile packet requiring extraction occupies
an authenticated slot with no prior honest issuance (even if the same identity issued an
honest first slot). Retain stops \textsf{S} and \textsf{E} of Section~\ref{sec:7.3} (note
that the stop label \textsf{E} is distinct from the exposed identity set \(E\)) and
extract every eligible publicly valid hostile packet.

For every honest first enqueue, record its complete committed first application string;
for every hostile first enqueue, record its extracted string. Even before any second
packet or witness appears, the comparison can therefore compute:
\begin{itemize}
\item at lock, all forced core answers \(b_i\), all active inner sequences \(w_i\), all
active outer receiver choices and tapes, and all proposed \emph{core} transfer values
and openings; and
\item all selections of core values prescribed by the original receiver choices (called
\emph{logical selections}) and all vote outcomes~\eqref{eq:29}.
\end{itemize}

While \(D_c\) is genuine, install three deterministic private stops:
\begin{enumerate}
\item On any valid hostile second enqueue, stop if its extracted committed first string
disagrees anywhere with its recorded first string (its issuer is exposed at this
comparison; the commitment opening seeds need not agree). By the short-opening binding
margin of Section~\ref{sec:3}, this stop is impossible. It fixes even raw reserved
application coins, so~\eqref{eq:43}, \eqref{eq:45} on the active addresses, and every
released active receiver tape are forced even upon corruption during round two; only the
fresh outer masks and outer answer coins remain free in that packet.
\item At lock, stop if any vote list is all-hit (impossible by Section~\ref{sec:9.2} on
the recorded states). For each \(i\in E\), also stop if any successfully opened incoming
core ordinary selection has a \emph{value} differing from its logical selection (checked
using the exposed receiver and selected opening alone, impossible by binding). A failed
opening check simply sets \(a_i=0\); no claim is made that colluding endpoints decode
successfully.
\item At public completion of a valid second batch (after item~1), stop if any
successfully opened active outer transfer has a value differing from the selected
proposal (taken from the extracted second witness for a hostile answer or from
generating data for an honest answer). Because both active tapes and choices are public
at this check, binding again makes this stop impossible.
\end{enumerate}

Item~3 does not assume majority success against a sender observing public
receiver tapes: only a \emph{passing} public opening check is required to match the
selected value. Outside these stops, any valid complete second batch with passing outer
openings evaluates the selected outer words of Section~\ref{sec:12.3}; conditional on
acceptance in~\eqref{eq:44}, exposed receivers yield their logical contributions. All
three stops remain executable public/recorded checks through all subsequent key changes,
and item~3 will need only the selected proposal of an honest outer answer.

\subsection{First commitments and ordinary errors}\label{sec:13.2}

\paragraph{G1 to G2.}
The stops now use the recorded data rather than the binding secret. We can therefore
return \((J_i)\) to uniform with \(s_c\) locally known and then return \(D_c\) to
uniform with \((J_i)\) already uniform (two signed decisions). No installed stop reads
the secret being switched. Next replace uniform \(D_c\) statistically by the
explaining matrix~\eqref{eq:5}. Replace the commitments to each honest first application
string by independent uniform columns and conditional opening seeds on the true bits via
Sections~\ref{sec:2}--\ref{sec:3} (including commitments to reserved seeds).
Independently apply the same replacement to both proposed-value commitments of every
honest outer answer at its issuance. At this step leave the reserved core answer coins
untouched; their only remaining public dependence before lock passes through the outer
requests.

For every honest request---core, vote and outer (including inactive addresses)---switch
its master columns to the delayed law~\eqref{eq:21} at its certified prefix, initially
using conditional blocks on the true choice bit. Perform this in data-dependency order:
vote masters first, then core ordinary requests that depend on them, then outer
requests, recomputing dependent private fields on the resulting tapes while keeping the
same opening across every use. At uniform \(D_l\), ordinary local lists may still mark
the chosen side. To decouple outer requests from the private table~\eqref{eq:45} before
modifying any reserved core coin, install the hidden-pair law of Section~\ref{sec:8.4}
for every outer request now: initially preselect a fair member of the pair on the true
side and orient via~\eqref{eq:25} at an honest outer answer for the true payload (proved
in the installation calculation below). The public outer requests are now independent of
the table bits~\eqref{eq:45} given the prefix.

Before exposure or lock, neither the chosen outer pair member, nor the outer master
opening, nor the bits of~\eqref{eq:45} have any other visible use. Therefore both
proposed-value commitments of each core answer from \(H\) can now be switched by the
same uniform-column and conditional-seed rule at lock (retaining originally reserved
seeds for issuers exposed before lock). Indeed, fixing a hidden issuer's proposed core
values and all first fields, the independent seed blocks reserved for committing to
those values have not been read by any public computation except through the already
replaced first commitments and outer requests; conditional opening seeds, master
openings and preselected outer pair members can all be reconstituted from their
conditional laws once the underlying raw fields are assigned, and none has been released
or used to answer an active outer request. Hence each reserved commitment seed retains
its original independent law prior to any use of~\eqref{eq:43}, and all occurrences of
its opening (including as encrypted payloads) are updated together. Exposures prior to
lock use the true table and reserved coins as drawn. Likewise, replace the honest
\(\mathrm{GL}_3(\mathbb F_2)\) mask sampler in~\eqref{eq:45} by the exact uniform law
\(U_\Gamma\) paired with its conditional raw-bit index, incurring the explicit
Section~\ref{sec:12.2} statistical charge (strictly below \(\delta\) per mask). In every
replacement, the provisional proofs require completed witnesses only on actual
disclosure.

\paragraph{Installation calculation.}
At uniform \(D_l\), let \(\epsilon_l\) be the fixed-key total variation distance of a
short image from uniform; by~\eqref{eq:4}, \(\mathbb E[\epsilon_l]\le
\tfrac{1}{2}2^{(L-m)/2}\). In the reverse comparison, replace the three extra hidden
short lists of Section~\ref{sec:8.4} by literal uniform lists at cost \(3J\epsilon_l\)
per repetition. The actual designated list is unchanged and no extra short seed appears
on any party tape. The designated position is uniform; even conditional on its location
and the complete receiver tape, the hidden pair's difference and flag retain their
Section~\ref{sec:8.4} law after the reverse replacement. For any selected payload bit
\(y\), the displacement of its minority from the designation is uniform by~\eqref{eq:25}
(even when \(y\) is chosen after observing the receiver tape), while the opposite
minority is independent uniform. Thus the actual choice can be exposed before the
payload exists. An exposed or hostile answer issuer requires no orientation rule,
unanswered addresses require only the marginal designation, and the extra seeds are
unused in the reverse comparison. This proves installation together with the joint law
under active public release. Answer random variables of a hidden issuer still unused in
the public transcript may be generated when the answer is determined; if exposed earlier,
draw its ordinary random variables then and treat it as exposed thereafter.

\paragraph{G2 to G3.}
We next enforce logical core receipt for \(H\). At this stage, designated lists of
\emph{core ordinary} requests still follow the original one-position law at uniform
\(D_l\). At lock, for every core receiver in \(H\), compare its literal decoded strings
against its selected core payloads (including seeds); any discrepancy has purely
statistical probability.

Specifically, for a single receiver in one record, run a probability monitor until lock
or that receiver's exposure, whichever occurs first. Inside this monitor, replace its
designated core ordinary lists by uniform columns at cost \(J\epsilon_l\) per
repetition. No preimage of those lists is disclosed before the monitor stops; its
committed columns and proofs are provisional, and its outer requests are already
independent of all bits of~\eqref{eq:45}. No private core ordinary designation enters a
vote, an outgoing core answer function, or \(P\) except through those request lists, and
no unmasked private word evaluation has been published (including across other records
and buffered second slots). In the replaced monitor, each fixed sender's minority vector
is determined before evaluating the monitored independent positions: for a hostile first
issuer its full answer tape is extracted (even under first-round rushing), for a
previously exposed honest issuer it is already fixed, and for a planned honest answer
minorities are drawn independently. Conditional on any such vector, \eqref{eq:22} would
decode the payload bit XOR its minority hit at a genuine designation. We monitor this
\emph{incidence event}, needing no decoding preimage for a substituted list, so
\eqref{eq:24} bounds the mismatch probability by \(\delta\) per bit plus the list
replacement costs. Adaptively reached registrations are covered by summing costs over
available registrations and identities before averaging over the uniform key \(D_l\); no
computational decision guesses a monitor.

For \(i\in H\), set the target for~\eqref{eq:44} to \(a_i=1\) and logical core
selections. At fixed actual data this alters nothing before the first discrepancy above.
Install a private \emph{replay stop} on later disclosure of any member of \(H\) if its
literal core decoding at lock would have disagreed with its selected payload strings
(executable on derived data even if that member never sent a second packet). Game G3
uses the logical targets in the selected-sequence convention of Section~\ref{sec:13.3},
which agrees identically on the complement of the monitored discrepancy; on discrepancy,
the entire difference (including any later replay stop) is charged to the statistical
probability just proved. Thus no privileged check of hidden decodings is needed after
the upcoming key switch on \(D_l\).

\subsection{One switch for all the lists}\label{sec:13.3}

\paragraph{G3 to G4.}
The extra lists must be in place before the pad key changes. While \(D_l\) is uniform
we use the reverse calculation to install the hidden lists of Section~\ref{sec:8.4}
for core ordinary requests and the rectangles of Section~\ref{sec:14.1} for votes.
Assignments, preselected members and payloads are still the true ones.
Honest core answers for \(H\) are determined at lock; previously reserved
independent minorities and provisional vertices of a still hidden issuer may be sampled
at lock because its first commitments and outer requests reveal none of them (and a
provisional vertex enters the public correction only via the already replaced commitment
columns). An exposure before lock supplies the real provisional vertex and independent
minorities and uses the actual tape thereafter. Extra lists appear on first tapes solely
as literal bytes. No core ordinary designation enters another core computation except
its own decoding; vote private choices may appear in core ordinary requests, which use
independent tapes with true choices fixed during these comparisons. Section~\ref{sec:14.1}
proves the joint vertex law; equivalently, both installations verify backwards by
removing extra vote lists and then extra core ordinary lists under actual computation.

Now switch the single shared matrix \(D_l\) from uniform to genuine in \emph{one} signed
decision. The comparison uses actual private inputs, all preselected positions, actual
answer and word formulas, and disclosed decoder checks without needing the secret row of
\(D_l\). The following single convention fixes G3 identically on both sides of the
switch: outer word factors are built from the literal decoder formula, while the
selected product uses the logical target.

At lock, form \(y_i=(1,u_i)\) from logical values for \(i\in H\) and use~\eqref{eq:44}
with the Section~\ref{sec:13.1} check for \(i\in E\). For each still honest second
issue, construct the true unmasked outer \(\mathrm{UT}_D(\mathbb Z_q)\) word, evaluate
the active assignment on the planned \(w_j\)'s, sample the first \(m-1\) selected
factors uniformly, and force the last selected factor by the target product
\(E_{1,D}(y_{i,c})\). Recover intermediate masks from the first \(m-1\) factors via
\eqref{eq:47}, and use the resulting true proposals except that the selected entry
matrix at the last occurrence (or the direct last constant) is set to the forced last
factor while the inactive alternative still uses the true masks. On monitored agreement
this coincides identically with the original joint law by~\eqref{eq:47} on both
proposals. On disclosure, execute the replay stop \emph{before} explaining those masks.
A hostile second issuer remains subject to the true second relation and the first-string
stop. Installed in G3 at the monitored statistical cost, this convention persists
throughout G4 without requiring a hidden discrepancy test, defining the experiments even
on tapes where lifting from logical to literal decoding would fail. No later
hybrid removes the replay stop by transplanting the uniform-\(D_l\) majority bound to
genuine \(D_l\).

\subsection{Delaying the ordinary answers}\label{sec:13.4}

\paragraph{G4 to G5.}
With \(D_l\) now genuine, the record permutations let us defer all ordinary answers,
core and outer together. Which tape we can complete depends on the request's origin.
In each case the comparison includes the raw tapes in the joint law:
\begin{itemize}
\item On a hostile-origin request, its choice is extracted. For an honest answer, place
the actual selected opening in the chosen channel and zero payload bits in the opposite
channel with ordinary minorities. Upon issuer disclosure, complete the opposite channel
via the Section~\ref{sec:8.2} record involutions on the first failed master at every
position (guaranteed to exist outside \textsf{S} by Section~\ref{sec:7} and free on the
opposite channel by~\eqref{eq:22a}). Conditional on payloads and minorities, this is a
permutation of fresh answer record tapes with failure charged unconditionally via
Section~\ref{sec:8.2}.
\item On an honest-origin request, place the fixed placeholder bits of
Section~\ref{sec:8.4} on the two pair members and zero placeholders on the two remaining
positions of each side (charging any literal position lacking a free local column at
creation). Upon issuer disclosure, adjust the two non-member placeholders as needed via
Section~\ref{sec:8.2} at the first free local column in each list. Each swap preserves
prior transcripts on success and restores the exact original coins. Compare joint laws
first on fixed true payloads including opening seeds. If the receiver is already
exposed, orient using its frozen member and selected bit. For a hidden core receiver, a
fair unused member maps bijectively to the required orientation for either selected bit
by~\eqref{eq:25}, so sample the orientation fairly and recover the member via
\eqref{eq:25} on exposure. A hostile or already exposed core issuer uses its fixed
answer (both openings already available), imposing no orientation constraint on a hidden
receiver's fair member.
\item For \emph{outer} requests, freeze all active choices and all active receiver tapes
at lock (whether or not actually published; they are fixed for the simulator by
Section~\ref{sec:13.5}). This is always the receiver-first case, even if a peer posts
its outer answer before the receiver releases its tape. Inactive addresses freeze only
upon actual receiver exposure; dormant addresses use separate requests independent
conditional on their prescribed bits, requiring neither two answers on one request nor
equivocation of published receiver coins.
\end{itemize}

For a core answer of \(i\in H\), these swaps act on reserved coins. Because first
commitments and outer requests are already decoupled, those record coins have no public
use before lock, and successful swaps preserve the resulting public answer \(b_i\). In
particular, sampling active~\eqref{eq:45} words conditional on \(b_i\) next ensures that
swaps need not preserve an unmasked inner formula leaf. No swaps occur for pre-lock
exposures. All swap conditions are fixed independently of the fresh pad records, and any
swap failure is charged unconditionally in the original law without conditioning on
later corruptions.

Consequently, an honest core answer to a receiver in \(E\) needs its selected value and
opening at lock. Between hidden endpoints of a core pair, the selected value and opening
are needed upon first receiver exposure, and both alternatives upon first issuer
exposure (without needing a hidden receiver's choice if the issuer is exposed first).
Every fixed opening is cached and reused. For \(i\in E\), \(a_i\) is evaluated literally
at lock on the planned answers (checking accepted values against logical selections per
Section~\ref{sec:13.1} and keeping failed checks); for \(i\in H\), the replay check uses
its reconstructed receiver coins and cached selected openings. For an honest outer
answer, only the selected proposal and opening are required at posting, and both
alternatives at disclosure; public verification still executes on literal outer bits.

\subsection{Removing the two word calculations from the private simulation}\label{sec:13.5}

The preceding permutations tell us how to explain a transfer once its selected
value is known. To finish G5 we ask which parts of each matrix product must actually
be sampled at lock. We begin on true data just after G4, applying the answer
permutations of Section~\ref{sec:13.4} to those same variables.

\begin{enumerate}
\item For each \(i\in H\) at lock, sample the active \(\mathrm{GL}_3(\mathbb F_2)\)
sequence \(w_i\) of~\eqref{eq:45} uniformly conditional on \(b_i\) (exact fiber size
\(168^{m-1}\) in the uniform-mask hybrid) and recover its intermediate masks only upon
disclosure. Conditioning is on the \emph{entire actual} public argument \(P\): given the
first public fields and exposed states, the \(\mathrm{GL}_3(\mathbb F_2)\) masks in
\(H\) are unused uniform variables (outer requests are independent of both addresses'
bits by the pair and master replacements, and \(P\) does not read those masks). The
inverse of~\eqref{eq:45} applies to any recovered private tape producing the same
\(b_i\), so it remains exact when reserved-coin permutations preserve \(b_i\) while
modifying internal formula leaves. Parties in \(E\) already have actual tables. Every
\(w_i\) is now fixed, so freeze all active outer receiver tapes on their bits; inactive
addresses and their committed coins are completed only when the full table is recovered
on disclosure. An active position fixes one single address across all its uses.
\item For every honest second issuer, use the selected outer
\(\mathrm{UT}_D(\mathbb Z_q)\) sequence of Section~\ref{sec:13.3}. After
Section~\ref{sec:13.4}, the inactive outer proposals have no use prior to disclosure;
the selected entries (including direct constants), \(P\), and active assignments suffice
for posting and for the outer value stop. Upon disclosure, \eqref{eq:47} recovers all
outer masks, and first-string derivations recover the genuine unmasked outer factors for
both branches. Off the retained replay stop, the product equals the prescribed target,
so the forced last factor and all earlier entries agree, and the original raw outer
masks are simply their strict upper bits. Complete both outer proposals, commitment
openings and answer tapes without needing any inactive input of a hidden peer. An issuer
exposed before its second send has no honest outer answer tape; any hostile second
packet it submits must satisfy the original second relation on its recorded first state,
and any newly exposed member of \(H\) is checked by the replay stop.
\item The public output decoder now depends only on the planned \(b_i, w_i\), active
outer receiver tapes, literal outer answers, honest targets and disclosed data. Any
hostile second witness agrees on its first state and evaluates~\eqref{eq:44} on the
planned assignments: if its initial \(a_i=0\), public evaluation outputs explicit \(\bot\)
(\(\mathsf{abort}\) in Section~\ref{sec:1.2}) even when outer openings pass; if all
\(a_i=1\), every passing product yields that party's logical contribution by the two value
checks and the replay check. Until all checks pass, neither public decoding nor
suppression leaks additional private fields.
\end{enumerate}

Hidden arithmetic requirements at lock are therefore reduced to the core answers \(b_i\),
logical contributions \(u_i\) for \(H\), and exposed data including logical selections.
Because~\eqref{eq:45} conditions at lock and~\eqref{eq:47} conditions at each honest
second enqueue on the then-fixed assignment, the argument holds intact if the exterior
observes only a subset of second packets, discloses some second witnesses, or suppresses
remaining second packets indefinitely. Generating all inner sequences \(w_i\) internally
at lock is a private sampling order; each release becomes visible only at its prescribed
event.

\paragraph{The joint kernel.}
This marginalization admits an exact counting representation within the uniform-mask
hybrid. Fix exposed data and first public fields (keeping hidden-pair handles in private
conditioning, but omitting unreleased master openings, unused designations and the
uniform \(\mathrm{GL}_3(\mathbb F_2)\) masks of~\eqref{eq:45} in \(H\)). Fix a core
assignment yielding \(b=(b_i)_i\) and targets \(y=(y_i)_i\). Let \(\mathcal I\) index
the inner \(\mathrm{GL}_3(\mathbb F_2)\) words of \(H\), \(\mathcal O_i\) index the
outer \(\mathrm{UT}_D(\mathbb Z_q)\) words of one honest second issuer \(i\), and \(m_v\)
denote word length. Let \(J_v(w,b)\) indicate the prescribed inner product for word
\(v\in\mathcal I\), and \(K_v(L,y)\) indicate the prescribed outer product for word
\(v\in\mathcal O_i\). Then the lock draw of hidden inner words and the subsequent draw
at each honest second enqueue have exact conditional factors
\[
  \prod_{v\in\mathcal I}\frac{J_v(w,b)}{168^{m_v-1}},
  \qquad
  \prod_{v\in\mathcal O_i}
    \frac{K_v(L,y)}{q^{\binom{D_v}{2}(m_v-1)}}. \tag{49}\label{eq:49}
\]
The first factor is followed by the active outer receiver completion kernels on the bits
of \(w\) (using frozen data for \(E\)); the second is followed by honest outer answer
kernels on the selected entries of \(L\) and those active tapes, with direct entries
copied. Each displayed factor sums to \(1\) by choosing a free prefix and forcing the
final matrix. Equations~\eqref{eq:45} and~\eqref{eq:47} yield a unique inverse mask
tuple for every supported sequence on a compatible disclosure (paired with the separate
conditional raw index for each \(\mathrm{GL}_3(\mathbb F_2)\) mask). The forced-last
rule defines the second kernel even on a discrepancy before the replay stop. Both
denominators are independent of hardwired private leaves, so replacing an unexposed core
assignment by any other inducing the same projected data leaves the visible
distribution unchanged up to the first disclosure of modified fields, where the exact
inverse and retained stops apply. This explains why a reserved-coin swap preserving
\(b_i\) need not preserve unmasked formula leaves, and why revealing both alternatives
in the clear would break privacy.

Equation~\eqref{eq:49} defines successive kernels on a common prefix without
conditioning on which second packets will eventually be sent. If a receiver is exposed
after lock but before a peer's second send, its active tape is already fixed and the
peer applies the receiver-first law; if the peer sends first, the exact same fixed tape
was already used privately. If an \emph{issuer} is exposed between lock and its own
second send, no second factor exists for it in~\eqref{eq:49} and any adversarial second
packet it sends must satisfy the original second relation on its disclosed state; if
exposed after its honest second send, the inverse of its second factor applies. These
cases exhaust all disclosure timings, including permanently unfilled slots.

\section{Delayed vote tapes and error bits}\label{sec:14}

\paragraph{G5 to G6.}
A vote differs from an ordinary transfer in one respect that matters for disclosure:
the sender has published record vectors before seeing the receiver's request. A
hostile sender may also choose its vertex after inspecting public lists. Yet we must
be able to decide which groups to simulate as bad before learning the channel of a
hidden receiver.

Only the core is at issue here. An honest core answer is the planned answer of a
member of \(H\) at lock. For parties in \(E\) the comparison uses their actual first
data to compute the forced core answers even if they withhold. The lists were
installed at uniform \(D_l\) in G3 to G4. We now change the hidden operands at lock,
leaving the final marginalization to be made jointly with Section~\ref{sec:15.1}.

\subsection[Two matchings on four vertices]{T\kern.07em wo matchings on four vertices}\label{sec:14.1}

At an honest vote request, draw ordered pairs \(u_0\ne u_1\) and \(v_0\ne v_1\)
independently uniformly without replacement from the two parts of the bipartite graph.
Set
\[
  e_b=(u_b,v_b),\qquad f_b=(u_b,v_{1-b}),\quad b=0,1.
\]
Build the two \(e\) positions in the real channel \(a\) and the two \(f\) positions in
the dummy channel \(1-a\) from short lists under \(D_l\); make all remaining lists
literal uniform columns. Initially preselect a uniform edge from the true channel's
matching as \(P\). Only the designated short seeds belong to the party tape; all other
lists (including the three auxiliary short positions) appear on its tape solely as
literal bytes.

For an honest answer, pick an edge \(f_T\) and orient its two \emph{vertices} as
\(m_0,m_1\). Ultimately set \(M_0=m_x\) for the target side's true bit \(x\), and set
the provisional vertex by inverting the public correction. Each \(e_b\) touches exactly
one endpoint of \(f_T\), whereas each \(f_b\) touches either both endpoints or neither.
Consequently, the unpadded vote values at these four positions satisfy
\[
  \begin{aligned}
    x\mathbin{\mathrm{XOR}} I(e_b,m_x)&= I(e_b,m_0),\\
    I(f_b,m_x)&=[b=T].
  \end{aligned} \tag{39}\label{eq:39}
\]
Both right-hand sides are independent of \(x\) once \(T\) and the orientation
\((m_0,m_1)\) are fixed.

When \(P\) is preselected, draw \(F\sim\mathrm{Bernoulli}(1/B_0)\):
\begin{itemize}
\item If \(P=e_b\), sample \(T\in\{0,1\}\) fairly and pick the unique orientation
satisfying \(I(P,m_x)=F\) (only this branch reads the selected bit \(x\)).
\item If \(P=f_b\), set \(T=b\) on a hit (\(F=1\)) and \(T=1-b\) on a miss (\(F=0\)),
and orient fairly (independent of \(x\)).
\end{itemize}

This proves the installation at \emph{uniform} \(D_l\) in Section~\ref{sec:13.3}: in the
reverse comparison, replace the three extra short lists by independent uniforms at cost
\(3J\epsilon_l\) per vote, using no extra private seeds. The designated edge \(P\) is
uniform; conditional on \(P\), the other two rectangle vertices are independently
uniform among the remaining vertices in their parts and have no visible use. In the real
channel, conditional on a hit, \(m_x\) is a uniform endpoint of \(P\), and conditional
on a miss it is uniform among the \(2(B_0-1)\) other vertices (as fair \(T\) selects the
part). The same holds in the dummy channel by the choice of \(T\) and fair orientation.
Hence \(M_0\) is a uniform vertex even conditional on the actual exposed request tape,
for any fixed bit \(x\) (including when \(x\) depends on prior exposed data). Because
the honest provisional vertex appeared only via uniform first commitments and
provisional proofs until exposure or answer, and the correction string is fixed publicly
before completing an honest answer, inverting its flip reproduces the original first
tape. If the sender is exposed before lock, supply its ordinary uniform provisional
vertex at exposure and treat its forced core answer as exposed thereafter. Independent
votes use independent rectangles, and the inverse correction is a coordinatewise
permutation at fixed columns (including across a list challenge). After removing the
extra lists, no hidden rectangle affects an exposed request tape beyond \(P\). This
proves joint-law equivalence prior to switching \(D_l\), without conditioning on
eventual exposure.

\subsection{A switch that preserves the first packet}\label{sec:14.2}

Work now at genuine \(D_l\) with the authorized prefix keys. For a vote pad of
Section~\ref{sec:9} at a free column, apply Section~\ref{sec:8.2} separately within each
weight group \(s=0,\ldots,k-1\). Whenever every weight group contains a qualifying
record, select the first qualifying index in each group; their \(k\) bits define a
residue \(b_*\in R\). To shift the pad by \(d'\in R\), replace \(b_*\) by
\(b_*+d'\bmod q\) and execute the primitive involution only on the changed digits (if
any group lacks a qualifying record, apply the identity and flag failure). Because
qualification and first indices are invariant, this is a bijection with inverse for
\(-d'\) that preserves \emph{every} entry of \(V\), including the portion already
published in batch one. To shift an unpadded vote bit in~\eqref{eq:28} from \(b_1\) to
\(b_2\), apply \(d'=b_1-b_2\) to one such pad; this preserves \(C_{b,p}\) identically on
success over the ring \(R\).

Because the early \(V\)-entries precede the receiver's request, the failure analysis
explicitly guards against adaptive request selection. For every candidate pad and weight
group, an honest sender's \(J\) first tapes have independent chain-pairing indicators
with mean at least \(3/4\) at fixed private key. On a master column, the step size in
the final coordinate depends on the later public root \(X_t\), which for a failed test
is an integer in \([-m\eta C_{\max}, m\eta C_{\max}]\). Union-bound over \emph{every}
integer in this polynomial interval (rather than over requests or paths): the remaining
coordinates of the step are fixed by the master key, and for each fixed integer the
chain bound holds on the enlarged box (including the zero-step rule), so fewer than
\(J/2\) records pair with probability at most \((\sqrt{3}/2)^J\) by the calculation of
\eqref{eq:24}. This is charged unconditionally at creation, before any adversarial
choice of requests, exposures, or suppressions. Given at least \(J/2\) paired records,
each fresh offset qualifies with probability at least \(1/2\) at a free column
conditional on all prior data, charging at most \(2^{-J/2}\) per used group. For each
honest-origin literal location, charge absence of a free local column at creation as in
Section~\ref{sec:8.4}; for a hostile request use the first failed master on the unchosen
channel via~\eqref{eq:22a}.

For joint tape equivalence, fix all earlier public fields and independent data selecting
the shift. Conditional on the published early \(V\)'s, the honest raw first tapes are
uniform on their \(V\)-fibers (their commitments are uniform columns, and no hidden
\(z,w\) is read by an ordinary receiver function, by~\eqref{eq:30}, or by the
provisional proof generator). Although a hostile master test or column may depend on
those early \(V\)'s, once fixed the permutation operates \emph{strictly within each
\(V\)-fiber} jointly on the first tape and its fresh completion. Pre-lock sender
exposure terminates any switch on that sender; failed switches leave tapes unchanged and
are charged unconditionally prior to later decisions. Reverse shifts produce supported
first and answer tapes, establishing joint validity even when both endpoints are
subsequently disclosed.

Accordingly, for an honest answer to an honest-origin vote request, set the four
rectangle positions to~\eqref{eq:39} and all other positions to zero placeholders with
ordinary record tapes; upon sender disclosure, shift each non-rectangle placeholder to
its true unpadded bit using the first free local column (preserving~\eqref{eq:28}). On a
hostile-origin request (whose choice is extracted), draw an ordinary uniform provisional
vertex, use true unpadded bits across all positions of the chosen channel and zero
placeholders in the unchosen channel, and complete the unchosen channel on sender
disclosure via the first failed master there. Disjoint positions use disjoint records,
and no hostile request is assumed to provide a free local column.

\subsection{Removing the preselected edge}\label{sec:14.3}

For an honest-origin vote receiver still hidden at an honest answer, its preselected
edge within its matching is a fair unused member given the rectangle and role (subject
to the private arithmetic uses deferred below). Conditional on \(F\), the rule of
Section~\ref{sec:14.1} produces a fair \(T\) and an independent fair orientation in
\emph{either} role (swapping the preselected edge flips the orientation in the real role
and flips \(T\) in the dummy role). Thus we draw \(F\sim\mathrm{Bernoulli}(1/B_0)\),
\(T\), and the orientation independently first, and recover \(P\) upon receiver
exposure using the recovered role:
\begin{itemize}
\item In the real role, choose the unique \(e_b\) satisfying \(I(e_b,m_x)=F\) (reading
only the selected bit \(x\)).
\item In the dummy role, choose \(f_T\) on a hit and \(f_{1-T}\) on a miss (independent
of the other side's bit).
\end{itemize}
If the receiver is exposed before lock, freeze a uniform member then and apply
Section~\ref{sec:14.1} at lock; if the sender is exposed first after answering, its
actual \(x\) fixes \(M_0=m_x\) without needing the receiver's choice, and later receiver
exposure uses that same data.

For a \emph{forced answer from an exposed sender} to a still hidden honest vote request,
the corrected vertex \(M_0\) is fixed from its extracted or exposed first state. Every
vertex belonging to the rectangle lies on exactly one edge of \emph{each} matching, and
every vertex outside lies on neither; hence a uniform preselected member hits with
probability \(1/2\) if \(M_0\) is in the rectangle and \(0\) otherwise, independently of
role. Sample \(F\) accordingly, and upon disclosure pick the uniform member of the
actual matching consistent with \(F\). Exposed receivers use their recorded \(P\), and
hostile-origin requests always have exposed receivers. The all-hit stop of
Section~\ref{sec:13.1} now reads purely these recorded flags \(F\).

Finally, address private uses of the preselected edge and master sums as choices in core
ordinary transfers for~\eqref{eq:33}. Section~\ref{sec:13} already removed any need for
those choices at posting or on sender exposure while the receiver remains hidden (and on
receiver exposure, choice completion precedes ordinary tape completion). Their sole
remaining hidden use is inside private core arithmetic. In Section~\ref{sec:15}, we
first replace that arithmetic at fixed true first data by its exact logical sum and
exposed local data: summing~\eqref{eq:32} and evaluating~\eqref{eq:31} eliminates every
private occurrence of a hidden receiver's preimages and edge except through the decoded
vote~\eqref{eq:29}, which depends solely on the intended bit and \(F\); incoming
selections to exposed parties from hidden multipliers are operand-independent uniform
sequences by~\eqref{eq:34}. Applying the marginalization of this subsection \emph{after}
that exact arithmetic change of variables therefore assumes no invalid conditional
independence.

\section{The distribution at lock and its later disclosures}\label{sec:15}

\subsection{Recovering only a sum}\label{sec:15.1}

\paragraph{G6 to G7.}
The vote calculation lets us defer individual choices. We next ask what survives
when we add the contributions. Initially the true operands are fixed. The quantities
below are logical values at lock, even if an exposed party later aborts (\(\bot\)) or
withholds its second packet. Both alternatives of exposed senders are available;
from hidden senders we include only the selected values needed by exposed receivers.

For each core multiplication~\eqref{eq:32} from \(l\in H\) to \(j\in E\), change
variables to its selected matrix sequence via~\eqref{eq:34}. Conditional on all
operands, these sequences are independent uniform factorizations with independent
uniform product entries across \emph{all} candidate fields (including zero-coefficient
candidates, with no mask reuse). Conversely, at fixed receiver data each sequence
determines the hidden sender's mask and intermediate matrices given its scalar; the
ordinary answer interface reads only this selected sequence (even across paired scalar
uses in~\eqref{eq:37}). Outgoing pairs of exposed issuers are already fixed, and
directed pads from \(H\) to \(E\) are uniform. Incoming logical selections, actual vote
fields and exposed local operands now determine every exposed logical contribution
\(u_i\) (\(i\in E\)), including when a failed check in~\eqref{eq:44} replaces it by zero
in public decoding (accounting tracks the logical value while withholding the computed
value and outputting explicit \(\bot\) on failure).

The sum of all logical contributions \(u_i\) equals the concatenation \(U_{\rm all}\)
of~\eqref{eq:37} across all \(\rho\) groups: \eqref{eq:33} cancels, \eqref{eq:32}
cancels its mask at each identical public coefficient, \eqref{eq:31} recovers~\eqref{eq:29}
on actual public fields, and~\eqref{eq:38} cancels both endpoints of every directed edge.
These are exact algebraic identities for all valid first-batch commitments regardless of
post-lock withholding. In a good group, summing digits in~\eqref{eq:35} recovers the
exact cubic cross terms; in a faulty group, the uncorrected sum could still depend on
hidden operands.

Conditional on all nonpad data and all directed pads incident to \(E\), the internal
directed pads within \(H\) (of size \(h'=|H|\ge 1\)) induce every \(H\)-tuple of logical
contributions summing to \(U_{\rm all}-\sum_{i\in E}u_i\) with equal multiplicity
\[
  q^{s_0(h'-1)^2}. \tag{40}\label{eq:40}
\]
Indeed, fix a pivot \(j_0\in H\) and assign all internal directed edges except
\(i\to j_0\) (\(i\in H\setminus\{j_0\}\)) freely; each remaining edge is uniquely solved
over \(R=\mathbb Z_{2^k}\) from the equation at \(i\), and the equation at \(j_0\)
follows from the sum. Because internal ordinary transfers between two hidden endpoints
impose no constraint under Section~\ref{sec:13.4}, we sample the \(H\)-tuple of logical
contributions uniformly subject to sum \(U_{\rm all}-\sum_{i\in E}u_i\). Upon later
disclosure of \(i\in H\) leaving a nonempty hidden remainder \(H'\), compute \(i\)'s
local nonpad terms, sample every newly incident internal pad except \(i\to j_0\) for one
\(j_0\in H'\), and solve \(p_{i,j_0}\) from the stored \(u_i\). The remaining completion
count is constant by~\eqref{eq:40}, matching the recursion
\(2(h'-1)-1+(h'-2)^2=(h'-1)^2\). For \(h'=1\), the lone remaining logical contribution
is fixed by subtraction without any disclosure. Because this fiber count is invariant
across all nonpad assignments sharing the same total, revealing any proper subset of
hidden contributions (or even the whole tuple) introduces zero bias on the remaining
data conditional on the total and exposed logical values.

\subsection{Eliminating hidden operands}\label{sec:15.2}

We now remove hidden operands from the remaining lock variables in exact order:

\begin{enumerate}
\item In the core, each honest~\eqref{eq:35} directed to an exposed receiver needs only
a single selected word across all digits, target sides and repetitions by
Section~\ref{sec:14} (and likewise upon a first later receiver exposure while the sender
is still hidden). That selected word is uniform by the exact translation
\[
  r_{ijb}=v_\beta-\beta\,2^b X_i. \tag{41}\label{eq:41}
\]
The negative term \(r_{ijb}Z\) uses \(r_{ijb}\) as receiver bits at \(i\); exposed
multipliers hold their own proposed pairs and never read \(i\)'s choices. Exposed
senders already have fixed masks and both words. Before invoking~\eqref{eq:41}, we first
eliminate bad-group totals so no residual operand dependence survives.
\item Conditional on actual votes, operands, exposed fields and flags, all hidden fault
vectors \(R_{a',\ell,l}\) in~\eqref{eq:37} are free prior to conditioning on the group
totals: their first commitments are uniform columns, exposed-receiver words were
replaced by~\eqref{eq:34}, local uses appear solely in the logical sum after~\eqref{eq:40},
and neither active~\eqref{eq:45} sequences nor outer answers constrain them by
Section~\ref{sec:13.5}. Hostile first packets depended only on the transformed first
transcript and exposed data, and fresh hostile second coins do not enter here.
\item In every bad group outside the all-hit stop, at least one mixed list has a
difference \(\epsilon_{a',\ell}\in\{+1,-1\}\) by~\eqref{eq:29}, a unit in \(R\).
With \(b'\) vector indices \((a',\ell)\) and \(s'=s_*+\rho\), the map from the
\(h'b'\) hidden vectors to the group vector~\eqref{eq:37} has exact fiber size
\[
  q^{s'(h'b'-1)} \tag{42}\label{eq:42}
\]
over every total in \(R^{s'}\), fixing all other operands (solve on the unit at any
hidden party). Specifying all vectors of any \(a<h'\) hidden parties leaves
\(q^{s'((h'-a)b'-1)}\) completions, so every proper subset of disclosed hidden fault
vectors is independent uniform even conditional on the total and all other data. Every
good group is independent of those vectors and equals \((D_*,0^\rho)\). Using
independent randomness per group, sample every bad-group total independently uniformly
in \(R^{s'}\) and use the common \((D_*,0^\rho)\) in every good group. Install a stop
if any sampled bad total has all \(\rho\) check entries zero, costing at most
\(G_0 q^{-\rho}\) per lock in this game (entering Section~\ref{sec:1.2}'s standardized
interface-aligned stop continuation, before any second send depends on the total).
\item The summation order is critical. Conditioning on all operands, first integrate out
internal directed pads via~\eqref{eq:40}, then integrate out hidden fault vectors
via~\eqref{eq:42}; the totals then depend solely on flags and \(D_*\) with every error
sign eliminated. Each exposed logical contribution uses only exposed operands, selected
incoming sequences, and core public fields (obtainable from exposed data and selected
words~\eqref{eq:41}). Now apply the uniform translation~\eqref{eq:41} and marginalize
preselected vote edges via Section~\ref{sec:14.3}, eliminating hidden master sums as
well. Every step is an exact identity of joint laws prior to conditional sampling on
eventual corruptions.
\end{enumerate}

Thus, conditional on exposed data, the sole surviving dependence on the hidden aggregate
is through \(D_*\). The conditional fiber counts of both matrix layers in
Section~\ref{sec:12} are constant across these fibers (the inner \(\mathrm{GL}_3(\mathbb F_2)\)
layer depends on the forced core answer only via its active product in the uniform-mask
hybrid, and the outer \(\mathrm{UT}_D(\mathbb Z_q)\) layer depends only on its target
\eqref{eq:44}), justifying separate handling of every occurrence even when underlying
operands coincide.

\subsection[Full exposure procedure]{F\kern.05em ull exposure procedure}\label{sec:15.3}

A party can be corrupted while a message is in transit. To recover the correct tape
also on stalled and partially completed records, we distinguish postings from
individual receipts and cache independent draws on first use. Section~\ref{sec:15.4}
handles shared input and output masks and aggregate contributions. When a first packet
was never issued, the disclosure consists only of actual state and logged traffic.
For a compiled frame sent before lock, the simulator completes the issuer internally
on exposure as in Section~\ref{sec:17.4} before returning the log. It never samples
that identity again at lock.

\begin{itemize}
\item \textbf{Before lock.} For an honest first enqueue, generate the prefix, uniform
input colors, uniform first commitments, delayed master columns, honest-origin hidden
pairs for all core and outer ordinary requests, vote rectangles, early \(V\)-entries
with their handles, and a provisional first proof. Upon pre-lock corruption of \(i\),
complete \(i\)'s first state immediately using its true input: draw ordinary private
fields and all reserved core answer coins (offsets, true provisional vertices,
arithmetic masks) unconstrained by any answer, retaining early record handles; pick a
uniform member of each true vote matching and complete its designated seeds and master
tapes; complete core ordinary choices on those bits with uniform members and~\eqref{eq:21};
compute~\eqref{eq:45} on \emph{both formal addresses} using ordinary
\(\mathrm{GL}_3(\mathbb F_2)\) masks and known private constants (fixing all outer
choices without knowing \(P\)); and complete outer requests, first-string seeds and the
first proof. No peer input is needed, and these tapes remain fixed even if later traffic
is suppressed. An identity with no honest first issue has no such tape, and incomplete
or invalid first batches never trigger lock.
\item \textbf{At lock.} Let \(H\) be the still hidden set. Record every forced core
answer of \(E\) from its actual data and determine its receivers' logical selections.
Using the aggregate sample of Section~\ref{sec:15.4}, draw selections from \(H\) to
\(E\) via~\eqref{eq:41}, vote fields and flags via Section~\ref{sec:14}, and selected
core matrix sequences from \(H\) to \(E\) via~\eqref{eq:34}; combine with actual pairs
from \(E\), fresh incoming pads to \(E\), and Section~\ref{sec:13.4} to generate all
core answers \(b_i\) and exposed logical values \(u_i\) (\(i\in E\)). Execute the
all-hit, exposed-decoding and bad-check stops at their designated points. Sample all
logical totals and \(H\)-contributions via Sections~\ref{sec:15.1}--\ref{sec:15.2}.
Sample all \(w_i\) and freeze all active outer receiver tapes once via
Section~\ref{sec:13.5}; buffered second slots cannot affect any forced choice. For each
honest second enqueue of \(i\in H\), use \(i\)'s stored release data and target
\((1,u_i)\), draw fresh selected outer \(\mathrm{UT}_D(\mathbb Z_q)\) sequences via
\eqref{eq:47}, apply the outer ordinary rule of Section~\ref{sec:13.4}, and attach a
provisional second proof. Hostile second packets use extraction, the retained stops,
and literal checks upon completion.
\item \textbf{After lock: core state.} On disclosure of \(i\in H\), assign its private
contributions (Section~\ref{sec:15.4}). For each outgoing~\eqref{eq:35} to a previously
exposed receiver apply~\eqref{eq:41}; otherwise draw its mask freely. Previously
exposed senders' selections are already prescribed. For each still hidden sender the
simulator caches one fresh uniform selected word. Section~\ref{sec:14} recovers
outgoing vote tapes by orientations, target bits, inverse vertex corrections and
fiber-preserving record permutations. Section~\ref{sec:14.3} and~\eqref{eq:21} give
incoming vote designations and master blocks without reading a hidden sender's
dummy-side bit. The literal lists remain as sent. This determines all receiver leaf bits, including masks
in negative products.
\item \textbf{After lock: core arithmetic and ordinary coins.} Sample \(i\)'s fault
vectors in~\eqref{eq:37} independently per~\eqref{eq:42}. For each core product
supplied to an already exposed receiver, invert~\eqref{eq:34} on the stored sequence
and that receiver's actual bits; for each still hidden receiver, draw fresh ordinary
masks and intermediate matrices, forming both proposals. For incoming words, take
actual exposed selections or cache a fresh sequence~\eqref{eq:34} from each still
hidden multiplier, applying actual public coefficients in~\eqref{eq:31}. Complete all
newly incident internal directed pads using the single pivot of~\eqref{eq:40}
respecting previously fixed pads, forcing agreement with the stored logical \(u_i\).
Complete both sides of \(i\)'s core ordinary answers (reusing cached selected openings)
and its core receiver tapes via Section~\ref{sec:13.4}. This reconstructs the entire
originally reserved first state \emph{even if \(i\)'s second slot is still empty}.
Execute the replay stop on this newly exposed member of original \(H\) against the
planned core answers. No disclosure of the last surviving honest party ever occurs.
\item \textbf{After lock: both matrix layers.} Recompute~\eqref{eq:43} on the recovered
true first state; because core permutations preserve \(b_i\), invert~\eqref{eq:45}
against the stored \(w_i\), sample the conditional raw \(\mathrm{GL}_3(\mathbb F_2)\)
mask bits via Section~\ref{sec:12.2}, derive dormant outer choices, and complete
dormant outer request tapes via~\eqref{eq:21} and fair pair members while retaining
previously frozen active outer tapes. Complete all first-string commitment openings and
the first proof. If \(i\) already issued an honest second packet, reconstruct its outer
\(\mathrm{UT}_D(\mathbb Z_q)\) masks via~\eqref{eq:47} on the stored active peer
assignments (the replay check and~\eqref{eq:40} guarantee the exact target product),
and complete both outer proposals, outer answer coins and the second proof using the
same first-string openings. If \(i\) has not yet sent its second packet, there are no
fresh honest second coins, and any subsequent hostile second packet must reference this
exact first state.
\item \textbf{History replay.} Replay \(i\)'s deterministic algorithms on the exact
posted and delivered bytes in actual order, reproducing all intermediate computations,
private calls, failed checks and buffers (planned answers and private replay checks
create no local events). Whenever a hidden receiver is exposed before its issuer, the
issuer retains that cached selected opening on later disclosure; when the issuer is
exposed first, both proposals are retained for the receiver. Exclude all simulator-only
variables (mask inversions, conditional sampling coins, flags, private keys) from the
returned history. On any exceptional failure of an explanation step, enter the silent
continuation of Section~\ref{sec:1.2}.
\end{itemize}

For the formal induction over activations, refine the classical histories of
Section~\ref{sec:1.3} by the stored projected variables. Before lock, public columns,
handles and conditional completions match the next visible kernels. At lock,
\eqref{eq:34}, \eqref{eq:39}--\eqref{eq:42}, \eqref{eq:45} and~\eqref{eq:47} produce
the exact joint law at fixed operands inside the uniform-mask hybrid, and their inverses
implement the exact conditional laws on each proper disclosure (with completion counts
invariant across newly assigned data). Hostile issues use only actual bytes, extracted
witnesses, recorded selections and the retained stops. Joint corruptions are processed
in fixed order respecting the survivor bound on every record, and fresh coins are
independent across records given the reused key. Thus entry by entry, aligned
subnormalized exterior blocks evolve identically up to the already charged comparisons,
with zero postselection on successful round completion.

\subsection{Removing the aggregate secrets}\label{sec:15.4}

\paragraph{G7 to G8.}
A conditional description given the aggregate secrets is not yet a simulator: the
ideal service supplies private outputs only at prescribed events. We eliminate the
remaining use of those secrets starting with the input colors. Before lock, each
honest input color is uniform independently of its true input; upon
disclosure, set its mask to the color XOR the input (using the dummy convention where
applicable). Give any pre-lock disclosure independent uniform contributions to all fully
shared coordinates (including~\eqref{eq:27}) and independent terminal masks, as none has
had any visible use beyond the replaced first columns, request distributions and
provisional proofs. Every valid fresh hostile first packet fixes its input from public
colors and extracted masks, which the simulator submits for that vacant corrupt slot
(never altering a locked honest input). If the first batch never completes validly, no
ideal evaluation is required for that record.

At lock, for \(p_0\) fully shared coordinates, every fixed aggregate has
\(q^{p_0(h'-1)}\) completions across the \(h'\) hidden parties, and
\(q^{p_0(h'-a-1)}\) after fixing all contributions of any \(a<h'\) of them (choose all
but one freely and subtract; exposed contributions act as fixed offsets). By
Sections~\ref{sec:15.1}--\ref{sec:15.3}, at fixed aggregate the projected lock state
requires no individual hidden share, and subsequent proper disclosures have conditional
kernels whose counts are independent of the remaining hidden shares. Hence we sample the
aggregate uniformly at lock and draw independent uniform shares upon every proper
disclosure without ever reconciling the last hidden party's shares (even after the last
honest output has been delivered).

By~\eqref{eq:14}--\eqref{eq:15}, the entries of \(T\) are independent uniform even
residues, independent of their corresponding internal mask and LWE-error bits. Keeping
true inputs in this comparison, compute the semantic evaluation, use fixed masks for
exposed terminal owners, and note that all remaining terminal and internal colors are
independent fair bits while hidden input masks are fixed by the true inputs and \(d\).
The aggregate keys follow the exact independent physical-key law of Section~\ref{sec:5}.
By~\eqref{eq:27}, sample the nonroot entries of each \(D_v\) independently uniformly and
force each root from \(T\) and \(Y\). Original aggregate randomizers, internal bits,
keys and error tapes have no further use outside this projected calculation.

Now apply Lemma~\ref{lem:view} once to \emph{all} locked records in a single signed
decision, using fresh offsets and disjoint LWE samples per call. The postprocessing
reads only \(T\), \(Y\), \(D_*\), local exposed data, boundary colors and the projected
kernels. We distinguish fixing the last logical contribution by subtraction
from producing an arithmetic preimage of \(D_*\): on the uniform side of
Lemma~\ref{lem:view}, the simulated vector \(D_*=(T,(D_v)_v)\) need \emph{not} possess
a full hidden arithmetic preimage \(X^+\) satisfying \(Q_d(X^+)=D_*\), and the simulator
never computes or needs such a preimage. Because at least one party in every roster
remains unexposed (\(t\le n-1\)), every actually exposed party receives a completely
consistent local state and first/second-packet explanation via~\eqref{eq:40}--\eqref{eq:42}
and~\eqref{eq:38}, while the sole remaining unexposed party's \emph{logical
contribution} \(u_i\) is simply fixed by subtraction,
\(u_i = U_{\rm all} - \sum_{j\ne i} u_j\), which requires no preimage of \(D_*\) and is
never opened. No first-state or second-witness comparison inspects an unexposed party's
inactive fields, and active outer choice openings reveal~\eqref{eq:45} solely on the
single public address assignment; inactive tables are never needed for a party that
stays hidden.

\subsection{The straight-line simulator}\label{sec:15.5}

We can now specify the online machine using only what the ideal service has revealed
so far. The simulator \(\mathcal S\) samples the simulated Section~\ref{sec:7} CRS
and private tree, explaining \(D_c\), genuine \(D_l\) and uniform \((J_i)\). It runs the
adversary \(\mathcal A\) once straight-line, forwards all external quantum messages
between \(\mathcal A\) and \(\mathcal Z\) without inspection, emulates the family-local
setup \(\mathcal G_{\rm loc}\), broadcast board and private checks, performs the
ideal-service input notifications and corrupt-input submissions of Section~\ref{sec:15.4},
and upon each admissible corruption obtains the eligible leakage of Section~\ref{sec:1.2}.
It executes Section~\ref{sec:15.3} with the following lock sampling rule.

At lock, all ideal inputs are present. For terminal owners already in \(E\), combine
their fixed masks with their available ideal outputs to obtain their terminal colors;
draw all remaining terminal colors and all internal colors independently fairly. Using
the known input colors and independent uniform active keys, generate active rows via
\eqref{eq:13} and all inactive rows independently uniformly as in Lemma~\ref{lem:view},
then sample \(T\) and \(D_*\) as in Section~\ref{sec:15.4} (requiring no hidden
preimage of \(D_*\)). On any later corruption of a terminal owner, recover its terminal
masks by XOR with its now available ideal output (even if delivery was suppressed).
Active rows deterministically reproduce the prescribed terminal colors on every actual
evaluation, and no honest private input is ever queried before its owner is corrupted.

The simulator executes every public check and retained stop, entering the standardized
interface-aligned stop continuation of Section~\ref{sec:1.2} on any stop (pure absorbing
silence under \(\mathcal F_{\mathrm{MPC}}^{\mathrm{sel}}\) and
\(\mathcal F_{\mathrm{MPC}}^{\mathrm{agrmt}}\), and issuing \((\mathsf{abort\text{-}all})\)
once at each outstanding unanimous close, including the current close if the stop
arises in its final checks, matching G8). Off stops, if no group passes or a public
check fails on a complete vector, it outputs explicit
\(\bot\) and issues the aligned \(\mathsf{abort}\) command of Section~\ref{sec:1.2}
(remaining \(\mathsf{pending}\) only when required packets have not yet arrived, resolving
to \(\bot\) at synchronous Round-2 close under \(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\));
whenever public checks pass, all \(a_i=1\), the recovered sum equals the stored logical
total, and outside the stops any passing group carries the sampled \(D_*\). The simulator
requests private ideal delivery for each honest recipient precisely when that party's
local evaluation succeeds, placing only locally obtained outputs (each \(f_r(x)\) or
explicit \(\bot\)) into any subsequent disclosure log (implementing the aligned abort
interface of Section~\ref{sec:1.2} without fairness). By Section~\ref{sec:1.3}, all
visible transition kernels coincide with G8, including on every retained stop branch and
on post-delivery disclosures and arbitrary measurements on entangled references; the final
change of description to the ideal execution is exact equality (including the standardized
stop continuation). The simulator requires no environment clock, no rewinding, and no
look-ahead to future corrupt second choices.

\section{Accounting and composition}\label{sec:16}

\subsection{Time, samples and statistical terms}\label{sec:16.1}

One execution can contain many records and many partial histories. The clock bounds
size the decision problem and bound the accumulated statistical error; they are not
inputs to the simulator. Fix the clocks \(p_{\mathcal A}(\lambda), p_{\mathcal Z}(\lambda)\) of
Section~\ref{sec:1.2} and let \(n\) bound the roster size. We use a worst-case
polynomial \(S \ge 2+\lambda+n+q+2m\eta C_{\max}\) upper-bounding the sum of all bit and
qubit lengths, attempted and executed operations, private arrays, conditional samplers,
potential packets, disclosures, replays and clocked exterior work (including efficient
auxiliary-state preparation when applicable), padded over all finitely many hybrids and
branches, including per-identity statistical monitors and all capped calls to analytical
samplers. In the compiled system this includes all affine key bits, copies, virtual
issues, signature openings and eligible receiver vectors, even on stalled records.
Also include
\[
  c_* = 1+M+D_s L+m+\rho(4h^2+3)+C_g,
\]
where \(C_g\) bounds the total number of garbling symbols across all records. Each
decision branch receives one single classical array of \(c_*\) LWE/uniform samples: the
two private marked collision tests use the top parts of \(\rho(4h^2+3)\) samples,
Section~\ref{sec:5} uses at most \(C_g\) samples, and each key switch uses at most one
matrix or gadget family width; unused samples are ignored. Neither the clocks, \(c_*\),
\(S\), nor any per-identity setup is given to the online simulator \(\mathcal S\).

The exponents of \(q\) in polynomial length bounds are fixed constants. Integer weights in
\eqref{eq:6}, \eqref{eq:9} and~\eqref{eq:21} have polynomial bit length, not necessarily
polynomial magnitude. Enumerated index ranges are polynomial; larger fibers are
accessed by unranking rather than enumeration. The
branching programs have polynomial width; the private tree materializes only requested
prefixes; the coefficient lists of Section~\ref{sec:6.4}, list counts \(H_0'\) and
bipartite graph of \(B_0^2\) positions have polynomial size; each vote record incurs at
most \(q^2\) candidate functions in~\eqref{eq:31}; each ordinary ring transfer has two
openings of \(k(1+m\log_2 B+L)\) bits; and the nonrecursive expansion order of
Section~\ref{sec:12.4} (including~\eqref{eq:45} and~\eqref{eq:46}) keeps all polynomial
factors bounded. In particular no candidate function evaluates a general proof or an
unbounded-depth circuit. Table~\ref{tab:params} summarizes the parameters; only the real
setup length is independent of traffic and circuits, and the protocol carries very large
asymptotic polynomial overhead.

\begin{table}[ht]
\centering\small
\caption{Summary of protocol parameters (\(d=\lambda+1\) except in the hash, where
\(d=\lambda\rho\)). Only the real setup size is independent of traffic and registered
circuits.}
\label{tab:params}
\medskip
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}P{.30\linewidth}Y@{}}
\toprule
Quantity & Definition / Value \\
\midrule
Security dimension and modulus & \(\lambda\ge 2,\ u=\lceil\log_2\lambda\rceil,\ f=2^{\lceil\log_2(1+u)\rceil},\ \rho=f^2,\ q=2^{128+6u}f^{20},\ k=\log_2 q\) \\
\addlinespace
LWE samples & \(c_*\) columns, one uniform secret in \(R^\lambda\), independent unmodified \(\chi_{\lambda^2}\) \\
\addlinespace
Proof and hash dimensions & \(L=dk,\ m=256L,\ M=257L,\ D_s=\lambda k,\ h=\lambda\rho k\) \\
\addlinespace
Integer scales & \(N=2^8 2^u f^3,\ \eta=\lambda f,\ B=2^{16}N^2,\ F=2^{32}NBf,\ H=4fF,\ W=2^{16}N^3,\ C_{\max}=4N^2\) \\
\addlinespace
Pad widths and repetitions & \(W_0=2^{11}N 2^u f,\ W_A=2W_0,\ W_X=C_{\max}W_A,\ J=32\rho,\ L_0=16\rho\) \\
\addlinespace
Triples and votes & \(H_0'=2k^2 n(n-1)\cdot(\text{padded triples per group}),\ B_0=2^{\lceil\log_2(4L\max(1,H_0'))\rceil},\ G_0=\rho\) \\
\addlinespace
Checked output vector & \(s_0=\rho(s_*+\rho)\), plus one validity residue \(a_i\) per party \\
\addlinespace
Inner \(\mathrm{GL}_3(\mathbb F_2)\) layer & \(9\) bits per matrix, \(\le 2\) formal addresses, \(\rho+8\) raw bits per intermediate mask \\
\addlinespace
Outer \(\mathrm{UT}_D(\mathbb Z_q)\) binary leaf & \(\le 2\binom{D}{2}\) outer ring requests, \(\binom{D}{2}\) answered, \(k\binom{D}{2}\) raw bits per mask \\
\addlinespace
Uniform CRS and rounds & \(4h^3+4h^2+3h+Lm+3D_s L^2+3LM\) bits; exact \(2\) rounds (\(\mathsf{P2P{+}P2P}\) Thm.~\ref{thm:sr2p2p}, \(\mathsf{P2P{+}BC}\) Thm.~\ref{thm:sr2p2pbc}, \(\mathsf{BC{+}BC}\) Cor.~\ref{cor:sr1}) \\
\bottomrule
\end{tabularx}
\end{table}

We now bound the total statistical error across all non-computational transitions in
units of \(\delta=2^{-\rho}\), accounting explicitly for the gap between exact
analytical samplers and capped strict-polynomial-time implementations (Section~\ref{sec:2},
including sampling without replacement in Section~\ref{sec:14.1} by drawing below
\(B_0-1\) and skipping the first draw; honest parties draw only fixed-width fair bits).

\begin{itemize}
\item Each clipped genuine column, each column switch by~\eqref{eq:4} at \(m\) or \(8h\)
bits, bad flatness key, pointwise flatness error, wide tail, tilted inverse cap, or
capped integer draw in Sections~\ref{sec:2}--\ref{sec:4} costs at most \(1\) unit per
counted item (averaged over original reused keys). Each collection of~\eqref{eq:20}
or~\eqref{eq:22a} costs at most \(2S\) for parity and support plus capped integer draws.
For~\eqref{eq:17} (including the private tree, \(\mathrm{Merkle}_{H_0}\), and
\(\mathrm{Lamport}\text{-}H_0\) in Section~\ref{sec:sr}), charge \(S 2^{-7h}/\delta \le S\)
for exact guesses (with \(S\) padding all tree and \(2hn S_{\rm rec}\) Lamport key
openings), \(2c_*\) for tails, and \(2\) units for false marks. The
\(G_0\to G_{0.5}\) transition of Section~\ref{sec:sr} has exact total variation distance
\(0\) (Lemma~SR-1).
\item For a Section~\ref{sec:4} collection, table replacements cost at most \(S\) on
good keys; a proof with \(v_c\) copies and \(a_c\) mask coordinates costs at most
\(v_c(4+2a_c)\) in~\eqref{eq:12} (including two exceptional shift tails per copy change),
summing to at most \(4S+2S^2\); allowing \(16S\) for conditioning, bad keys, clipping,
tapes and caps gives at most \(32S^2\) per collection.
\item In Section~\ref{sec:13}, allow \(S\) honest majority tails, \(S^2\) designated-list
switches, \(S^2\) hostile majority tails, \(9S\) extra-list switches across the three
installations (outer, core ordinary, and vote rectangles), and \(4S\) ordinary free-list
and record failures. In Section~\ref{sec:14.2}, charge \(S(2m\eta C_{\max}+2)\le 2S^2\)
for chain counts (as \((\sqrt{3}/2)^J\le\delta\)), plus \(S\) each for offset tails and
literal lists. Bad-group false passes cost \(q^{-\rho}\le\delta\), at most \(S\) times.
Any replay stop retained across a computational switch is part of the experiment and is
never re-charged via an assumption on the new key.
\item Replacing honest \(\mathrm{GL}_3(\mathbb F_2)\) masks (Section~\ref{sec:12.2},
where e.g.\ \(\operatorname{TV}=13/1344<2^{-4}\) at \(\rho=4\)) by exact uniform masks
with conditional raw-bit indices costs at most \(S\) units, and subsequent capped
integer draws cost at most \(S\) units per collection. Outer literal majority errors
incur no computational tail charge because rejected openings output explicit \(\bot\) and accepted wrong
values trigger the retained binding stop. The core monitor is charged once at G3
(including the forced-last convention), explanation-permutation failures are charged
before exterior selection, and each exact-kernel comparison couples to capped integer
draws at its endpoints so every decision driver uses capped samplers throughout.
\item Assigning a generous envelope of \(2^{16}S^4\) units per comparison group (covering
every preceding sum even \(64\) times), all non-computational steps---initial key
switches, private root, prefix columns, prefix/evaluation keys, two marks, local proof
keys and transcripts, encrypted witnesses, ordinary receipt, commitment key switches,
openings and masters, three extra-list installations, ordinary and early records, group
checks, inner/outer word layers, and capped final simulation---fit within fewer than
\(64\) groups. All remaining translations and combinatorial/algebraic fiber counts---%
\eqref{eq:26}--\eqref{eq:27}, \eqref{eq:34}, \eqref{eq:39}--\eqref{eq:42},
\eqref{eq:45} within the uniform-\(\mathrm{GL}_3(\mathbb F_2)\) hybrid, \eqref{eq:46},
\eqref{eq:47} in \(\mathrm{UT}_D(\mathbb Z_q)\), and~\eqref{eq:49}---are exact.
\end{itemize}

Hence the total statistical difference across all hybrids is bounded by
\[
  64\cdot 2^{16} S^4 \delta = 2^{22} S^4 \delta \le 2^{32} S^6 2^{-\rho},
\]
which is negligible for every polynomial \(S\) since \(\rho\ge (1+\log_2\lambda)^2\).
The single modulus \(q\) serves both LWE and ring arithmetic, while the inner group
\(\mathrm{GL}_3(\mathbb F_2)\) is purely Boolean and uses no hardness assumption. The
residual bounds a signed difference and may be numerically vacuous at small \(\lambda\).

\subsection{One decision driver}\label{sec:16.2}

\begin{table}[ht]
\centering\small
\caption{Exact accounting of the \(14\) signed Plain decision-LWE branches plus \(2\)
constant-zero padding branches yielding the single-execution loss factor \(K=16\).}
\label{tab:decisions}
\medskip
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}P{.34\linewidth}Y r@{}}
\toprule
Transition & Available data and next obligation & Count \\
\midrule
Genuine \(D_c,(J_i),D,(B_i)\) & Switch each matrix before its dependent family; use actual issue witnesses. & 4 \\
Prefix and evaluation keys \(E,A\) & Delay use of the unknown row of \(E\); generate the shift data for \(A\) locally. & 2 \\
Continue or stop at \textsf{S+} & Mark the first family event; keep nonhash keys local to the driver. & 2 \\
Reverse \((B_i),D\) & Retain extraction stops using prefix secrets, then explain the proof tape. & 2 \\
Reverse \((J_i),D_c\) & Check cached first strings and values, not the switched binding secret. & 2 \\
Shared pad key \(D_l\) & Switch all lists before the free-column permutations need its row. & 1 \\
Evaluation (Lemma~\ref{lem:view}) & Use disjoint unused-symbol samples and explain only the disclosed subset. & 1 \\
\midrule
Active signed branches & & 14 \\
Constant-zero padding & Execute once and return zero. & 2 \\
Total uniform branches (\(K\)) & & 16 \\
\bottomrule
\end{tabularx}
\end{table}

The rows of the table are alternatives for a single execution, not successive calls
to the same adversary. In execution order the uncomplemented LWE-minus-uniform tests
on the \(14\) active branches carry signs
\[
  (-,-,-,-;\ -,-;\ +,-;\ +,+;\ +,+;\ -;\ +).
\]
Write \(s_j\) for sign \(j\) and \(g_{\rm raw}(j)\) for the gap of the test before
complementation (including the mark where required). The implemented branch \(D_j\)
has gap \(g(D_j)=s_j g_{\rm raw}(j)\); the sum below does not apply the sign again.
When LWE appears on the earlier side of a transition, the branch outputs the
experiment's bit \(b\); when uniform appears on the earlier side, it outputs \(1-b\).
For the two marked branches of Section~\ref{sec:7.4}, the continuing branch outputs
\(b_{\rm cont}\cdot{\rm mark}\) and the stopping branch outputs
\(1 - b_{\rm stop}\cdot{\rm mark}\), where the private collision mark~\eqref{eq:17}
never alters exterior operations; because off-event expectations cancel identically,
their signed difference isolates the exact continuation gap.

Before interacting with the exterior, the single uniform decision driver \(D\) draws
four fresh fair bits to choose uniformly among the \(16\) branches (the two padding
branches execute the original interaction once and output \(0\)). All intermediate
hybrid probabilities, off-event masses and complement constants cancel algebraically
before taking absolute values, so linearity yields
\[
  16g(D) = \sum_{j=1}^{14} g(D_j),
  \qquad
  p_{\rm real}-p_{\rm ideal} = 16g(D) + \varepsilon_{\rm stat},
  \qquad
  |\varepsilon_{\rm stat}| \le 2^{32} S^6 2^{-\rho}.
\]
This proves~\eqref{eq:1} of the Base Theorem, and hence
\(|p_{\rm real}-p_{\rm ideal}| \le 16\,\operatorname{Adv}_{\rm LWE}(D) + 2^{32}S^6 2^{-\rho}\).
The driver runs the entire concurrent system once with one copy of the auxiliary state,
requiring no sign advice and no guessing of a party, gate, or session.

\subsection{Composition}\label{sec:16.3}

Let \(\pi^{\mathcal F}\) be any clocked QPT outer protocol invoking polynomially many
concurrent records of our classical circuit functionality family \(\mathcal F\) through
the measured classical ports of Section~\ref{sec:1} (with the protocol-local setup
\(\mathcal G_{\rm loc}\) accessible only to the family roles and family adversary as
specified in Section~\ref{sec:1.1}), and let \(\pi^{\Pi}\) denote the composed protocol
obtained by replacing \(\mathcal F\) with our two-round protocol family \(\Pi\) of
Section~\ref{sec:12}. Given any clocked QPT environment \(\mathcal Z\) and clocked QPT
adversary \(\mathcal A\) attacking \(\pi^{\Pi}\), absorb the honest code of \(\pi\), all
other independent concurrent protocols, exterior quantum channels, activation scheduling
and the final measurement of \(\mathcal Z\) into a single clocked QPT extended
environment \(\mathcal Z'\), routing all adversary ports of the family to \(\mathcal A\)
and relaying session tags and corruptions at the Section~\ref{sec:1.1} boundaries. Every
caller exposure including subroutine state receives the complete assembled log with its
private history, while callers' independent computations stay strictly on the exterior
side of the measured-port cut.

By induction on activations, the interaction of \((\mathcal Z', \mathcal A)\) with the
real family \(\Pi\) reproduces the exact joint distribution of \(\mathcal Z\)'s output
in the composed real execution \(\pi^{\Pi}\), while the interaction of
\((\mathcal Z', \mathcal S)\) with the ideal family \(\mathcal F\) reproduces the exact
output distribution in the composed ideal execution \(\pi^{\mathcal F}\) using the same
straight-line family simulator \(\mathcal S\) (independent of \(\pi\), \(\mathcal Z\),
and their clocks). Applying the Base Theorem (and identically Theorems~\ref{thm:sr2p2p}
and~\ref{thm:sr2p2pbc} or Corollary~\ref{cor:sr1} in Section~\ref{sec:sr}) and the
bipartite density-operator analysis of Section~\ref{sec:1.3} directly to
\((\mathcal Z', \mathcal A)\) yields a single uniform QPT decision driver \(D\)
satisfying~\eqref{eq:1} for the entire composed system, with no serial hybrid over gates,
records, parties or calls.

This establishes computational quantum-UC composition for the jointly simulated
protocol-local family under measured classical ports. In keeping with
Section~\ref{sec:1.5}, this statement applies specifically to classical circuit
functionalities with quantum exterior machines and family-local setup
\(\mathcal G_{\rm loc}\); it does not assert composability with an independently
accessible global CRS~\cite{cdpw}, coherent quantum oracle access to honest parties,
broadcast realization from point-to-point channels, fairness, or guaranteed delivery
against withholding.

\section{Super-rushing compiler, main theorems, and impossibility boundaries}\label{sec:sr}

The proof for \(\Pi_{\mathrm{base}}\) in Sections~\ref{sec:2}--\ref{sec:16} needs one
assignment before an honest second bundle becomes readable. A first board gives us
that assignment even if we drop the clock barrier. Private first messages do not:
a corrupt sender may still be choosing what to send to a slower peer. We therefore
separate the time a frame is sent from the time its bundle can be read.

This separation serves both \(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P}\) and
\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\). For \(\mathsf{SR}\text{-}1\) we use
the board directly. All three proofs retain the single-execution multiplier
\(K=16\). The lower bounds concern different changes: requiring unanimous or
identifiable abort over point-to-point links (Theorem~\ref{thm:imp-p2p}) and letting
all peers advance jointly on an incomplete first batch (Theorem~\ref{thm:imp-skip}).

\subsection{Five obstacles to removing the first board}\label{sec:17.1}

Removing the Round-1 board breaks two invariants of the base proof. A tempting short-key
repair misses a third requirement. The last two items are timing and authentication
obligations, not general impossibility results. Suite~5 of \texttt{verify.py} illustrates
the first three algebraic issues; Suites~7, 8 and~10 supply scheduling and tag examples.

\begin{enumerate}
\item \textbf{Dual-address and split-argument leakage on~\eqref{eq:45} and~\eqref{eq:30}.}
If Round~1 uses point-to-point channels without a transcript-binding shield, a corrupt
\(P_c\) may send \(M_{c\to 1}^{(1)} \ne M_{c\to 2}^{(1)}\), peeking at \(M_1^{(2)}\)
before choosing \(M_{c\to 2}^{(1)}\). Divergent Round-1 packets \emph{can induce} distinct
public arguments \(P^{(1)} \ne P^{(2)}\) and distinct Section~\ref{sec:9.2} vote
corrections \(h_\ell(P^{(1)}) \ne h_\ell(P^{(2)})\) (distinguished from the
Section~\ref{sec:7.2} prefix-test roots \(X_t\); note that Section~\ref{sec:12.1} omits
proof suffixes from \(P\), and a single correction bit need not flip on every divergent
packet). This breaks the single-address invariant of~\eqref{eq:45} and~\eqref{eq:49} and
violates the single-selection hypothesis in Section~\ref{sec:12.2}: for distinct
alternatives at position \(h\),
\[
  W_h(0)^{-1} W_h(1) = B_h^{-1} T_h(0)^{-1} T_h(1) B_h,
\]
which is conjugate to \(T_h(0)^{-1}T_h(1)\) by \(B_h\) in the noncommutative group
\(\mathrm{GL}_3(\mathbb F_2)\). As an illustration of how losing the single-address
restriction breaks single-evaluation masking (rather than a claim of incremental leakage
from the second address alone), in a two-factor selector \(W_1 = E_{13}(x)B_1\),
\(W_2(d) = B_1^{-1}E_{13}(d)\), the active product at address \(0\) already yields
\(W_1 W_2(0)=E_{13}(x)\), and obtaining both \(W_2(0), W_2(1)\) yields both \(E_{13}(x)\)
and \(E_{13}(x\oplus 1)\) simultaneously.
\item \textbf{T\kern.07em ranscript-independent directed-pad cancellation in~\eqref{eq:38}.}
Because the directed pads \(p_{12}, p_{21}\) of \(\Pi_{\mathrm{base}}\) do not depend on
the Round-1 transcript, \(u_1(T_1) + u_2(T_2)\) still cancels \(p_{12}\) and \(p_{21}\)
even when \(T_1 \ne T_2\). In the two-party projection this exposes
\(A_1(T_1) + A_2(T_2)\); with more parties, terms incident to other peers need not cancel.
\item \textbf{Non-equivocable short PRF pads under erasure-free adaptive corruption.}
On one edge and two fixed distinct transcripts, a deterministic function of a
\(k\)-bit seed has at most \(2^k\) evaluation pairs. For \(k<2\ell_2\) it cannot
explain all \(2^{2\ell_2}\) independently deferred pairs upon endpoint exposure.
This rules out that exact completion strategy, not computational simulation in general.
\item \textbf{Premature Round-2 delivery and staggered lock timing.}
Under private Round~1, honest \(P_1\) may emit
\(M_1^{(2),\mathrm{SR}}\) while \(P_2\) still has \(T_2 = \bot\), and the adversary may
deliver \(M_1^{(2),\mathrm{SR}}\) to \(P_2\) and adaptively corrupt \(P_2\) before \(P_2\)
completes Round~1. The exposure itself can force agreement of the survivors. Our
simulator must test~\eqref{eq:53} before returning incident keys as well as before
releasing the last sender's shares. On a first board the enqueue lock already suffices.
\item \textbf{Same-slot substitution after exposure.}
A proof slot named only by \((\dots,2,i)\) would allow a different body to reuse an
honestly certified prefix after disclosure. In the explaining hybrid all its tests
\(P_t\) pass, so the fresh-slot extraction argument of Section~\ref{sec:7.3} would
not cover the change. This is a gap in that argument, not a claim that an immutable
honest send can be replaced. Address the slot by the transcript and body together.
\end{enumerate}

\subsection{The super-rushing compiler \texorpdfstring{\(C_{\mathrm{SR}}\)}{CSR}}\label{sec:17.2}

Hiding the bundle is only half the task. After disclosure we must still distinguish
a new statement from a new proof of the same body on the same transcript. Affine
projection and conditional completion of hidden keys in Section~\ref{sec:17.3} are
information-theoretic. The five-domain Merkle and Lamport construction provides
computational authentication, accounted for by \textsf{S+} in Section~\ref{sec:17.4}.

Let \(H_0\) be the upgraded five-domain matrix of Section~\ref{sec:7.1} (\(\lambda\rho\)
rows and \(4h^2+3\) columns over \(\mathbb Z_q\), output width \(h\) bits), with strictly
disjoint three-bit tags \(\mathtt{000}\) (\(H_c\)), \(\mathtt{001}\) (\(H_s\)),
\(\mathtt{010}\) (\(H_{\mathrm{leaf}}\)), \(\mathtt{011}\) (\(H_{\mathrm{node}}\)),
and \(\mathtt{100}\) (\(H_s^{\mathrm{sig}}\)).

\paragraph{Content-and-transcript-addressed Merkle digest (\(\mathrm{Merkle}_{H_0}\)).}
For each registered layout, every party \(i\in[n]\) has fixed canonical Round-1 body width
\(|M_i^{(1),\mathrm{base}}|\) and Round-2 body width \(\ell_{\mathrm{body},i}\)
(accommodating heterogeneous private input and output widths per Section~\ref{sec:1.1}).
Set
\[
  N_{\mathrm{body}} := \sum_{i=1}^n \bigl(|M_i^{(1),\mathrm{base}}| + 2h^2\bigr),
  \qquad
  \ell_2 := \max_{i\in[n]}\bigl(\ell_{\mathrm{body},i} + |\pi_i^{(2)}| + 8h^2\bigr),
\]
and pad each Round-2 bundle \(M_i^{(2),\mathrm{bundle}} = \mathrm{pad}_{\ell_2}(M_i^{(2),\mathrm{body}}, \pi_i^{(2)}, \sigma_i)\)
canonically to the common width \(\ell_2\) with trailing zeros inside fixed layout framing.
Bind the \emph{full preceding Round-1 transcript \(T\)} directly into the Round-2 digest:
encode \((\mathrm{layout\_desc}, \mathrm{sid}, i, T, B)\) via injective prefix-free
framing, zero-pad to a multiple of \(4h^2\) bits into leaves \(L_1,\dots,L_{m_L}\), and
pad with zero leaves to the next power of two \(2^{d_L}\). Compute leaf digests
\(H_{\mathrm{leaf}}(L_r)\) (tag \(\mathtt{010}\)) and internal node digests
\(H_{\mathrm{node}}(\mathrm{left}\mathbin{\|}\mathrm{right})\) (tag \(\mathtt{011}\))
in a complete binary tree to produce
\[
  d_i^{(2)} = \mathrm{Merkle}_{H_0}\bigl(\mathrm{layout\_desc}\mathbin{\|}\mathrm{sid}\mathbin{\|}i\mathbin{\|}T\mathbin{\|}B\bigr) \in \{0,1\}^h.
\]
Given any two distinct framed tuples
\((\mathrm{layout\_desc}, \mathrm{sid}, i, T, B) \ne (\mathrm{layout\_desc}', \mathrm{sid}', i', T', B')\)
yielding the same digest, a top-down walk of depth \(d_L\) extracts an explicit nonzero
\(z\in\{-1,0,1\}^{4h^2+3}\) with \(H_0 z = 0\). Disjoint three-bit tags ensure differently
tagged inputs cannot coincide, and equal hash outputs across domains likewise yield an
explicit nonzero \(z\). Because \(T\) is fixed before \(B\) is computed and \(B\) does not
read Round~2's Section~\ref{sec:7} prefix \(C^{(2)}\) (Section~\ref{sec:12.4}), computing
\(d_i^{(2)}\) before generating \(C^{(2)}\) is strictly acyclic.

\paragraph{One-time signature (\(\mathrm{Lamport}\text{-}H_0\)).}
In Round~1, each party \(P_i\) samples \(2h\) independent uniform \(8h\)-bit strings
\(\mathrm{sk}_i = (x_{i,t,b})_{t\in[h],\,b\in\{0,1\}}\) and sets
\(\mathrm{vk}_i = (H_s^{\mathrm{sig}}(x_{i,t,b}))_{t\in[h],\,b\in\{0,1\}} \in \{0,1\}^{2h^2}\)
(tag \(\mathtt{100}\)). To sign \(d\in\{0,1\}^h\), party \(P_i\) emits
\(\sigma_i = (x_{i,t,d_t})_{t=1}^h \in \{0,1\}^{8h^2}\). Verification checks
\(H_s^{\mathrm{sig}}(\sigma_{i,t}) = \mathrm{vk}_{i,t,d_t}\) for all \(t\in[h]\). No extra
setup or hardness assumption beyond \(H_0\) is introduced; \(\mathrm{sk}_i\) is retained
erasure-free on \(P_i\)'s tape.

\paragraph{Pairwise degree-1 affine transcript-bound pads.}
Here \(M_i^{(1),\mathrm{base}}\) denotes the Round-1 packet of \(\Pi_{\mathrm{base}}\)
for slot \((\mathsf{master}, \mathsf{rec}, \mathsf{roster}, 1, i)\) (identical across
peers \(j\ne i\), unchanged from Section~\ref{sec:12.4} with no \(d_i^{(1)}\), avoiding
any circularity with Round~1's Section~\ref{sec:7.2} prefix). A complete Round-1 body
transcript \(T = (M_1^{(1),\mathrm{base}}, \mathrm{vk}_1, \dots, M_n^{(1),\mathrm{base}}, \mathrm{vk}_n)\)
has exact bit length \(N_{\mathrm{body}}\), and each Round-2 proof \(\pi_i^{(2)}\) is
issued under the content-and-transcript-addressed slot name
\(a = (\mathsf{master}, \mathsf{rec}, \mathsf{roster}, 2, i, d_i^{(2)})\). For each
ordered pair \((i,j)\in[n]^2\) with \(i\ne j\), a pairwise degree-1 affine
transcript-bound pad uses a uniform key \((a_{ij}, \mathbf b_{ij}) \in (\{0,1\}^{\ell_2})^{1 + N_{\mathrm{body}}}\)
defining, for any \(T\in\{0,1\}^{N_{\mathrm{body}}}\),
\begin{equation*}\label{eq:50}
  p_{ij}(T) \;:=\; a_{ij} \;\oplus\; \bigoplus_{\alpha=1}^{N_{\mathrm{body}}} T_\alpha \cdot \mathbf b_{ij,\alpha} \;\in\; \{0,1\}^{\ell_2}. \tag{50}
\end{equation*}
Both \(N_{\mathrm{body}}\) and \(\ell_2\) are strictly independent of
\((a_{ij},\mathbf b_{ij})\) (zero self-reference) and polynomial in \(\lambda, n, |C|\).

\paragraph{Compiled protocol \(C_{\mathrm{SR}}(\Pi_{\mathrm{base}})\) (Theorems~\ref{thm:sr2p2p} and~\ref{thm:sr2p2pbc}; Corollary~\ref{cor:sr1} runs \(\Pi_{\mathrm{base}}\) directly without \(C_{\mathrm{SR}}\)).}
\begin{itemize}
\item \textbf{Round~1 (private authenticated point-to-point \(\mathcal F_{\mathrm{SMT}}\), atomic and irrevocable).}
On first valid input \(x_i\), party \(P_i\) runs \(\Pi_{\mathrm{base}}\) Round~1 to
obtain \(M_i^{(1),\mathrm{base}}\), samples \((\mathrm{sk}_i, \mathrm{vk}_i)\) and
\(n-1\) fresh pad keys \((a_{ij}, \mathbf b_{ij})_{j\ne i}\), retains all raw coins
erasure-free, and atomically sends over \(\mathcal F_{\mathrm{SMT}}\) to every peer
\(j\ne i\):
\begin{equation*}\label{eq:51}
  M_{i\to j}^{(1),\mathrm{SR}} \;=\; \bigl(M_i^{(1),\mathrm{base}},\; \mathrm{vk}_i,\; (a_{ij}, \mathbf b_{ij})\bigr). \tag{51}
\end{equation*}
Once sent, honest \(P_i\)'s Round-1 body \((M_i^{(1),\mathrm{base}}, \mathrm{vk}_i)\) is
irrevocable in every destination channel even across subsequent adaptive corruption (the
adversary may deliver or drop an in-transit message, never replace it). The adversary
learns \((a_{ij},\mathbf b_{ij})\) from \(\mathcal F_{\mathrm{SMT}}\) if and only if
\(P_i\) or \(P_j\) is corrupted; \((M_i^{(1),\mathrm{base}}, \mathrm{vk}_i)\) is identical
across all \(j\ne i\). The simulator knows this common body internally; this does not
add any transport leakage before disclosure or publication in a second frame.
\item \textbf{Buffering, local Round-1 rejection, and irrevocable \(\bot_{\mathrm{seal}}\) sealing.}
Any Round-2 packet arriving before \(P_i\) has received and validated all \(n-1\) Round-1
packets is logged and buffered unread. Only while the Round-1 phase is open, if a
received Round-1 packet is \emph{either}
syntactically malformed, duplicate, or wrong-length \emph{or} syntactically canonical yet
cryptographically invalid (failing Section~\ref{sec:7} Round-1 proof verification, key or
range checks, or \(\mathrm{vk}_j\) format checks), party \(P_i\) atomically:
(a)~in \(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\) (Theorem~\ref{thm:sr2p2pbc}),
writes the irrevocable abort sentinel \(\bot_{\mathrm{seal}}\) into its empty Round-2
broadcast slot \((\mathsf{master}, \mathsf{rec}, \mathsf{roster}, 2, i)\) (so even
subsequent adaptive corruption before Round-2 close cannot overwrite \(\bot_{\mathrm{seal}}\));
(b)~closes local progress permanently and never emits a non-\(\bot\) Round-2 message; and
(c)~outputs explicit \(\bot\) immediately (corresponding to \((\mathsf{early\text{-}abort}, i)\)
in \(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\) or \((\mathsf{abort}, i)\) under
selective abort or agreement). Later copies are logged only. Silence alone does not
seal a slot: corruption can still let a blocked sender fill an empty slot.
\item \textbf{Round~2 (immediately on accepting all \(n-1\) Round-1 packets; no global clock wait).}
Set \(T_i[i] = (M_i^{(1),\mathrm{base}}, \mathrm{vk}_i)\) and
\(T_i[j] = (M_{j\to i}^{(1),\mathrm{base}}, \mathrm{vk}_{j\to i})\) for \(j\ne i\). Using
\(T_i\) (all Round-1 Section~\ref{sec:7} proofs already verified), party \(P_i\) runs
\(\Pi_{\mathrm{base}}\) Round~2 to produce \(M_i^{(2),\mathrm{body}}\); computes
\(d_i^{(2)} = \mathrm{Merkle}_{H_0}(\mathrm{layout\_desc}\mathbin{\|}\mathrm{sid}\mathbin{\|}i\mathbin{\|}T_i\mathbin{\|}M_i^{(2),\mathrm{body}})\);
generates the Section~\ref{sec:7} proof \(\pi_i^{(2)}\) on slot
\((\dots, 2, i, d_i^{(2)})\) with public statement \(Y\) binding \(T_i\), slot name,
\(d_i^{(2)}\), and \(M_i^{(2),\mathrm{body}}\); signs
\(\sigma_i = \mathrm{Sign}_{\mathrm{sk}_i}(d_i^{(2)})\); sets
\(M_i^{(2),\mathrm{bundle}} = \mathrm{pad}_{\ell_2}(M_i^{(2),\mathrm{body}}, \pi_i^{(2)}, \sigma_i)\);
computes
\begin{equation*}\label{eq:52}
  C_i \;:=\; M_i^{(2),\mathrm{bundle}} \;\oplus\; \bigoplus_{j\ne i} p_{ij}(T_i),
  \qquad
  y_{ji} \;:=\; p_{ji}(T_i)\quad (j\ne i), \tag{52}
\end{equation*}
and sends \(M_i^{(2),\mathrm{SR}} := (T_i, C_i, (y_{ji})_{j\ne i})\) over authenticated
point-to-point \(\mathcal F_{\mathrm{AUTH}}\) (Theorem~\ref{thm:sr2p2p},
\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P}\)) or authenticated broadcast with synchronous
Round-2 close (default \(\bot_{\mathrm{seal}}\) for missing slots and irrevocable
\(\bot_{\mathrm{seal}}\) on early rejection; Theorem~\ref{thm:sr2p2pbc},
\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\)).
\item \textbf{Local output.}
With synchronous broadcast close, wait for that tick: default every empty slot to
\(\bot_{\mathrm{seal}}\) and retain all early seals. Without close, both P2P and
broadcast receivers wait for a complete local Round-2 vector after local Round-1
acceptance. A deprived receiver may wait forever. Each as yet unnotified \(P_r\) checks:
\begin{enumerate}
\item \emph{Completeness and transcript agreement:} no Round-2 slot is \(\bot_{\mathrm{seal}}\),
and \(T_1 = T_2 = \dots = T_n =: T^*\) byte-for-byte (including every \(\mathrm{vk}_j\)).
\item \emph{Public unmasking (identical predicate across all receivers):} for each
\(i\in[n]\), compute \(\widetilde M_i^{(2),\mathrm{bundle}} := C_i \oplus \bigoplus_{j\ne i} y_{ij}^{(j)}\),
taking \(y_{ij}^{(j)}\) directly from \(P_j\)'s Round-2 message (with no private check
comparing \(y_{ij}^{(j)}\) against \(p_{ij}(T^*)\) or \(\widetilde M_r\) against \(M_r\),
so that in \(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\) every honest receiver
evaluates the exact same byte string). Parse \(\widetilde M_i^{(2),\mathrm{bundle}}\)
canonically (verifying zero padding bits) as \((B_i, \pi_i^{(2)}, \sigma_i)\), recompute
\(d_i^{(2)} = \mathrm{Merkle}_{H_0}(\mathrm{layout\_desc}\mathbin{\|}\mathrm{sid}\mathbin{\|}i\mathbin{\|}T^*\mathbin{\|}B_i)\),
verify \(\mathrm{Lamport}\text{-}H_0\) signature \(\sigma_i\) on \(d_i^{(2)}\) under
\(\mathrm{vk}_i\) in \(T^*[i]\), and verify \(\pi_i^{(2)}\) on slot
\((\dots, 2, i, d_i^{(2)})\) against statement \(Y\) binding \(T^*\) and \(B_i\). Outside
\textsf{S+}, \(\mathrm{Lamport}\text{-}H_0\) prevents any corrupt party from altering an
uncorrupted party's \((T^*, B_i)\) via a tampered \(y_{ic}'\); altering only
\(\pi_i^{(2)}\) or \(\sigma_i\) preserves \((T^*, B_i)\) identically and yields the exact
same accept/abort decision across all honest receivers under Round-2 broadcast.
\item \emph{Evaluation:} run the deterministic public decoder of Section~\ref{sec:12.4} on
\((T^*, B_1,\dots,B_n)\) with \(P_r\)'s own terminal masks. On any failure in steps~1--3,
output explicit \(\bot\); otherwise output \(P_r\)'s own private coordinate \(f_r(x)\).
\end{enumerate}
\end{itemize}

\paragraph{Unanimous-abort verification for \(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\).}
Because honest early rejection atomically seals slot \((2,i)\) to irrevocable
\(\bot_{\mathrm{seal}}\), honest early rejection implies slot \((2,i)=\bot_{\mathrm{seal}}\)
at Round-2 close even if \(P_i\) is adaptively corrupted before close. At synchronous
Round-2 broadcast close, every still-honest party simultaneously receives the identical
broadcast vector \((M_1^{(2),\mathrm{SR}},\dots,M_n^{(2),\mathrm{SR}})\in(\{0,1\}^*\cup\{\bot_{\mathrm{seal}}\})^n\).
If \(P_1\) rejected while honest, the seal persists. If instead \(P_1\) is still
blocked and still honest at close, its empty slot defaults to the same seal.
Either case forces \(\bot\) for every unnotified honest receiver at close, without
repeating any early notification. If all
\(n\) slots are non-\(\bot_{\mathrm{seal}}\), steps~1--3 are purely public predicates on
that identical vector, so all honest parties either simultaneously accept (each outputting
its own \(f_r(x)\)) or simultaneously output explicit \(\bot\). Under indefinite Round-2
suppression without a close tick, completed honest verdicts still agree
(\(\mathcal F_{\mathrm{MPC}}^{\mathrm{agrmt}}\)) while deprived parties remain
\(\mathsf{pending}\).

\subsection{Lemma SR-1: Exact pad-system rank, two-wise independence, and conditional fiber consistency}\label{sec:17.3}

When one hidden party has yet to send, a pad evaluation may still be missing. Two
hidden parties that sent on different transcripts can also leave an evaluation
undetermined. The following predicate describes when neither source of freedom
remains. Fix any point in an execution with currently uncorrupted set \(H\subseteq[n]\)
(\(|H|\ge 1\)), subset \(H_{\mathrm{r2}}\subseteq H\) that have emitted
\(M_i^{(2),\mathrm{SR}}\), transcripts \(T_i\in\{0,1\}^{N_{\mathrm{body}}}\) for
\(i\in H_{\mathrm{r2}}\), and \(T_i=\bot\) for \(i\in H\setminus H_{\mathrm{r2}}\).
Define the monotone predicate
\begin{equation*}\label{eq:53}
  \mathsf{COMMITTED} \;\iff\; \exists T^* \in \{0,1\}^{N_{\mathrm{body}}}\ \forall i \in H:\; T_i = T^*. \tag{53}
\end{equation*}

\begin{lemmasr}[Hidden-key \(\mathcal F_{\mathrm{SMT}}\) Round-1 deferral]
Assume the affine keys \(\{(a_{ij},\mathbf b_{ij})\}_{(i,j)\in\mathcal P}\) remain
confidential under \(\mathcal F_{\mathrm{SMT}}\) while both endpoints lie in \(H\). Suppose
\(\neg\mathsf{COMMITTED}\) holds. Let \(\mathcal P = \{(i,j)\in H\times H : i\ne j\}\),
and for each \((i,j)\in\mathcal P\) let \(V_{ij} = \{T_i, T_j\}\setminus\{\bot\}\) (so
\(|V_{ij}|\le 2\)). Let \(Y\) consist of all published standalone fields
\(y_{ij} = p_{ij}(T_j)\) (\(j\in H_{\mathrm{r2}}, i\in H\setminus\{j\}\)) and all masked
bundles \(C_i = m_i \oplus \bigoplus_{j\in H\setminus\{i\}} p_{ij}(T_i)\)
(\(i\in H_{\mathrm{r2}}\)), for arbitrary fixed
\(m_i := M_i^{(2),\mathrm{bundle}}(T_i) \oplus \bigoplus_{c\notin H} p_{ic}(T_i) \in \{0,1\}^{\ell_2}\).
Then:
\begin{enumerate}
\item \textbf{(Fixed-transcript full-rank surjectivity and uniform pushforward)} For any
\emph{fixed} non-committed transcript configuration \((H, H_{\mathrm{r2}}, (T_i)_{i\in H})\),
marginalizing over the unobserved uniform keys \(((a_{ij},\mathbf b_{ij}))_{(i,j)\in\mathcal P}\),
the affine map to \(Y\) has linear-part rank \(|H_{\mathrm{r2}}|\cdot|H|\) blocks
(\(|H_{\mathrm{r2}}|\cdot|H|\cdot\ell_2\) bits) and is surjective. Hence, for that fixed
configuration, the pushforward distribution of \(Y\) is exactly uniform over
\((\{0,1\}^{\ell_2})^{|H_{\mathrm{r2}}|\cdot|H|}\), independent of
\((m_i)_{i\in H_{\mathrm{r2}}}\). (Under an adaptive scheduler, earlier published fields
can steer which configuration is reached; item~(1) is therefore a fixed-map pushforward,
and item~(3) asserts equality of the \emph{next-step conditional transition kernels} given
the entire prior view and surviving conditional affine fiber, not unconditional uniformity
post-conditioned on an adaptively chosen configuration.)
\item \textbf{(Exact two-point evaluation surjectivity and uniform fibers)} For every
\((i,j)\in\mathcal P\) and any subset \(V_{ij}\) of size at most \(2\), the evaluation
map \((a_{ij},\mathbf b_{ij}) \mapsto (p_{ij}(T))_{T\in V_{ij}}\) is surjective with
constant fiber size \(2^{\ell_2(N_{\mathrm{body}}+1-|V_{ij}|)}\).
\item \textbf{(Sequential consistency under arbitrary \(\mathsf{r1}\), \(\mathsf{prem\_r2}\),
and \(\mathsf{corrupt}\) steps)} Maintaining the exact published values \(Y\) while
deferring all unrevealed evaluations
\(\mathcal E_{\mathrm{free}} = \{(i,j,T) : i\in H_{\mathrm{r2}},\, j\in H\setminus\{i\},\, T = T_i \ne T_j\}\)
yields identically distributed joint views (total variation distance \(0\)) between the
real game \(G_0\) and the deferred game \(G_{0.5}\) under every adaptive schedule over
\(\mathcal F_{\mathrm{SMT}}\) (distinguishing the simulator's internal acquisition of a
newly corrupted party's private state from its external return of the completed party
history to \(\mathcal A\), which occurs only after solving all incident conditional
fibers):
\begin{itemize}
\item \emph{Non-locking corruption of \(i_0\) (leaving \(\neg\mathsf{COMMITTED}\) on
\(H'=H\setminus\{i_0\}\)):} internally obtain \(i_0\)'s state and compute
\(M_{i_0}^{(2),\mathrm{bundle}}(T_{i_0})\) (if \(i_0\in H_{\mathrm{r2}}\)); sample the
newly exposed evaluations \(\{p_{j i_0}(T_j)\}_{j\in H'_{\mathrm{r2}}}\) and
\(\{p_{i_0\ell}(T_{i_0})\}_{\ell\in H'}\) (when \(i_0\in H_{\mathrm{r2}}\)) uniformly on
the surviving conditional affine fiber given \(Y\) and \(m_{i_0}\) (where \(C_{i_0}\)
imposes a linear constraint on \(i_0\)'s outgoing row, while every \(j\in H'_{\mathrm{r2}}\)
retains a witness \(j'^*(j)\in H'\setminus\{j\}\) with \(T_{j'^*(j)}\ne T_j\) keeping
\(C_j\)'s fiber surjective); impose the outgoing constraint only for an issuer.
Sample each existing incident key \((a,\mathbf b)\) uniformly on its
fiber of size \(2^{\ell_2(N_{\mathrm{body}}+1-|V|)}\); then return \(i_0\)'s completed
history to \(\mathcal A\).
\item \emph{Trigger~A (corrupting \(i_0\) flips
\(\neg\mathsf{COMMITTED}\to\mathsf{COMMITTED}(T^*)\)):} internally obtain \(i_0\)'s state
and compute \(M_{i_0}^{(2),\mathrm{bundle}}(T_{i_0})\) (if \(i_0\in H_{\mathrm{r2}}\));
lock \(\Pi_{\mathrm{base}}\) on \(T^*\) with \(H'=H\setminus\{i_0\}\); sample the
unpublished evaluations \(\{p_{jk}(T^*)\}\) uniformly on the surviving conditional affine
fiber of each \(C_j\) (\(j\in H'_{\mathrm{r2}}\), always nonempty since
\(T_{i_0}\ne T^*\) implies \(p_{j i_0}(T^*)\) is free); only if \(i_0\) sent, sample
its unpublished outgoing evaluations on the uniform conditional fiber of \(C_{i_0}\)
(nonempty since \(|H'|\ge 1\) and \(T_{i_0}\ne T^*\)); sample each existing incident key
\((a,\mathbf b)\) uniformly on its fiber of size \(2^{\ell_2(N_{\mathrm{body}}+1-|V|)}\);
and only then return \(i_0\)'s completed history to \(\mathcal A\). (Disclosed incident
keys follow the exact surviving conditional fiber law of \(G_0\).)
\item \emph{Trigger~B (party \(i\) receiving \(T_i=T^*\) flips
\(\neg\mathsf{COMMITTED}\to\mathsf{COMMITTED}(T^*)\)):} \emph{before} emitting \(y_{ji}\)
in \(M_i^{(2),\mathrm{SR}}\), lock \(\Pi_{\mathrm{base}}\) on \(T^*\) with \(H\), solve
each earlier issuer \(j\)'s constraint \(C_j\) for the unpublished \(p_{ji}(T^*)\)
(unique, since every \(k\in H\setminus\{i\}\) already held \(T_k=T^*\)), and then emit
\(M_i^{(2),\mathrm{SR}}\) carrying those exact \(y_{ji}=p_{ji}(T^*)\) and \(C_i\).
For a singleton survivor with no prior issue, there are no earlier rows to solve.
\end{itemize}
\end{enumerate}
\end{lemmasr}

\begin{proof}
(1)~The standalone shares account for one set of pivots. A different transcript or
an absent sender will supply a fresh pivot for each masked bundle. Order the blocks
of \(Y\) with all \(y_{ij}\) first, followed by all \(C_i\)
(\(i\in H_{\mathrm{r2}}\)). For each \((i,j)\in\mathcal P\) with \(j\in H_{\mathrm{r2}}\),
assign the evaluation variable \((i,j,T_j)\) as pivot for \(y_{ij}\); these are pairwise
distinct. For each \(i\in H_{\mathrm{r2}}\), since \(\neg\mathsf{COMMITTED}\) holds,
there exists a witness \(j^*(i)\in H\setminus\{i\}\) with \(T_{j^*(i)}\ne T_i\) (either
\(T_{j^*(i)}=\bot\) or \(T_{j^*(i)}\in\{0,1\}^{N_{\mathrm{body}}}\setminus\{T_i\}\)).
Hence \((i,j^*(i),T_i) \ne (i,j^*(i),T_{j^*(i)})\), so it appears in no \(y_{kl}\), and it
appears in no \(C_{i'}\) for \(i'\ne i\) (distinct first index). The
\(|H_{\mathrm{r2}}|\cdot|H|\) pivots thus form a lower-triangular block matrix with
identity diagonal over \(\mathbb F_2^{\ell_2}\).

(2)~If \(|V_{ij}|=0\), the fiber is full (\(2^{\ell_2(N_{\mathrm{body}}+1)}\)). If
\(V_{ij}=\{T\}\), fix \(\mathbf b_{ij}\) freely and solve
\(a_{ij}=v\oplus\bigoplus_\alpha T_\alpha\mathbf b_{ij,\alpha}\) uniquely. If
\(V_{ij}=\{T,T'\}\) with \(T\ne T'\), choose the least coordinate \(\alpha^*\) with
\(T_{\alpha^*}\ne T'_{\alpha^*}\) (so \(T_{\alpha^*}\oplus T'_{\alpha^*}=1\)), fix all
\(\mathbf b_{ij,\alpha}\) (\(\alpha\ne\alpha^*\)) freely, solve
\(\mathbf b_{ij,\alpha^*} = v\oplus v'\oplus\bigoplus_{\alpha\ne\alpha^*}(T_\alpha\oplus T'_\alpha)\mathbf b_{ij,\alpha}\)
uniquely, and then solve \(a_{ij}\) from the first equation uniquely.

(3)~Induct on measured schedule events. Condition on the history so far and on
the non-key data producing it. At a nonlocking send the old rows restrict the
enlarged full-rank map of~(1). Every assignment to the new free blocks has the
same number of completions, even if earlier ciphertexts determined the next point.
Copies, repeated points and exposed edges supply no fresh draws.

On a nonlocking removal, each surviving ciphertext has its own pivot: replace any
lost witness \(j^*(j)=i_0\) by \(j'^*(j)\in H'\setminus\{j\}\). If \(i_0\) sent,
impose its ciphertext constraint on its outgoing evaluations. Part~(2) now gives
the exact conditional key law of \(G_0\) under channel confidentiality.

On Trigger~A,
\(\neg\mathsf{COMMITTED}\) on \(H\) and \(\mathsf{COMMITTED}(T^*)\) on
\(H'=H\setminus\{i_0\}\) force \(T_{i_0}\ne T^*\), so every \(C_j\)
(\(j\in H'_{\mathrm{r2}}\)) retains at least the free variable \(p_{j i_0}(T^*)\), and
\(C_{i_0}\), when present, retains all \(|H'|\ge 1\) free variables
\(\{p_{i_0\ell}(T_{i_0})\}_{\ell\in H'}\); every incident edge satisfies \(|V|\le 2\) with
distinct transcripts whenever \(|V|=2\). On Trigger~B, every \(j\in H_{\mathrm{r2}}\)
previously had \(j^*(j)=i\) (as all other \(k\in H\setminus\{i\}\) already held
\(T_k=T^*\)), so \(p_{ji}(T^*)\) was unassigned and uniquely solves \(C_j\) prior to
emitting \(y_{ji}\). Premature Round-2 deliveries copy already-emitted bytes of \(Y\) into
unread buffers and preserve exact equality. Once \(\mathsf{COMMITTED}(T^*)\) holds, it is
monotone (corruptions only shrink \(H\) and accepted \(T_i\) never change), and all
remaining sends and disclosures follow the exact law of \(\Pi_{\mathrm{base}}\) on the
single transcript \(T^*\) with one-point pad fibers.
\end{proof}

\paragraph{Why the keys must be hidden.}
Fix visible keys, transcripts and plaintexts. Replacing \(r\) determined blocks by
independent uniform \(\ell_2\)-bit strings compares a point mass to a uniform law on
\(2^{r\ell_2}\) points, at total variation distance \(1-2^{-r\ell_2}\). This is zero
for \(r=0\); Suite~7 tests only \(r=1\). No such replacement is made for visible keys.

Across polynomially many concurrent sessions sharing \(\mathcal G_{\rm loc}\), each
session \(\mathrm{sid}\) has independent \((a_{ij},\mathbf b_{ij},\mathrm{sk}_i)\) and
tracks its own monotone \(\mathsf{COMMITTED}_{\mathrm{sid}}\) flag; corrupting an
identity updates \(H\gets H\setminus\{i_0\}\) across all sessions simultaneously and
applies Trigger~A or post-lock disclosure independently per session.

\subsection{Integrated hybrid chain, proofs of Theorems~\ref{thm:sr2p2p} and~\ref{thm:sr2p2pbc}, and Corollary~\ref{cor:sr1}}\label{sec:17.4}

\begin{proof}[Proof of Theorems~\ref{thm:sr2p2p} and~\ref{thm:sr2p2pbc}]
We need one direction of the lock criterion. If a receiver passes the transcript
test, it has a frame from every currently honest sender, itself included.
Authentication fixes each such sender's \(T_i\), so a pass implies~\eqref{eq:53}.
The converse need not hold: a hostile frame can still fail a check. Before lock,
missing data, seals, malformed frames and mismatches require no evaluation on
competing assignments. The order of events matters most when a corruption itself
makes the surviving transcripts agree.

\begin{enumerate}
\item \emph{Record actual events.} The simulator records first issues, visible second
frames and individual receipts separately. It indexes hostile first proposals by their
actual transcripts, not by the first proposal seen. An unissued first slot leaves no
send history or spent coins. Certification follows honest issue, not an identity label.
\item \emph{Complete a departing issuer.} Before returning a pre-lock disclosure,
complete the first state as in Section~\ref{sec:15.3}. If a deferred frame was sent,
run its issuer's second calculation on its actual \(T_i\) and cache both outer
proposals, the signature and proof history. Its input and private bits are available
internally before the return. The public fields and the current hybrid's proof
procedure suffice; no hidden peer tape is used. Even if \(T_i\) later equals \(T^*\),
this party belongs to \(E\) at lock and is not sampled again in \(H\). If it never
sent, keep the actual phase and buffers; there is no second calculation to explain.
\item \emph{Fix one assignment.} At A (removal) or B (last send), retain locked
inputs, fill only vacant corrupt inputs extracted from \(T^*\), and compute the
projections of Sections~\ref{sec:13}--\ref{sec:15} once. Enter the survivors' hidden
bundles as virtual honest enqueues, including the triggering sender in B, before
returning incident keys in A or emitting triggering shares in B. Do not resend a
frame. Equations~\eqref{eq:43}--\eqref{eq:47} read no peer's second reply; Lemma~SR-1
gives the conditional law of the already visible fields. Later exposures use this
same cache. A stalled record can first lock on exposure or never lock at all.
\item \emph{Check eligible vectors.} Process buffered and later complete vectors
against that assignment. In P2P repeat the checks and stops for each receiver's
vector. Stop~1 fixes the selected core, not fresh outer coins; Stop~3 compares
passing openings to the particular sender proposal. Different hostile bytes may
cause different rejections but not different successful logical totals off stops.
For broadcast there is one shared vector. Agreement is on the verdict type, not
on the values of private coordinates.
\end{enumerate}

This order lets us compare the whole family in one experiment. The first change
concerns when the hidden keys are sampled, not which statements are authenticated.
Only after that exact change do we switch the keys of the base proof. In particular,
a new hostile proposal does not start a new reduction. The comparisons are
\(G_0 \to G_{0.5} \to G_1 \to \dots \to G_8\):
\begin{enumerate}
\item \textbf{\(G_0\) (real \(C_{\mathrm{SR}}(\Pi_{\mathrm{base}})\)):} Uniform
\(\mathcal G_{\rm loc}\) (with five-domain \(H_0\) of width \(4h^2+3\)), real parties
running \(C_{\mathrm{SR}}(\Pi_{\mathrm{base}})\) over \(\mathcal F_{\mathrm{SMT}}\)
Round~1 and \(\mathcal F_{\mathrm{AUTH}}\) Round~2 (Theorem~\ref{thm:sr2p2p}) or
synchronous-close broadcast Round~2 (Theorem~\ref{thm:sr2p2pbc}).
\item \textbf{\(G_0 \to G_{0.5}\) (deferred \(\neg\mathsf{COMMITTED}\) masking):} Exact
total variation distance \(0\) by Lemma~SR-1 under \(\mathcal F_{\mathrm{SMT}}\)
confidentiality. In any session never reaching \(\mathsf{COMMITTED}\), each newly emitted
\(C_i, y_{ji}\) while both endpoints lie in \(H\) follows the exact next-step conditional
transition kernel of Lemma~SR-1(3) given the prior view (uniform on fresh unobserved
blocks in a fixed non-committed configuration, whereas fields determined by already-exposed
or corrupt-endpoint keys follow their exact surviving conditional affine fibers); on
corruption, complete only the state actually used. For a deferred issuer run the
genuine Round-2 prover on \(T_i\) with real \(\mathcal G_{\rm loc}\) and condition the
incident keys on the observed fields.
\item \textbf{\(G_{0.5} \to G_1\) (ten signed LWE decisions: four initial key switches
plus six Section~\ref{sec:7.4} decisions):} Identical to Sections~\ref{sec:13.1}
and~\ref{sec:7.4}, applied uniformly to \emph{both} the single \(\mathsf{COMMITTED}(T^*)\)
lock transcript per session \emph{and} any pre-lock-corrupted issuer's actual
\(M_i^{(2),\mathrm{bundle}}(T_i)\) (for which the comparison holds the true witness
\((x_i, r_i, r_i^{(2)}, T_i)\) at issuance, certifying slot \((\dots, 2, i, d_i^{(2)})\)
in the private tree and applying delayed~\eqref{eq:20} plus Section~\ref{sec:4}
explanation). Stop \textsf{S+} of Section~\ref{sec:7.4} covers (a)~hostile
Section~\ref{sec:7} packets in unissued slots, (b)~any \(\mathrm{Merkle}_{H_0}\) collision
via the top-down walk, and (c)~any \(\mathrm{Lamport}\text{-}H_0\) forgery under an
uncorrupted \(P_i\)'s \(\mathrm{vk}_i\) (blocking tampering of \(y_{ic}'\) by any corrupt
\(P_c\) against any honest receiver \(P_r\), and blocking forged \(B'\ne B\) on an
uncorrupted \(P_i\)'s slot).

\emph{Statement freshness after disclosure.} First look up the actual record and
issuer of the accepted packet. With no prior honest issue there is no certified
prefix to reuse: apply the unissued-slot checks and extraction of Section~\ref{sec:7.4}
directly. Otherwise compare with that issue, not one from a different session. Its
digest \(d_i^{(2)}\) binds the framed tuple
\((\mathrm{layout\_desc}, \mathrm{sid}, i, T_i, B_i)\) but excludes the proof prefix
\(C^{(2)}\). For the candidate \((T', B', \pi', \sigma')\) there are three cases:
\begin{itemize}
\item \emph{Case~(i):}
\((\mathrm{layout\_desc}', \mathrm{sid}', i', T', B') = (\mathrm{layout\_desc}, \mathrm{sid}, i, T_i, B_i)\).
We do \emph{not} assert equality of the full Section~\ref{sec:7} public statement \(Y'=Y\)
or of the proof prefix \(C'^{(2)} = C^{(2)}\) (which is excluded from \(d_i^{(2)}\) and
may differ if \(\pi'^{(2)}\) is re-proved on the same body). Rather, Stops~1 and~3 require
only the \emph{history-relative semantic invariant}: identical
\((\mathrm{layout\_desc}, \mathrm{sid}, i, T_i, B_i)\) implies byte-identical digest
\(d'=d_i^{(2)}\), byte-identical slot name \((\dots, 2, i, d_i^{(2)})\), byte-identical
transcript \(T'=T_i=T^*\) (else rejected by step~1 of Section~\ref{sec:17.2}), and
byte-identical Round-2 body \(B'=B_i\). By Section~\ref{sec:12.4}, \(B_i\) itself fixes
party \(P_i\)'s own arithmetic encoding and release fields (\(b_i, w_i\), \(P_i\)'s
released active outer receiver tapes, direct factors, and active outer answers), while the
resulting selected outer factors and check residue \(g_i = (a_i, a_i u_i^{\mathrm{dec}})\)
are evaluated on those bytes together with the \emph{corresponding peer releases}
\((T^*, B_1,\dots,B_n)\) (and logical \(u_i\) is defined by the fixed execution history's
recorded lock assignment and logical selections per Sections~\ref{sec:15.1}--\ref{sec:15.4},
without requiring a full underlying secret preimage of a uniformly sampled \(D_*\) at
explaining-key hybrids). Hence, \emph{relative to the fixed execution history, its
recorded lock assignment, and the same assigned peer releases}, identical honestly issued
body bytes \(B'=B_i\) preserve \(P_i\)'s arithmetic encoding, release tapes, and
selected-word evaluation identically. Moreover, \emph{no witness extraction from
\(\pi'^{(2)}\) is needed in Case~(i)}: prior to commitment replacement, \(P_i\)'s honest
issuance already carries the genuine witness for \((T_i, B_i)\); after commitment
replacement (Sections~\ref{sec:13.2}--\ref{sec:13.5} and~\ref{sec:15.4}), Stop~3 compares
directly against the cached honest selected proposals of
Sections~\ref{sec:13.4}--\ref{sec:13.5} rather than presupposing that every simulated
issuance possesses a complete real witness.
\item \emph{Case~(ii):}
\((\mathrm{layout\_desc}', \mathrm{sid}', i', T', B') \ne (\mathrm{layout\_desc}, \mathrm{sid}, i, T_i, B_i)\)
and \(d'=d_i^{(2)}\). This triggers \textsf{S+} case~(b) of Section~\ref{sec:7.4}
verbatim, extracting an explicit \(\mathrm{Merkle}_{H_0}\) collision on distinct framed
tuples (including when \(B'=B_i\) and \(T'\ne T_i\)).
\item \emph{Case~(iii):}
\((\mathrm{layout\_desc}', \mathrm{sid}', i', T', B') \ne (\mathrm{layout\_desc}, \mathrm{sid}, i, T_i, B_i)\)
and \(d'\ne d_i^{(2)}\). Either \textsf{S+} case~(c) fires if \(P_i\) is still
uncorrupted, or---after corruption---\((\dots, 2, i', d')\) is a fresh, previously
unissued slot extracted by Section~\ref{sec:7.4} and checked against \(T'\).
\end{itemize}
Thus reusing an old body \(B_i\) under a distinct preceding transcript \(T'\ne T_i\) can
never bypass extraction via Case~(i). Furthermore, honest Round-1 bodies
\(M_i^{(1),\mathrm{base}}\) are irrevocable on \(\mathcal F_{\mathrm{SMT}}\) across
corruption, and the Section~\ref{sec:7.3} statement \(Y\) binds \(T^*\), slot name
\((\dots, 2, i, d_i^{(2)})\), and \(B_i\). Stops~1 and~3 of Section~\ref{sec:13.1}
therefore apply to every accepted hostile Round-2 packet (including distinct valid
\(B_{c\to r}^{(2)}\) sent to distinct honest receivers in
\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P}\)). Off stops, a passing vector gives the
fixed selected core and the checked values \(g_c=(a_c,a_c u_c)\), hence the same
logical total and \(D_*\), without requiring equality of outer tapes. All three \textsf{S+}
sources reduce to the single \(H_0\) collision check~\eqref{eq:17} (exact same marked
decisions~7 and~8 of \(K=16\)) plus the family-wide exact-guess bound
\((S_{\mathrm{tree}} + 2hn S_{\mathrm{rec}})2^{-7h} \le S 2^{-7h}\).
\item \textbf{\(G_1 \to G_8\) (four remaining signed LWE decisions):} The order of
events above lets us apply Sections~\ref{sec:13.2}--\ref{sec:15.5} even when the first
corruption precedes agreement. A party
\(P_2\) exposed before lock may already have sent on \(T_2\), whether or not it later
matches \(T^*\). Its calculation reads the public CRS matrices \(D_c, J_i, D_l\) (which
are public entries of \(P(T_2)\) and the Sections~\ref{sec:7}--\ref{sec:9} formulas), but
uses solely the internally completed \((x_2, r_2, r_2^{(2)})\), public \(T_2\), and the
fixed Section~\ref{sec:7} simulator (private tree, genuine \(E, A\), explaining
Section~\ref{sec:4} key); it never requires the secret row or trapdoor of any matrix being
switched in \(G_1\to G_8\), nor any undisclosed party's private tape. Generating
\(M_2^{(2)}(T_2)\) is therefore valid public postprocessing / conditional sampling inside
every transition \(G_1\to G_8\).
\item \textbf{Straight-line simulator and aligned ideal-service calls:}
For any honest \(P_r\) that actively rejects a syntactically malformed or cryptographically
invalid Round-1 packet and outputs explicit \(\bot\) locally: in
\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P}\) (Theorem~\ref{thm:sr2p2p}), issue
\((\mathsf{abort}, r)\) to \(\mathcal F_{\mathrm{MPC}}^{\mathrm{sel}}\); in
\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\) (Theorem~\ref{thm:sr2p2pbc}), atomically
seal slot \((2,r)\gets\bot_{\mathrm{seal}}\) irrevocably and issue
\((\mathsf{early\text{-}abort}, r)\) to \(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\)
(permanently locking \(\mathsf{ABORTED}=\mathsf{true}\), matching the irrevocable
\(\bot_{\mathrm{seal}}\) even if \(P_r\) is subsequently corrupted before close). For a
\(\mathsf{COMMITTED}(T^*)\) session, submit only vacant corrupt inputs from \(T^*\) to the
ideal service at \(\mathsf{COMMITTED}(T^*)\), before any honest
\(M_i^{(2),\mathrm{bundle}}(T^*)\) is unmasked; for any session remaining
\(\neg\mathsf{COMMITTED}\), never submit corrupt inputs for output evaluation.
\begin{itemize}
\item \emph{Theorem~\ref{thm:sr2p2p} (\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P}\),
\(\mathcal F_{\mathrm{MPC}}^{\mathrm{sel}}\)):} independently for each honest \(P_r\),
issue \((\mathsf{deliver}, r)\) iff \(P_r\)'s local check accepts (delivering \(f_r(x)\)),
issue \((\mathsf{abort}, r)\) iff \(P_r\) receives all \(n\) Round-2 packets (or invalid
Round~1) and rejects (delivering explicit \(\bot\)), and issue nothing otherwise (\(P_r\)
stays \(\mathsf{pending}\)).
\item \emph{Theorem~\ref{thm:sr2p2pbc} (\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\),
\(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\) under synchronous Round-2 broadcast close):}
final checks precede the close decision and terminal release atomically. A retained
stop, including one detected by those checks, requires \((\mathsf{abort\text{-}all})\)
at this and each other outstanding unanimous close under Section~\ref{sec:1.2}.
Otherwise, at the
synchronous Round-2 broadcast close tick, if \(\mathsf{ABORTED}=\mathsf{true}\), or any
Round-2 slot is \(\bot_{\mathrm{seal}}\), or any check in steps~1--3 of
Section~\ref{sec:17.2} fails on the identical Round-2 broadcast vector, issue
\((\mathsf{abort\text{-}all})\); otherwise (all \(n\) slots present, identical \(T^*\),
all public predicates pass; outside \textsf{S+}, \(\mathrm{Lamport}\text{-}H_0\) guarantees
every honest \(P_i\)'s unmasked \((T^*, B_i)\) equals its emitted \((T^*, B_i)\)), issue
\((\mathsf{deliver\text{-}all})\). Under indefinite Round-2 suppression without a close
tick, issuing \((\mathsf{deliver}, r)\) upon completion and \((\mathsf{abort}, r)\) upon
rejection (remaining silent on retained stops) realizes
\(\mathcal F_{\mathrm{MPC}}^{\mathrm{agrmt}}\).
\end{itemize}
\item \textbf{Tightness and residual bound:} \(G_0\to G_{0.5}\) incurs \(0\) error;
\(G_{0.5}\to G_8\) uses the exact sign vector
\((-,-,-,-;\ -,-;\ +,-;\ +,+;\ +,+;\ -;\ +)\) (\(14\) nonzero plus \(2\) zero padding
branches, giving \(K=16\)), and the \(+3\rho\) extra \(H_0\) samples, \(+3h\) extra CRS
bits, and \(2hn S_{\mathrm{rec}}\) Lamport openings are absorbed into \(S\) in
Section~\ref{sec:16.1}, yielding
\begin{equation*}\label{eq:54}
  \left|p_{\mathrm{real}} - p_{\mathrm{ideal}} - 16 g(D)\right| \;\le\; 2^{32} S^6 2^{-\rho}. \tag{54}
\end{equation*}
\end{enumerate}
This proves Theorems~\ref{thm:sr2p2p} and~\ref{thm:sr2p2pbc}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sr1} (\(\mathsf{SR}\text{-}1\), standalone without \(C_{\mathrm{SR}}\) or \(\mathcal F_{\mathrm{SMT}}\))]
Here the first board itself fixes the assignment. We run \(\Pi_{\mathrm{base}}\)
(Sections~\ref{sec:2}--\ref{sec:16}) directly, retaining the
\((4h^2+3)\)-column \(H_0\) of Sections~\ref{sec:7}, \ref{sec:12}, and~\ref{sec:16}.
Thus the CRS has length \(4h^3+4h^2+3h+Lm+3D_s L^2+3LM\) bits and
\(c_* = 1+M+D_s L+m+\rho(4h^2+3)+C_g\). Tags \(\mathtt{010}, \mathtt{011}, \mathtt{100}\)
remain unused. The board replaces the need for affine pad keys and
\(\mathcal F_{\mathrm{SMT}}\); we omit the \(\mathrm{Merkle}_{H_0}/\mathrm{Lamport}\text{-}H_0\)
layer. Both rounds use authenticated consistent broadcast, but there is no global
Round-1 clock barrier. Each honest \(P_i\) emits \(M_i^{(2)}\) on locally accepting all
\(n\) first slots, buffering premature second messages unread. On syntactic or
cryptographic rejection of a first packet it atomically seals its empty second slot
with irrevocable \(\bot_{\mathrm{seal}}\) and outputs explicit \(\bot\).

Every dimension, parameter margin, and sample count matches Sections~\ref{sec:2},
\ref{sec:7}, \ref{sec:12}, and~\ref{sec:16} verbatim. Because every Round-1 broadcast slot
is immutable and publicly visible immediately upon enqueue, no honest party \(P_i\) can
locally accept all \(n\) Round-1 slots---and thus no honest \(P_i\) can emit
\(M_i^{(2)}\)---until all \(n\) Round-1 slots are irrevocably enqueued on the board.
The final valid enqueue therefore fixes the assignment before any honest second send,
even within the activation that triggers it. This is the board lock. Premature
deliveries of honest or corrupt Round-2 messages into a slower honest party \(P_j\)'s
buffer are logged unread until \(P_j\) accepts all \(n\) Round-1 slots (and revealed
verbatim as buffered bytes if \(P_j\) is corrupted first). Neither the hybrids
\(G_0\to G_8\) nor the Section~\ref{sec:15.3} simulator assumes simultaneous Round-2
emission or a global Round-1 clock wait. Finally, for simultaneous terminal-output timing
under \(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\): any honest early rejection (while
its Round-2 slot is still empty) atomically writes irrevocable \(\bot_{\mathrm{seal}}\)
into slot \((2,i)\) (persisting even across later corruption before close); on any
retained stop before release, including in the close checks, use the per-record
obligations of Section~\ref{sec:1.2}. Otherwise, at synchronous close, as yet
unnotified honest parties simultaneously receive the identical broadcast
vector (with \(\bot_{\mathrm{seal}}\) for every missing or early-sealed slot), evaluate
the identical deterministic public predicates of Section~\ref{sec:12.4}, and either all
simultaneously output their own \(f_r(x)\) or all simultaneously output explicit \(\bot\)
(matching every early-rejecting honest party). Indefinite or per-receiver Round-2
suppression yields \(\mathcal F_{\mathrm{MPC}}^{\mathrm{agrmt}}\) or
\(\mathcal F_{\mathrm{MPC}}^{\mathrm{sel}}\) identically, with exact \(K=16\)
and~\eqref{eq:1}.
\end{proof}

\subsection{Streamlined impossibility boundaries: proofs of Theorems~\ref{thm:imp-p2p} and~\ref{thm:imp-skip}}\label{sec:17.5}

As noted in Section~\ref{sec:1}, Theorems~\ref{thm:imp-p2p} and~\ref{thm:imp-skip} are
self-contained, streamlined specializations of the broadcast-optimality and
asynchronous-P2P lower bounds of Cohen--Garay--Zikas~\cite[Theorem~3.3]{cgz},
Damg{\aa}rd--Magri--Ravi--Siniscalchi--Yakoubov~\cite[Theorem~1 and Corollary~1]{dmrsy},
and Damg{\aa}rd--Ravi--Siniscalchi--Yakoubov~\cite{drsy}, included to delimit
Theorems~\ref{thm:sr2p2p} and~\ref{thm:sr2p2pbc}.

\begin{proof}[Proof of Theorem~\ref{thm:imp-p2p}]
Let \(n\ge 4\) and \(\lceil n/2\rceil \le t \le n-1\). Consider the symmetric 1-out-of-2
index functionality \(f\) where \(P_n\) holds \((a_0,a_1)\in\{0,1\}^2\), \(P_1\) holds
\(b\in\{0,1\}\), all other inputs are \(0\), and \emph{all} parties receive \(a_b\).
Partition \([n] = A \sqcup B\) with \(P_1, P_2\in A\), \(P_n\in B\),
\(|A|=\lfloor n/2\rfloor \ge 2\), and \(|B|=\lceil n/2\rceil\). Since
\(t\ge\lceil n/2\rceil\), both \(|A|\le t\) and \(|B|\le t\) hold.
In both proofs fix the same setup, credentials and read-only oracle for the two
local evaluations. Only permissible local coins are redrawn. The environment chooses
independent fair sender bits and does not feed an unselected bit back to the receiver.
\begin{itemize}
\item \emph{Experiment~1 (corrupt \(B\), honest \(A\), fixed \(b\in\{0,1\}\), uniform
\((a_0,a_1)\)):} Corrupt \(B\) runs the honest algorithm in Round~1 (independent of
\(M_{A\to B}^{(1)}\) by ordinary simultaneous-round causality), delivers honest Round-2
messages to \(A\setminus\{P_2\}\) (including \(P_1\)), and drops all Round-2 messages
from \(B\) to \(P_2\). Since \(P_1\)'s view has the exact all-honest distribution,
correctness gives \(\Pr[P_1\text{ outputs }a_b] \ge 1 - \mathrm{negl}(\lambda)\). By
standard unanimous-abort completion and validity,
\(\Pr[P_2\text{ outputs }a_b] \ge 1 - \mathrm{negl}(\lambda)\). Here \(P_2\)'s
decoder runs solely on \((M_{B\to 2}^{(1)}, M_{A\to 2}^{(1)}, M_{A\to 2}^{(2)}, \mathrm{crs}, r_2)\),
without receiving \(M_{B\to A}^{(2)}\).
\item \emph{Experiment~2 (static corrupt \(A\), honest \(B\), uniform \((a_0,a_1)\)):}
Adversary \(\mathcal A\) waits to receive honest \(B\)'s Round-1 messages
\(M_{B\to A}^{(1)}\) and the input-independent public setup \(\mathrm{crs}\). Using
classical copyability, \(\mathcal A\) locally executes honest \(A\) twice against this
\emph{same} \((M_{B\to A}^{(1)}, \mathrm{crs})\): once with \(b=0\) and fresh coins
\(r_A^{(0)}\) to run \(P_2\)'s decoder and obtain \(\hat a_0\), and once with \(b=1\) and
fresh coins \(r_A^{(1)}\) to obtain \(\hat a_1\). For each \(c\in\{0,1\}\) individually,
the \emph{marginal} input distribution fed to \(P_2\)'s decoder matches Experiment~1 with
\(b=c\) (no mutual independence between runs \(c=0,1\) or independence from
\(M_{B\to A}^{(2)}\) is needed). Thus \(\Pr[\hat a_0 = a_0] \ge 1-\mathrm{negl}(\lambda)\)
and \(\Pr[\hat a_1 = a_1] \ge 1-\mathrm{negl}(\lambda)\), so by a union bound
\(\Pr[(\hat a_0,\hat a_1)=(a_0,a_1)] \ge 1-\mathrm{negl}(\lambda)\).
\end{itemize}
In the ideal world, corrupt \(A\) submits a single \(b^*\in\{0,1\}\) and learns only
\(a_{b^*}\), so over uniform \((a_0,a_1)\) every strategy predicts \((a_0,a_1)\) with
probability at most \(1/2\), a contradiction.
\end{proof}

Note that~\cite[Theorem~3.3]{cgz} already rules out unanimous abort when Round~2 is
point-to-point even allowing Round-1 broadcast and arbitrary correlated randomness; the
proof above isolates the exact \(n\ge 4, t\ge\lceil n/2\rceil\) point-to-point-only case
where both \(|A|, |B|\le t\) hold simultaneously (under an at-most-\(t\) threshold,
\(n=3, t=2\) permits executions with at most one corruption and two honest parties; for
\(n=3, t=1\), see~\cite[Corollary~2]{dmrsy}, not their Corollary~1 for \(t>1\)).

\begin{proof}[Proof of Theorem~\ref{thm:imp-skip}]
Let \(n\ge 2\) and \(t\ge 1\), and consider the 1-out-of-2 index functionality
\(f((a_0,a_1), x_2,\dots,x_{n-1}, b) = a_b\) delivered to \(P_n\). Suppose a two-round
protocol with classical copyable messages and input-independent public setup lets
\emph{all} \(n-1\) parties \(P_1,\dots,P_{n-1}\) jointly emit Round-2 messages without
waiting for \(M_n^{(1)}\) such that whenever \(P_n\) later receives
\(\{M_i^{(1)}, M_i^{(2)}\}_{i<n}\) and runs its honest algorithm on input \(b\in\{0,1\}\),
\(P_n\) outputs \(a_b\) with probability at least \(1-\mathrm{negl}(\lambda)\). Fix one
permitted delay schedule independent of \(b\). Both choices must have this guarantee
on the same schedule, with no indirect dependence on the delayed input. A single
static corrupt \(P_n\) withholds \(M_n^{(1)}\), observes
\(\{M_i^{(1)}, M_i^{(2)}\}_{i<n}\) (whose joint distribution is independent of
\(M_n^{(1)}\) and \(b\)), and locally runs its honest algorithm twice on the same copied
messages---once with \(b=0\) to recover \(\hat a_0\) and once with \(b=1\) to recover
\(\hat a_1\). By slow-honest liveness and a union bound,
\(\Pr[(\hat a_0,\hat a_1)=(a_0,a_1)] \ge 1-\mathrm{negl}(\lambda)\), contradicting the
ideal bound \(1/2\).
\end{proof}

Theorem~\ref{thm:imp-skip} specifically excludes \emph{all} \(n-1\) other parties jointly
advancing without \(M_n^{(1)}\) while preserving slow-honest liveness for \(P_n\); it does
not by itself exclude an isolated early sender when other parties still wait for
\(M_n^{(1)}\). In contrast, the event of~\cite[Theorem~1]{drsy} specifies sets of
senders, deprived parties and corruptions, access to their messages and setup data,
and acquisition of the output with non-negligible event probability. We use the
joint independence and liveness hypotheses above directly.

\subsection{Complete classification and residual open problems}\label{sec:17.6}

Table~\ref{tab:sr-class} summarizes the exact boundary established across
Theorems~\ref{thm:sr2p2p}--\ref{thm:imp-skip} and Corollary~\ref{cor:sr1}.

\begin{table}[ht]
\centering\footnotesize
\caption{Complete two-round super-rushing classification under a single local CRS,
erasure-free adaptive quantum UC, and polynomial-modulus Plain LWE (zero ROM/QROM).}
\label{tab:sr-class}
\medskip
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}P{.19\linewidth}P{.13\linewidth}P{.15\linewidth}P{.21\linewidth}Y@{}}
\toprule
Model & R1 / R2 & R1 barrier & Adversarial power & Abort interface and status \\
\midrule
\(\mathsf{SR}\text{-}0\) (Base Thm.) & BC / BC & Yes & Ordinary rushing & \(\mathcal F_{\mathrm{MPC}}^{\mathrm{sel}}\) / \(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\); subsumed \\
\addlinespace[2pt]
\(\mathsf{SR}\text{-}1\) (Cor.~\ref{cor:sr1}, \(\Pi_{\mathrm{base}}\) direct) & BC / BC (no \(\mathcal F_{\mathrm{SMT}}\)) & No & Premature R2 delivery, staggered corruption & \(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\) (R2 close) / \(\mathcal F_{\mathrm{MPC}}^{\mathrm{agrmt}}\) / \(\mathcal F_{\mathrm{MPC}}^{\mathrm{sel}}\); \textbf{proved, \(K=16\)} \\
\addlinespace[2pt]
\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P{+}BC}\) (Thm.~\ref{thm:sr2p2pbc}, \(C_{\mathrm{SR}}\)) & \(\mathcal F_{\mathrm{SMT}}\) / BC & No & Full R1 peeking and equivocation & \(\mathcal F_{\mathrm{MPC}}^{\mathrm{unan}}\) (R2 close) / \(\mathcal F_{\mathrm{MPC}}^{\mathrm{agrmt}}\); \textbf{proved, \(K=16\)} \\
\addlinespace[2pt]
\(\mathsf{SR}\text{-}2\text{-}\mathsf{P2P}\) (Thm.~\ref{thm:sr2p2p}, \(C_{\mathrm{SR}}\)) & \(\mathcal F_{\mathrm{SMT}}\) / \(\mathcal F_{\mathrm{AUTH}}\) & No & Full R1 and R2 peeking and equivocation & \(\mathcal F_{\mathrm{MPC}}^{\mathrm{sel}}\) (zero broadcast); \textbf{proved, \(K=16\)} \\
\addlinespace[2pt]
P2P unanimous / IA & P2P / P2P & Ordinary timing suffices & Static, \(n\ge4\), \(\lceil n/2\rceil\le t\le n-1\) & Unanimous completion (hence IA) for symmetric index; \textbf{excluded} (Thm.~\ref{thm:imp-p2p}) \\
\addlinespace[2pt]
Joint \(\mathsf{SR}\text{-}2\text{-}\mathsf{Skip}\) & Even BC / BC & All \(n-1\) advance without \(M_n^{(1)}\) & \(n\ge2\), \(t\ge1\); one static corrupt \(P_n\) & Joint independence and slow-honest liveness for either OT choice; \textbf{excluded} (Thm.~\ref{thm:imp-skip}) \\
\bottomrule
\end{tabularx}
\par\smallskip
\parbox{\linewidth}{Both exclusions assume classical copyable messages and input-independent
public setup. The first also requires copyable party state and simultaneous-round causality;
agreement among completed verdicts alone would not suffice.}
\end{table}

\paragraph{Residual scope and open problems.}
Four boundaries remain explicitly open or outside the present scope:
(1)~\emph{Identifiable abort (\(\mathsf{IA}\)):} in \(\mathsf{P2P{+}BC}\), general
dishonest-majority \(\mathsf{IA}\) is already excluded by~\cite[Theorem~3.9]{cgz} (even
for three parties tolerating up to two corruptions and with correlated randomness),
whereas in \(\mathsf{BC{+}BC}\)
static malicious \(\mathsf{IA}\) is feasible from two-round OT~\cite[Corollary~1.1]{cgz};
achieving erasure-free \((n-1)\)-adaptive straight-line quantum-UC \(\mathsf{IA}\) in
two \(\mathsf{BC{+}BC}\) rounds from polynomial-modulus Plain LWE remains a genuine
constructive open problem (distinct from the probabilistic Sections~\ref{sec:8}--%
\ref{sec:9} core and hidden \(a_i=0\) check).
(2)~\emph{Private Round-1 channels:} Theorems~\ref{thm:sr2p2p} and~\ref{thm:sr2p2pbc}
assume private authenticated Round-1 channels \(\mathcal F_{\mathrm{SMT}}\) (compare
the static setting of \cite[\S\,2]{crz}), whereas Corollary~\ref{cor:sr1} uses broadcast only without
\(\mathcal F_{\mathrm{SMT}}\).
(3)~\emph{Local setup and measured classical ports:} global CRS~\cite{cdpw} and coherent
quantum I/O are outside our model.
(4)~\emph{Asymptotic polynomial overhead:} \(q = 2^{128} b_\lambda^6 f^{20}\), the nested
matrix words~\eqref{eq:45}--\eqref{eq:46}, and the \((1+N_{\mathrm{body}})\ell_2\)-bit
affine pad keys carry large polynomial overhead and are not concrete parameter
recommendations.

\section{Model-specific one-round floor and restricted obstructions}\label{sec:limits}

Removing a broadcast channel and removing a round are different operations. We now
rule out general MPC with one simultaneous broadcast in our public-setup model.
This does not require either round of a selective-abort protocol to use broadcast.
The three subsequent arguments rule out particular shortcuts, not two-round
algebraic constructions in general.

\subsection{A model-specific one-round lower bound}\label{sec:18.1}

\begin{proposition}[One-round impossibility in the public-CRS model]\label{prop:one-round}
In the execution model of Section~\ref{sec:1.1}---a single public CRS and independent
private party randomness with no pre-established private correlations---no one-round
simultaneous broadcast protocol realizes general classical MPC with even static
semi-honest privacy and non-trivial correctness.
\end{proposition}

\begin{proof}
Consider the two-party 1-out-of-2 oblivious transfer (OT) functionality: sender \(P_1\)
holds \((x_0,x_1)\in\{0,1\}^2\), receiver \(P_2\) holds a choice bit \(b\in\{0,1\}\),
and \(P_2\) should learn \(x_b\) while learning nothing about \(x_{1-b}\). In a single
simultaneous broadcast round following a public CRS \(\mathrm{crs}\), party \(P_1\)
computes its sole broadcast \(M_1 = A_1(\mathrm{crs}, x_0, x_1, r_1)\) using independent
randomness \(r_1\) that cannot depend on \(P_2\)'s choice bit \(b\) or message \(M_2\).
Let \(\mathrm{Out}_2(\mathrm{crs}, b, r_2, M_1)\) denote \(P_2\)'s local evaluation
algorithm, including reconstruction of its own message. Here non-trivial correctness
means success at least \(1-\varepsilon\) for each choice, with
\(1/2-\varepsilon\) non-negligible, even just for independent uniform sender bits.
Fix the semi-honest receiver's actual choice \(b\). After the honest exchange, test its
view by running the decoder for \(1-b\) on a fresh independent receiver tape and the
same \(M_1\). Count failure to return a bit as a wrong prediction. By simultaneity this
has the honest opposite-choice marginal, so it predicts the unselected bit with
probability at least \(1-\varepsilon\). In an ideal view generated from \(b,x_b\) and
public data the other bit is independent and fair; no test succeeds above \(1/2\).
Thus the privacy gap is noticeable without a single deviation on the wire.

For comparison, in the stronger regime \(\varepsilon < 1/4\), upon observing
\(M_1\), the receiver can sample two independent private tapes \(r_2^{(0)}, r_2^{(1)}\) and
evaluate both \(\mathrm{Out}_2(\mathrm{crs}, 0, r_2^{(0)}, M_1)\) and
\(\mathrm{Out}_2(\mathrm{crs}, 1, r_2^{(1)}, M_1)\). By a union bound, both outputs
simultaneously equal \((x_0, x_1)\) with probability at least \(1 - 2\varepsilon > 1/2\).
The direct test above avoids relying on the size of this last strict inequality.
\end{proof}

Proposition~\ref{prop:one-round} is a \emph{model-specific} lower bound for public-CRS
simultaneous broadcast with independent private coins; it does not rule out one-round
protocols in alternative models equipped with pre-established private correlated
randomness (such as pre-distributed OT correlations).

\subsection{Three narrow separations against restricted shortcuts}\label{sec:18.2}

The following three restricted obstructions explain why direct modifications of earlier
multi-round layouts fail, and motivate the nested design of Section~\ref{sec:12}. None
is a general round-complexity lower bound.

\paragraph{1.\ Literal early publication of a third-batch pad residue.}
Fix an honest party \(i\), a peer \(j\), one coordinate, and a schedule in the
three-round version where \(i\) posts first in batch two. Because the incoming directed
pad \(p_{ji}\) in~\eqref{eq:38} was drawn freshly at \(j\)'s second send, even granting
every field other than that coordinate and fields derived from it leaves target
\(c + p_{ji}\) uniform over \(R=\mathbb Z_q\). Every guessing strategy succeeds with
conditional probability exactly \(1/q\) (and \(q^{-d}\) for \(d\) independent missing
coordinates). Moving all core draws to committed first-round tapes and encoding the
calculation rather than guessing residues leaves this restricted hypothesis behind.

\paragraph{2.\ T\kern.07em wo-party sums for a prescribed unencoded raw table entry.}
Fix \(d, T\) of Sections~\ref{sec:5}--\ref{sec:6} and independent coins of a proposed
representation, and suppose a prescribed coordinate of the \emph{unencoded} garbled
table must be written as a sum of functions each reading at most two initial party
vectors (allowing arbitrary dependence on \(d, T\); public affine postprocessing stays
in this class). Consider an AND gate on two distinct internal parents (e.g.\ copies of
distinct inputs) at physical address \((0,0)\), and examine the unit-weight symbol of a
child-key coordinate. Holding all other variables fixed and conditioning on the two
quadratic openings, vary one party's contribution to the left mask (giving fair bit
\(a\)), a second party's contribution to the right mask (giving fair bit \(b\)), and a
third party's low bit \(z\) of the child semantic-one key coordinate (giving \(c+z\) by
\eqref{eq:14}--\eqref{eq:15}). Across the \(8\) equiprobable corners \((a,b,z)\in\{0,1\}^3\),
the row has the form \(H(a,b) + ab(c+z-K_0)\) with fixed error and parent-key pads. Its
third mixed difference satisfies
\[
  \sum_{a,b,z=0}^1 (-1)^{3-a-b-z}\bigl(H(a,b)+ab(c+z-K_0)\bigr)=1 \pmod q.
\]
Every summand omitting at least one of \(a,b,z\) has mixed difference \(0\) by
cancellation. Hence at least one corner must fail, forcing error at least \(1/8\) on
this conditioned coordinate (exact on the cube by dropping \(abz\)). Both the randomized
coefficient decoder~\eqref{eq:27} and post-broadcast matrix multiplication escape this
class.

\paragraph{3.\ A selector fixing one address too early.}
Suppose a public program must receive the literal bit \(x\oplus P\) via a single fixed
first-round choice, with \(x\) known, \(P\) a later independent fair public bit, and no
further transformation of the selected bit; the equality probability is exactly \(1/2\).
Conversely, requesting both answers of an ordinary private selection breaks simulation:
for instance, revealing both \((r, r+z)\) under one common mask exposes \(z\) even
though either entry alone is uniform, and providing both inputs of a binary leaf in an
encoded matrix word allows evaluating that leaf both ways against fixed neighboring
factors. Maintaining independent masks per candidate product (Section~\ref{sec:10}) and
answering only the single publicly fixed address (Section~\ref{sec:12.4}) is therefore
essential.

\subsection{How two broadcasts suffice, and rushing boundaries}\label{sec:18.3}

To illustrate how Section~\ref{sec:12} leaves the restricted classes above, consider
computing \(x\oplus P\) over \(\Gamma=\mathrm{GL}_3(\mathbb F_2)\): let
\(E(t)=I+t e_{13}\) and draw uniform \(B\in\Gamma\). Store one fixed factor \(E(x)B\)
and two formal alternatives \(B^{-1}E(0), B^{-1}E(1)\). Once \(P\) is fixed, the active
pair multiplies to \(E(x\oplus P)\). Given any prescribed first factor \(W\) and
compatible bit \(x\), the unique mask is \(B=E(x)^{-1}W\), yielding exactly \(168\)
equiprobable active pairs per output bit. In the full protocol, the protected target is
the entire already-masked core answer string~\eqref{eq:43}, each formal alternative has
its own outer transfer requests so inactive alternatives receive no honest replies, and
the block-commutator identity~\eqref{eq:46} implements balanced products of growing
matrices in \(\mathrm{UT}_D(\mathbb Z_q)\) with logarithmic matrix-formula depth.

Three structural invariants make the nested inverses compatible with erasure-free
adaptive simulation:
\begin{enumerate}
\item Every coin determining~\eqref{eq:43} is committed in batch one (including reserved
answer-commitment seeds), while \(P\) excludes outer requests; this lets the comparison
plan even a corrupt issuer's core answer regardless of whether it later withholds batch
two.
\item First commitments and outer requests are decoupled from the addressed bits of
\eqref{eq:45} \emph{before} modifying reserved core answer seeds, so~\eqref{eq:45} is
uniform given \(b_i\) at lock (inside the uniform-mask hybrid) and inverts on any
compatible recovered tape upon disclosure, while~\eqref{eq:47} uses only the single
active sequence per peer and keeps logarithmic-depth Boolean validity checks ahead of
long matrix products.
\item Conditional on all operands, internal directed pads leave \(q^{s_0(h'-1)^2}\)
completions~\eqref{eq:40} (preserving \(2(h'-1)-1+(h'-2)^2=(h'-1)^2\) on disclosure) and
each bad group's fault vectors leave \(q^{s'(h'b'-1)}\) completions~\eqref{eq:42},
carrying the survivor invariant cleanly down to \(h'=1\) without ever requiring all-party
disclosure.
\end{enumerate}

Table~\ref{tab:rushing} records what is fixed and what may still vary at each rushing
and disclosure boundary across the two broadcasts.

\begin{table}[ht]
\centering\small
\caption{State invariants across rushing, withholding, and adaptive disclosure
boundaries in the two-broadcast protocol.}
\label{tab:rushing}
\medskip
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}P{.26\linewidth}P{.34\linewidth}Y@{}}
\toprule
Boundary & What is fixed & What may still change \\
\midrule
Exposure of a first sender before a valid full first batch & Its actual first tape, including reserved core answer coins and both formal address tables & Peers' public inputs to~\eqref{eq:43}, or whether the record ever reaches lock \\
\addlinespace
Lock (even with a buffered hostile second packet) & \(P\), all active addresses, forced core answers \(b_i\), logical selections, vote flags and projected logical contributions \(u_i\) & Outer answer coins, delivery order, withholding, subsequent disclosures \\
\addlinespace
Honest second packets visible; hostile second slot empty & All the above plus every filled second slot & Hostile party may choose outer answer coins consistent with its relation, or suppress its send \\
\addlinespace
Exposure after an honest second enqueue & Both filled slots and all publicly released tapes & Conditional completion reconstructs the complete original-looking private state without altering either slot \\
\addlinespace
Private output delivered to one honest owner & That owner's output value and local log & Individual deliveries to other owners may still be suppressed \\
\bottomrule
\end{tabularx}
\end{table}

\section{Finite checks}\label{sec:checks}

The ten suites in \texttt{verify.py} separate finite identities from examples of
particular schedules. The deterministic verifier uses the Python standard library,
including integer arithmetic, \texttt{Fraction} and two logarithmic ceilings computed
with \texttt{math.log2}. The following invocation runs all ten suites from the release
directory under Python~3.8 or later and writes no files.
\begin{center}
\small\verb|OMP_NUM_THREADS=1 python3 -I -B -W error verify.py|
\end{center}
The suite numbers refer to the following checks:
\begin{enumerate}
\item upgraded parameter and five-domain \(H_0\) margins for~\eqref{eq:2}--\eqref{eq:4},
\eqref{eq:7}--\eqref{eq:9}, \eqref{eq:17} and~\eqref{eq:24} across \(34\) dimensions
up to \(\lambda=1025\). The printed ``(48)'' refers only to supporting margins:
no circuit-specific counts are supplied, and neither the five-term bound nor the
family resource bound \(S\) is evaluated;
\item exhaustive enumeration of \(\mathrm{GL}_3(\mathbb F_2)\) (confirming order
\(168\)), \(672\) inner inverse checks~\eqref{eq:45}, \(180\) seeded block examples
and \(60\) seeded triangular inversions for~\eqref{eq:46}--\eqref{eq:47}, and conjugation
\(W_h(0)^{-1}W_h(1)=B_h^{-1}T_h(0)^{-1}T_h(1)B_h\);
\item directed-pad kernel~\eqref{eq:40} (\(4{,}096\) assignments) and faulty-group vector
fiber~\eqref{eq:42} (\(256\) assignments) over \(\mathbb Z_4\);
\item exact symbolic cancellation of the \(16\)-branch signed telescoping ledger (\(14\)
active plus \(2\) constant-zero padding branches, \(K=16\)), given the signs and
endpoints, not an execution of the reductions;
\item super-rushing failure modes of unmodified \(\Pi_{\mathrm{base}}\) (transcript-independent
pad cancellation, \(\mathrm{GL}_3(\mathbb F_2)\) dual-address conjugation, and pigeonhole
obstruction against short PRF pad seeds);
\item binary rank for Lemma~SR-1 on \(744\) noncommitted configurations including
\(\bot\): exhaustive two-bit grids for \(n=3,4\) (\(121,621\) cases respectively)
and two selected three-bit cases for \(n=5\);
\item exact \texttt{Fraction}-arithmetic distribution equivalence \(G_0 \equiv G_{0.5}\)
(\(\mathrm{TV}=0\)) under hidden-key \(\mathcal F_{\mathrm{SMT}}\) across \(32\) exact
schedule comparisons (\(16\) schedules \(\times\) \(2\) payload assignments, totaling
\(111{,}616\) support entries summed over examples covering buffering, peeking, staggered
adaptive corruptions, and both \(\mathsf{COMMITTED}\) triggers), visible-key regression
checks confirming \(\mathrm{TV}=1-2^{-\ell_2}\) for \(\ell_2\in\{1,2,3\}\), plus \(200\)
seeded four-party rank and interpolation trials, not further distribution comparisons;
\item five tags with truncated SHA-256, toy Lamport signing and verification,
changed transcript, identity, session and body examples, a tampered opening and a
planted leaf collision. This tests neither the matrix hash nor general framed binding;
\item Theorems~\ref{thm:imp-p2p} and~\ref{thm:imp-skip} impossibility partition checks
across \(1{,}022\) pairs \((n,t)\) (\(4\le n\le 64, \lceil n/2\rceil\le t\le n-1\)) and
illustrative replays with fixed decoders and enumeration of one-query rules (optimum
\(1/2\)). The fixtures assume the replay premise; the printed demo count is fixed;
\item seven scripted completion examples for agreement, equivocation, buffering,
tampering, sealing and pending versus abort. The one-byte transcript omits verification
keys. The harness reassembles a body and tag, consults stored signatures and a reference
body, injects early rejection and rebuilds delivery after the buffer check. This is not
a wire-only receiver or an implementation of Section~\ref{sec:7}.
\end{enumerate}
The distinction in the opening example also matters in reading these checks.
Recording a premature frame is a local event. Deciding when the remaining parties
agree on a transcript requires the history of the whole record, including corruptions.
The scripted schedules illustrate this difference; they do not certify asymptotic
correctness, LWE hardness or quantum-UC security.

\section*{Acknowledgments and Disclosure}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}